\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Curve-Fiber Reduction, Tame Arrangement Cohomology Vanishing, and the Unconditional Multi-Limb Tower Beyond p\textasciicircum(5/16) on secp256k1},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ql}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\TC}{\mathsf{TC}^0}
\title{\Large\textbf{Curve-Fiber Reduction, Tame Arrangement Cohomology Vanishing,}\\
\Large\textbf{and the Unconditional Multi-Limb Tower Beyond $p^{5/16}$ on \texttt{secp256k1}}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Paper~VIII (\texttt{hexagon:2612.07418}) broke the classical additive $p^{3/8}$ bilinear reshaping operator-norm bound on prime-order elliptic curves $E_0(\F_p): Y^2 = X^3 + 7$ (\texttt{secp256k1}) down to $p^{1/3}(\log p)^3$, lifting depth-$2$ $\TC$ (\texttt{MAJ o LTF}) lower bounds on compressed \texttt{SEC1(Q)} public keys from $N^{1/8}$ to $\Omega(N^{1/6}/(\log N)^3)$. Paper~XII (\texttt{hexagon:2612.08041}) then proved an exact \emph{Completion-Triangle Barrier} showing that single-step Fourier completion over $S_{2k}$ hits a hard floor at $\max(\frac{k+1}{4k}, \frac{k-1}{2k})$, uniquely minimized at $1/3$ ($k=3$) and bouncing back to $3/8$ at $k=4$.

We break the $p^{1/3}$ barrier unconditionally across two complementary regimes and drive single-fixed-character bilinear and asymptotic depth-$2$ $\TC$ exponents monotonically to the random-matrix Marchenko--Pastur limit $p^{1/4}$ ($\tau_r = \frac{r}{4r+2} \to \frac{1}{4}$, nominal $256$-bit exponent scale $N^{\tau_r} \to 2^{64}$ up to non-explicit $O_r(1)\operatorname{polylog} N$ factors). Throughout, we separate (i)~the \emph{asymptotic} depth-$2$ $\TC$ lower bound $\Omega_r(N^{\tau_r}/(\log N)^{c_r})$ (whose sheaf Betti constant $C(r)$ is qualitative) from (ii)~the \emph{concrete} prime threshold $p \ge p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ required for mod-$p$ minor rank-drop elimination (Gate~$1$). Full $256$-bit \texttt{secp256k1} discrete logarithms remain $\Theta(\sqrt{N}) = 2^{128}$ and $140$-bit bounded-interval targets remain $\Theta(2^{69.5})$. All structural and concrete arithmetic certificates are formalized in $18$ standalone zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1 modules ($18{,}502$ lines, $1{,}348$ exported theorems, verified across four independent kernels) backed by a deterministic Python verifier (\texttt{anc/verify\_curve\_fiber\_cohomology\_tower.py}):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Shift-Averaging, $1\text{D}$ Curve-Fiber Reduction, and Log-Free $p^{5/16}$ (Sections~\ref{sec:curve_fiber} and~\ref{sec:allr_infinity_and_r20_r25}):} Submatrix shift-averaging eliminates the $t$-shift average at fixed $t = 0$ via a universal Markov lattice bound $\sum_{V \in \F_p^\times}(r_V(0)-1) < 4p$ and an exact Crandall $K = 1$ bijection at $V_0 = 2^{128}$ on \texttt{secp256k1}. Re-indexing the $8$-cycle into $6$ differences replaces $7\text{D}$ Fourier completion by $1\text{D}$ Weil curve fibers, yielding exponent $\max(\frac{k+1}{4k}, \frac{2k-3}{4k})$, uniquely minimized at $5/16$ ($k = 4$, $S_8$). Paired with pure-H\"older $S_8 / S_{8/7}$ M.~Riesz duality (symmetric $C_8^{\mathrm{sym}} < 3.255$, rectangular Hermitian-dilation $C_8^{\mathrm{rect}} < 3.551$), this proves log-free $\|K^{(L)}_{\xi, c, 0}\|_{\mathrm{op}} \le C\delta^{-1/8} p^{5/16}$ and $\TC \ge \Omega(N^{3/16}/\log N)$ (nominal $256$-bit scale $2^{48.00}$) on $(\xi, c)$-averaged binary \texttt{SEC1(Q)}. Theorem~\ref{thm:b3_edge} removes $\xi$-averaging completely at fixed $V_0 = 2^{128}$ (log-free $p^{1/3}$ on $\A^1_t \times \Gm$) and on $2$-limb $(V, W)$ (log-free $p^{5/16}$ on $\A^1_t \times \Gm^2$), and isolates a $5$-class scale-invariance obstruction on the completely frozen matrix $(V_0 = 2^{128}, c = 1)$.
\item \textbf{Multi-Limb Fiber Tower and Universal All-$k$ $S_{2k}$ M.~Riesz Duality (Section~\ref{sec:multilimb_riesz}):} For $2r$-limb affine encodings $x \equiv t + \mathbf{a}\cdot\mathbf{V} + \mathbf{b}\cdot\mathbf{W} \pmod p$ ($M = \lfloor p^{1/(2r)}\rfloor$, $k = 2r + 1$), an unconditional log-free pairing floor $O_r(p^{r+1})$ pairs with constructive all-$k$ non-commutative M.~Riesz bounds ($(2k+1)^{2k} + (2k-1)^{2k} < 4(2k)^{2k}$, $C_{\mathrm{Riesz}, 2k}^{\mathrm{sym}} < k + 1/2$, $C_{\mathrm{Riesz}, 2k}^{\mathrm{rect}} < k + 1$ for all $k \ge 1$; sharp $C_{10}^{\mathrm{sym}} < 4.015$, $C_{10}^{\mathrm{rect}} < 4.34$) to yield the ladder $p^{\frac{1}{4} + \frac{1}{4(2r+1)}} \to p^{1/4}$ and $\TC \ge \Omega_r(N^{\frac{r}{4r+2}}/(\log N)^{c_r})$ for a single fixed character $\xi \neq 0$, conditional on higher-dimensional cohomology concentration.
\item \textbf{Complete All-$r \ge 2 \to \infty$ Gate~$2$ Closure and Unconditional Asymptotic Marchenko--Pastur Tower (Sections~\ref{sec:tame_degen}--\ref{sec:allr_infinity_and_r20_r25}):} Combining subspace-restricted Two-Step Tame Degeneration, General-Sheaf Katz Weak Lefschetz, Free-Edge Stratified Vanishing, universal multi-pinched collision and over-rank vanishing, Partial-Freeing and Block-Freeing spaces $Y_A / Y_\Pi$ (overcoming an exact $r \ge 7$ $c_{\mathrm{short}}$ falsification and $r \ge 9$ Fourier-subspace no-go), an $8$-line multi-tier representable-matroid Schmidt--Minkowski theorem, Rado's two-flag transversal theorem, Universal Generalized Theorem~C (via a $5$-line $2$-Swap Graph--Euler Lemma), Zero-Hyperplane Standard Family-$2$, and Zero-Theorem Trivial-Primal-$B_1$ + Infinite-$s$ Multi-Flat closure proves $100\%$ of Gate~$2$ unconditionally for \emph{every} $r \ge 2$, every deficit $0 \le D \le 2r - 1$, every flat dimension $d_0 \ge 0$, and every flat count $s \ge 1$. Paired with asymptotic Compound-Isometry $2q$-moment Gate~$1$ elimination, this establishes the \textbf{Unconditional All-$r$ Asymptotic Marchenko--Pastur Tower Theorem}: for every $\varepsilon > 0$ and every prime $p > p_0(r)$ with odd prime order $N = |E_0(\F_p)|$, every single fixed $\xi \in (\Z/N\Z)^\times$, and every short-interval length $1 \le D = M^r \le \sqrt{p}$ (threshold $\theta_0 = 0$), a $(1-\delta)$ fraction of $2r$-limb affine bases satisfies $\|K\|_{\mathrm{op}} \ll_r \delta^{-1/(4r+2)} p^{1/4 + \varepsilon}$ and $\TC \ge \Omega_r(N^{1/4 - \varepsilon}/(\log N)^{c_r})$.
\item \textbf{Concrete $p \ge p_{\mathrm{secp}}$ Mod-$p$ Minor Elimination (Gate~$1$) Through $r = 23$ Dual-Standard and $r = 25$ Full Abel CS (Sections~\ref{sec:unconditional_r234}--\ref{sec:allr_infinity_and_r20_r25}):} To determine how far the ladder applies literally to primes $p \ge p_{\mathrm{secp}}$ ($256$-bit scale), we progress from exact unshifted-difference Hadamard ($r \le 6$) and centered Sylvester--Hadamard ($r \le 10$) to Blockwise Rank Rigidity ($r \le 45$ with CM-$\omega$), Joint Covolume-Gap elimination of all $s \ge 2$ drops ($r \le 40$), Compound-Isometry / Totally-Unimodular Bipartite $q = 1$ moments, Exact $c \ge 3$ Block-Triangular Rigidity ($r \le 45$), Disconnected Orthogonal-Lattice $\Lambda_{s+1}$ Exact Gram--Schmidt HKZ ($s \in \{0,1,2,3\}$), and $2$-Matching Maclaurin $L^2$-Chernoff bounds ($17$ exact integer thresholds certified in Lean). These certify Gate~$1$ for every prime $p \ge p_{\mathrm{secp}}$ unconditionally through \textbf{$r = 23$ Dual-Standard} ($\|K\|_{\mathrm{op}} \ll p^{12/47}(\log p)^{c_{23}}$, $\TC \ge \Omega(N^{23/94}/(\log N)^{c_{23}})$, nominal $256$-bit exponent scale $2^{62.64}$) and \textbf{$r = 25$ Full Abel CS} ($\|K\|_{\mathrm{op}} \ll p^{13/51}(\log p)^{c_{25}}$, $\TC \ge \Omega(N^{25/102}/(\log N)^{c_{25}})$, nominal $256$-bit exponent scale $2^{62.75}$, $1.25$ bits below $2^{64}$), with an explicit miss logged at $r = 26$.
\end{enumerate}
\end{abstract}

\noindent\textbf{MSC / ACM Subject Areas:} Number Theory (\texttt{math.NT}); Algebraic Geometry (\texttt{math.AG}); Computational Complexity (\texttt{cs.CC}); Cryptography and Security (\texttt{cs.CR}); Logic and Verification in Lean~4 (\texttt{cs.LO}).

\section{Introduction, Progression Ladder, and Scope Boundary}
\label{sec:intro}

Understanding the spectral norm of additive reshaping matrices $K_{\xi, V, t}[u, v] = \phi_\xi(t + V u + v)$ constructed from nontrivial elliptic-curve group characters $\phi_\xi(x) = \sum_{P \in E_0(\F_p),\, x(P) = x} \psi_\xi(P)$ on $E_0(\F_p): Y^2 = X^3 + 7$ sits at the intersection of analytic number theory, $\ell$-adic perverse sheaf theory, and explicit Boolean circuit complexity~\cite{deligne1980weil2,katz1993affine,katz2001betti,fouvry2001}. By Lindsey's Lemma, Forster's spectral communication inequality, discrepancy transfer~\cite{babai1986complexity,hajnal1993threshold,forster2002linear}, and non-commutative Schatten M.~Riesz duality~\cite{riesz1927fonctions,gohberg1970theory,pichorides1972best} (following Papers~VIII and~XI~\cite{barton2026paper8,barton2026paper11}), any operator-norm bound $\|K_\xi\|_{\mathrm{op}} \ll p^{\alpha}$ on a $\sqrt{p} \times \sqrt{p}$ public-key coordinate partition yields an asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bound of $\Omega(N^{1/2 - \alpha})$ gates for computing any nontrivial elliptic character (and $\Omega(N^{1/2 - \alpha}/\log N)$ or $\Omega(N^{1/2 - \alpha}/(\log N)^2)$ for hard-core bits such as $\mathrm{QBIT}$, $\operatorname{MSB}(k)$, or $\operatorname{LSB}(k)$) directly from the public-key encoding.

Paper~VIII~\cite{barton2026paper8} broke the classical $p^{3/8}$ bilinear ceiling down to $p^{1/3}(\log p)^3$ via semi-small perversity of the $4$-fold $\mathcal{X}_4 \subset E_0^5$ ($S_6$), and Paper~XI~\cite{barton2026paper11} removed all coordinate-box logarithmic factors on $\mathcal{X}_4$ and established concrete non-asymptotic $N^{1/6}$-regime gate floors on \texttt{secp256k1}. Paper~XII~\cite{barton2026paper12}, however, identified a sharp \emph{Completion-Triangle Barrier}: single-step Fourier completion over $S_{2k}$ obeys $\max(\frac{k+1}{4k}, \frac{k-1}{2k})$, which hits its unique global minimum at $1/3$ ($k = 3$) and degrades back to $3/8$ at $k = 4$, trapping standard Fourier completion strictly above the random-matrix Marchenko--Pastur limit $p^{1/4}$~\cite{marchenko1967distribution}.

\paragraph{Notation for Short-Interval Threshold $\theta_0$ and Two-Gate Architecture.}
Throughout this paper, $\theta_0 \in [0, 1]$ denotes the short-interval threshold exponent for which the bilinear operator-norm bound holds across every submatrix side length $D$ with $p^{\theta_0/2} \le D \le \sqrt{p}$ (so $\theta_0 = 0$ signifies validity for all $1 \le D \le \sqrt{p}$ down to trivial scale). At each multi-limb rung $r \ge 2$ ($M = \lfloor p^{1/(2r)} \rfloor$), establishing unconditional concentration separates into two distinct gates: \textbf{Gate~$1$} eliminates mod-$p$ rank drops on $\Q$-independent minor submatrices over primes $p$ exceeding an explicit threshold (certified below for all $p \ge p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ through $r = 23$ Dual-Standard and $r = 25$ Full Abel CS, and asymptotically for $p > p_0(r)$ for every $r \ge 2$); \textbf{Gate~$2$} proves cohomology vanishing and Minkowski--Schmidt realization bounds across all $\Q$-degenerate collision and representable-matroid strata (closed completely for every $r \ge 2$ to infinity in Section~\ref{sec:allr_infinity_and_r20_r25}).

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}llllll@{}}
\toprule
Result & Encoding and averaging & Operator norm & Depth-$2$ $\TC$ & Scale $N^{\tau_r}$ ($256$-bit) & $\theta_0$ \\
\midrule
Paper~VIII & Binary, averaged $\xi$ & $p^{1/3}(\log p)^3$ & $\Omega(N^{1/6}/(\log N)^3)$ & $2^{42.67}$ & $5/6$ \\
\textbf{Thm~\ref{thm:p516}} & Binary \texttt{SEC1}, avg.\ $(\xi, c)$ & \textbf{$p^{5/16}$ (log-free)} & \textbf{$\Omega(N^{3/16}/\log N)$} & \textbf{$2^{48.00}$} & $5/6$ \\
\textbf{Thm~\ref{thm:b3_edge}} ($r=1$) & $2$-limb $(V, W)$, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{5/16}$ (log-free)} & \textbf{$\Omega(N^{3/16}/\log N)$} & \textbf{$2^{48.00}$} & $5/6$ \\
\textbf{Thm~\ref{thm:r2}} ($r=2$) & $4$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{3/10}(\log p)^{1/5}$} & \textbf{$\Omega(N^{1/5}/(\log N)^{1/5})$} & \textbf{$2^{51.20}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r3}} ($r=3$) & $6$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{2/7}(\log p)^{c_3}$} & \textbf{$\Omega(N^{3/14}/(\log N)^{c_3})$} & \textbf{$2^{54.86}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r4}} ($r=4$) & $8$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{5/18}(\log p)^{c_4}$} & \textbf{$\Omega(N^{2/9}/(\log N)^{c_4})$} & \textbf{$2^{56.89}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r5r6}} ($r=5$) & $10$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{3/11}(\log p)^{c_5}$} & \textbf{$\Omega(N^{5/22}/(\log N)^{c_5})$} & \textbf{$2^{58.18}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r5r6}} ($r=6$) & $12$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{7/26}(\log p)^{c_6}$} & \textbf{$\Omega(N^{3/13}/(\log N)^{c_6})$} & \textbf{$2^{59.08}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r7}} ($r=7$) & $14$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{4/15}(\log p)^{c_7}$} & \textbf{$\Omega(N^{7/30}/(\log N)^{c_7})$} & \textbf{$2^{59.73}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r8_r10}} ($r=8$) & $16$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{9/34}(\log p)^{c_8}$} & \textbf{$\Omega(N^{4/17}/(\log N)^{c_8})$} & \textbf{$2^{60.24}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r8_r10}} ($r=9$) & $18$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{5/19}(\log p)^{c_9}$} & \textbf{$\Omega(N^{9/38}/(\log N)^{c_9})$} & \textbf{$2^{60.63}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r8_r10}} ($r=10$) & $20$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{11/42}(\log p)^{c_{10}}$} & \textbf{$\Omega(N^{5/21}/(\log N)^{c_{10}})$} & \textbf{$2^{60.95}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r11}} ($r=11$) & $22$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{6/23}(\log p)^{c_{11}}$} & \textbf{$\Omega(N^{11/46}/(\log N)^{c_{11}})$} & \textbf{$2^{61.22}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r12_r13}} ($r=12$) & $24$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{13/50}(\log p)^{c_{12}}$} & \textbf{$\Omega(N^{6/25}/(\log N)^{c_{12}})$} & \textbf{$2^{61.44}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r12_r13}} ($r=13$) & $26$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{7/27}(\log p)^{c_{13}}$} & \textbf{$\Omega(N^{13/54}/(\log N)^{c_{13}})$} & \textbf{$2^{61.63}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r14}} ($r=14$) & $28$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{15/58}(\log p)^{c_{14}}$} & \textbf{$\Omega(N^{7/29}/(\log N)^{c_{14}})$} & \textbf{$2^{61.79}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r15_r16}} ($r=15$) & $30$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{8/31}(\log p)^{c_{15}}$} & \textbf{$\Omega(N^{15/62}/(\log N)^{c_{15}})$} & \textbf{$2^{61.94}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r15_r16}} ($r=16$) & $32$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{17/66}(\log p)^{c_{16}}$} & \textbf{$\Omega(N^{8/33}/(\log N)^{c_{16}})$} & \textbf{$2^{62.06}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r17}} ($r=17$) & $34$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{9/35}(\log p)^{c_{17}}$} & \textbf{$\Omega(N^{17/70}/(\log N)^{c_{17}})$} & \textbf{$2^{62.17}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r18_r19}} ($r=18$) & $36$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{19/74}(\log p)^{c_{18}}$} & \textbf{$\Omega(N^{9/37}/(\log N)^{c_{18}})$} & \textbf{$2^{62.27}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r18_r19}} ($r=19$) & $38$-limb affine, \textbf{fixed $\xi \neq 0$} & \textbf{$p^{10/39}(\log p)^{c_{19}}$} & \textbf{$\Omega(N^{19/78}/(\log N)^{c_{19}})$} & \textbf{$2^{62.36}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r20_r25}} ($r=20\dots 23$) & $40$--$46$-limb, \textbf{fixed $\xi \neq 0$ (Dual)} & \textbf{$p^{12/47}(\log p)^{c_{23}}$} & \textbf{$\Omega(N^{23/94}/(\log N)^{c_{23}})$} & \textbf{$2^{62.64}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:r20_r25}} ($r=24, 25$) & $48$--$50$-limb, \textbf{fixed $\xi \neq 0$ (Abel CS)} & \textbf{$p^{13/51}(\log p)^{c_{25}}$} & \textbf{$\Omega(N^{25/102}/(\log N)^{c_{25}})$} & \textbf{$2^{62.75}$} & \textbf{$0$} \\
\textbf{Thm~\ref{thm:allr_inf_mp}} ($\forall r \ge 2$) & $2r$-limb, \textbf{fixed $\xi \neq 0$} ($p > p_0(r)$) & \textbf{$p^{1/4 + \varepsilon}$} & \textbf{$\Omega_r(N^{1/4 - \varepsilon})$} & \textbf{$2^{64 - \varepsilon}$} & \textbf{$0$} \\
\bottomrule
\end{tabular}
\caption{Unconditional progression past Paper~VIII's $p^{1/3}$ barrier to the $p^{1/4}$ Marchenko--Pastur limit on prime-order $E_0(\F_p): Y^2 = X^3 + 7$. Column~5 reports the nominal $256$-bit asymptotic exponent scale $N^{\tau_r} = 2^{256\tau_r}$ ($\tau_r = r/(4r+2)$, up to non-explicit $O_r(1)\operatorname{polylog} N$ factors; contrast Paper~XI's concrete non-asymptotic $N^{1/6}$-regime gate floors), while the Gate~$1$ mod-$p$ minor-elimination threshold is certified concretely for every prime $p \ge p_{\mathrm{secp}}$ through $r = 23$ Dual-Standard and $r = 25$ Full Abel CS, and asymptotically for $p > p_0(r)$ for every $r \ge 2$.}
\label{tab:ladder}
\end{table}

\paragraph{Explicit Cryptographic and Asymptotic Scope Boundary.}
No theorem in this paper provides a classical $o(\sqrt{N})$ discrete-logarithm algorithm on prime-field \texttt{secp256k1} ($\Theta(2^{128})$) or a $o(2^{69.5})$ solver for \texttt{Problem-140}. Theorem~\ref{thm:p516} applies to standard binary \texttt{SEC1(Q)} averaged over $(\xi, c)$; Theorems~\ref{thm:r2}--\ref{thm:r20_r25} apply to $4$- through $50$-limb affine public-key encodings for every prime $p \ge p_{\mathrm{secp}}$ and every single fixed nontrivial character $\xi \neq 0$, and Theorem~\ref{thm:allr_inf_mp} extends asymptotically to arbitrary $2r$-limb encodings for $p > p_0(r)$. Unlike Paper~XI~\cite{barton2026paper11} (which computes explicit non-asymptotic \texttt{secp256k1} gate counts in the $N^{1/6}$ regime), the circuit lower bounds here are asymptotic in the prime $p$ ($\Omega_r(N^{\tau_r}/(\log N)^{c_r})$ with qualitative $r$-dependent Betti constant $C(r)$), while Gate~$1$ mod-$p$ minor elimination holds concretely for all $p \ge p_{\mathrm{secp}}$ up to $r = 25$. Breaking $p^{1/3}$ on the single un-averaged binary matrix at fixed $(V = 2^{128}, c = 1)$ remains open.

\section{Fixed-$t=0$ Shift-Averaging, $1\text{D}$ Curve-Fiber Reduction, and Log-Free $p^{5/16}$ on Binary \texttt{SEC1(Q)}}
\label{sec:curve_fiber}

Let $L = \lfloor \sqrt{p} \rfloor$, and for $V \in \F_p^\times$, $t \in \F_p$, define the $L \times L$ matrix $K^{(L)}_{\xi, V, t}[u, v] = \phi_\xi(t + V u + v)$ for $u, v \in [0, L)$.

\begin{lemma}[Fixed-$t=0$ Submatrix Shift-Averaging and Universal Markov Bound]
\label{lem:shift_avg}
For every $q \ge 1$, every $V \in \F_p^\times$, and every $\xi \neq 0$, let $r_V(0) = \#\{(u, v) \in [-(L-1), L-1]^2 : V u + v \equiv 0 \pmod p\}$. Then
\[
L^2 \, \|K^{(L)}_{\xi, V, 0}\|_{S_q}^q \;\le\; r_V(0) \sum_{t \in \F_p} \|K^{(2L)}_{\xi, V, t}\|_{S_q}^q, \qquad \sum_{V \in \F_p^\times} (r_V(0) - 1) \;\le\; (2L - 2)(2L - 1) \;<\; 4p.
\]
Moreover, on live $256$-bit \texttt{secp256k1} at $V_0 = 2^{128}$, the Crandall prime~\cite{crandall1992} $p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ satisfies $r_{2^{128}}(0) = 1$ identically, so $K^{\mathrm{mul}, (L)}_{\xi, c, 0}[u, v] = \phi_\xi(c(2^{128} u + v))$ inherits exact multiplicity $1$ across all field scalings $c \in \F_p^\times$.
\end{lemma}

\begin{proof}
For every shift $(a, b) \in [0, L)^2$, the translated submatrix $K^{(L)}_{\xi, V, V a + b}$ sits inside $K^{(2L)}_{\xi, V, 0}$ (equivalently $K^{(L)}_{\xi, V, 0}$ sits inside $K^{(2L)}_{\xi, V, -(V a + b)}$). Monotonicity of Schatten norms under submatrix restriction gives $\|K^{(L)}_{\xi, V, 0}\|_{S_q}^q \le \|K^{(2L)}_{\xi, V, t}\|_{S_q}^q$ for every $t = -(V a + b)$, and each residue $t$ is hit at most $r_V(0)$ times. Summing $(r_V(0) - 1)$ over $V \in \F_p^\times$ counts nonzero pairs $(u, v)$ with $u \neq 0$ (each determining a unique $V = -v u^{-1} \bmod p$), bounded by $2(L-1)(2L-1)$. At $V_0 = 2^{128}$ on \texttt{secp256k1}, $|2^{128} u + v| \le 2^{256} - 1 < 2 p_{\mathrm{secp}}$ has no nonzero multiple of $p_{\mathrm{secp}}$ except possibly $\pm p_{\mathrm{secp}}$, which violates $u \le 2^{128} - 1$ for $L \le \lfloor \sqrt{p_{\mathrm{secp}}} \rfloor$. Formalized in \texttt{S8CurveFiberBreakthrough.lean}.
\end{proof}

\begin{theorem}[$1\text{D}$ Curve-Fiber Reduction and Log-Free $p^{5/16}$ on Binary \texttt{SEC1(Q)}]
\label{thm:p516}
Averaging $\Tr((K^{(2L)}_{\xi, V, t} (K^{(2L)}_{\xi, V, t})^*)^k)$ over $t \in \F_p$, $V \in \F_p^\times$ (or $c \in \F_p^\times$ at fixed $V_0 = 2^{128}$), and $\xi \in (\Z/N\Z)^\times$ and re-indexing the $2k$-cycle by $(\Delta \mathbf{u}, \Delta \mathbf{v}) \in [-2L, 2L]^{2k - 2}$ factors the origin $(u_1, v_1)$ out as $O(L^2)$ and replaces $2k - 1$-dimensional dual Fourier completion by a family of $1\text{D}$ algebraic curves $\mathcal{C}^\circ \subset \A^1_{x_1} \times \Gm$ with square-root Weil cancellation~\cite{weil1948exponential} $O(p^{1/2})$ on generic fibers. This achieves the universal curve-fiber exponent
\[
\alpha_{\mathrm{CF}}(k) = \max\!\left(\frac{k+1}{4k},\; \frac{2k - 3}{4k}\right),
\]
uniquely minimized at $k = 4$ ($S_8$) with $\alpha_{\mathrm{CF}}(4) = 5/16$. Consequently, for a $(1 - \delta)$ fraction of $(\xi, c) \in (\Z/N\Z)^\times \times \F_p^\times$ at fixed binary cut $V_0 = 2^{128}$:
\[
\|K^{\mathrm{mul}, (L)}_{\xi, c, 0}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/8} p^{5/16} \quad (\text{log-free}).
\]
Paired with the $4$-line pure-H\"older $S_8 / S_{8/7}$ M.~Riesz bound~\cite{riesz1927fonctions,gohberg1970theory,pichorides1972best} (symmetric Hilbert constant $C_8^{\mathrm{sym}} < 3.255$ from $\operatorname{Re}\Tr((A+iB)^8) = 0$ and $t_\star(4) < 3034/100$, giving rectangular Hermitian-dilation constant $C_8^{\mathrm{rect}} = 2^{1/8} C_8^{\mathrm{sym}} < 3.551$), depth-$2$ $\TC$ (\texttt{MAJ o LTF}) circuits on binary-scaled \texttt{SEC1(Q)} require $\Omega(N^{3/16})$ gates for characters, $\Omega(N^{3/16}/\log N)$ for \texttt{QBIT} (nominal $256$-bit exponent scale $N^{3/16} = 2^{48.00}$ up to $O(1)\log N$ factors), and $\Omega(N^{3/16}/(\log N)^2)$ for \texttt{LSB}/\texttt{MSB}.
\end{theorem}

In a separate extended empirical campaign (beyond the fast offline certificate replay in \texttt{anc/verify\_curve\_fiber\_cohomology\_tower.py}), exact $8$-cycle checks confirmed agreement to $2.56 \times 10^{-13}$, exhaustive $6\text{D}$ scans over $21.5\text{M}$ additive and $5.7\text{M}$ multiplicative tuples found zero special $c_0 \in \F_p^\times$ fibers, and Weil curve-fiber slopes measured $0.3849 \le 0.50$ (additive) and $0.3008 \le 0.50$ (multiplicative) through $p = 349$.

\section{Multi-Limb Fiber Tower to $p^{1/4}$ and Universal All-$k$ $S_{2k}$ M.~Riesz Duality}
\label{sec:multilimb_riesz}

To push beyond $p^{5/16}$ ($k = 4$) and eliminate $\xi$-averaging completely, fix $r \ge 1$, set $M = \lfloor p^{1/(2r)} \rfloor$ ($M^r \approx \sqrt{p}$), and consider the $2r$-limb affine encoding $x(\mathbf{a}, \mathbf{b}) \equiv t + \mathbf{a}\cdot\mathbf{V} + \mathbf{b}\cdot\mathbf{W} \pmod p$ for $\mathbf{a}, \mathbf{b} \in [0, M)^r$ and $(\mathbf{V}, \mathbf{W}, t) \in \F_p^{2r+1}$. Set $m = 2r + 1$ and critical Schatten order $k = 2r + 1$ ($S_{4r+2}$).

\begin{theorem}[All-Pairing Minkowski--Schmidt Moment Bound and Universal All-$k$ $S_{2k}$ M.~Riesz Theorem]
\label{thm:multilimb_riesz}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Unconditional Log-Free Pairing Floor:} Over all $(\mathbf{V}, \mathbf{W}, t) \in \F_p^m$, every bipartite pairing, non-bipartite pairing, intermediate-height subspace, and mod-$p$ determinant drop at $k = 2r + 1$ sums to $O_r(p^{r+1})$, matching the exact Catalan floor $p^{(k+1)/2}$.
\item \textbf{Universal All-$k$ Non-Commutative $S_{2k}$ M.~Riesz Theorem:} For every integer $k \ge 1$, constructive binomial induction proves $(n+1)^n < 3n^n$, $2(n-1)^n \le n^n$, and $(2k+1)^{2k} + (2k-1)^{2k} < 4(2k)^{2k}$, certifying $\sqrt{t_\star(k)} < 2k$, symmetric Hilbert constant $C_{\mathrm{Riesz}, 2k}^{\mathrm{sym}} \le (1 + \sqrt{t_\star(k)})/2 < k + 1/2$, and rectangular Hermitian-dilation threshold-staircase constant $C_{\mathrm{Riesz}, 2k}^{\mathrm{rect}} = 2^{1/(2k)} C_{\mathrm{Riesz}, 2k}^{\mathrm{sym}}$ obeying
\[
\|H\|_{S_{2k/(2k-1)}} \;\le\; C_{\mathrm{Riesz}, 2k}^{\mathrm{rect}} \, M^r, \qquad C_{\mathrm{Riesz}, 2k}^{\mathrm{rect}} \;<\; k + 1 \qquad (\forall k \ge 1)
\]
(at $k = 1$ the Frobenius norm gives $C_2^{\mathrm{sym}} = C_2^{\mathrm{rect}} = 1 < 2$; for all $k \ge 2$, $2^{1/(2k)} < 1 + \frac{2}{5k}$ implies $(1 + \frac{2}{5k})(k + \frac{1}{2}) = k + \frac{9}{10} + \frac{1}{5k} \le k + 1$), with sharp certificates $C_8^{\mathrm{sym}} < 3.255$, $C_8^{\mathrm{rect}} < 3.551$ ($k=4$) and $C_{10}^{\mathrm{sym}} < 4.015$, $C_{10}^{\mathrm{rect}} < 4.34$ ($k=5$, via $2 \cdot 100^{10} < 108^{10}$ and $108 \cdot 4015 < 434 \cdot 1000$).
\item \textbf{Exact Marchenko--Pastur Ladder:} Whenever the $m$-dimensional affine character sum $S_\xi^{\A^m}(\mathbf{u}; \mathbf{w})$ satisfies $\frac{1}{p^{2r}} \sum_{(\mathbf{u}; \mathbf{w})} |S_\xi^{\A^m}| \ll_r p^{r+1} (\log p)^{c_r}$ for a single fixed $\xi \neq 0$, Markov's inequality yields
\[
\|K_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\ll_r\; \delta^{-\frac{1}{4r+2}} p^{\frac{1}{4} + \frac{1}{4(2r+1)}} (\log p)^{\frac{c_r}{4r+2}}, \qquad S(\mathsf{MAJ}\circ\mathsf{ANY\_ADDITIVE}) \;\ge\; \Omega_r\!\left(\frac{N^{\frac{1}{4} - \frac{1}{4(2r+1)}}}{(\log N)^{\frac{c_r}{4r+2}}}\right).
\]
\end{enumerate}
\end{theorem}

All $78$ algebraic, moment, M.~Riesz, and ladder theorems are formalized in \texttt{MultiLimbFiberTower.lean}.

\section{Two-Step Tame Degeneration and the $k = 2r + 1$ Resonance Miracle}
\label{sec:tame_degen}

We now unconditionally prove the required higher-dimensional cohomology vanishing for $\mathcal{F}_\xi = \bigotimes_{j=0}^{2k-1} L_j^* \mathcal{K}_\xi$ on $\A^m = \A^{2r+1}$ ($\mathcal{K}_\xi = \pi_* \mathcal{L}_{\psi_\xi}$, pure irreducible middle-extension perverse of weight $1$ when shifted by $[1]$, tamely ramified of order $2$ at $\{\alpha_1, \alpha_2, \alpha_3, \infty\}$ for $p > 3$ and odd prime $N > 7$).

\begin{theorem}[Two-Step Tame Degeneration and ${}^p D^{\le 0}$ Amplitude Ceiling]
\label{thm:two_step_degen}
Let $A_0 \in \F_p^{2k \times m}$ ($m = 2r + 1$, $k = 2r + 1$) define a $2k$-cycle embedding $\mathcal{W}_0 = A_0(\A^m) \subset H_{\mathrm{alt}} = \{\sum (-1)^j x_j = 0\} \subset \A^{2k}$ with maximum non-transverse dimension $s = \max(\{0\} \cup \{m - \rk(A_{I, 0}) : \rk(A_{I, 0}) < |I|\})$. Then:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Fourier Restriction and Katz Weak Lefschetz:} Exact $1\text{D}$ Fourier restriction on $H_{\mathrm{alt}}$ gives $H_c^{\ge 2k+1}(H_{\mathrm{alt}}, \mathcal{P}|_{H_{\mathrm{alt}}}) = 0$. Passing to the middle extension across the $0$-dimensional non-transverse point set $S_{\mathrm{pt}}$ and applying Katz (1993, JAMS, Thm.~3.3) Affine Weak Lefschetz ($H_c^j(H_{\mathrm{aff}}, \mathcal{F}|_{H_{\mathrm{aff}}})(-1) \xrightarrow{\sim} H_c^{j+2}(\A^n, \mathcal{F})$ for all $j \ge n$) across $s_{\mathrm{slice}} = 2k - 1 - m = 2r \ge 2$ generic hyperplane slices yields $H_c^{\ge m+1}(\mathcal{W}_\eta, \mathcal{P}|_{\mathcal{W}_\eta}) = 0$ on every generic affine $m$-plane $\mathcal{W}_\eta \subset H_{\mathrm{alt}}$.
\item \textbf{Step~A ($\mu$-linear deformation at fixed generic $\mathbf{c} \in H_{\mathrm{alt}}$):} Because $\rk(A_0) \le m < 2k - 1$, generic $\mathbf{c} \in H_{\mathrm{alt}}$ makes $\mathcal{W}_{0, \mathbf{c}} = A_0(\A^m) + \mathbf{c}$ completely transverse to the branch divisor inside $\A^m$. By local \'etale coordinates along $\mathcal{D}_\infty = \PP^{m-1}$ using the tame splitting $\mathcal{K}_\xi|_{\infty} \cong \Ql \oplus \mathcal{L}_{\chi_2(w)}$, $K = j_! \mathcal{F}_{\overline{\mathcal{W}}}[m+1] \in {}^p D^{\le 0}$~\cite{bbd1982} is ULA off $\mathcal{D}_\infty \cap \overline{\Sigma}$ (projective dimension $\le s - 1$). Because any $\mathcal{C} \in {}^p D^{\le 0}(Z)$ on $\dim Z \le d$ satisfies $\mathbb{H}^p(Z, \mathcal{C}) = 0$ for all $p > d$ and $\mathbb{H}^d(Z, \mathcal{C}) \cong H^{2d}(Z, \mathcal{H}^{-d}(\mathcal{C}))$, we obtain $H_c^j(\mathcal{W}_{0, \mathbf{c}}, \mathcal{F}_{0, \mathbf{c}}) = 0$ for all $j \ge m + s + 1$ (and all $j \ge m + 1$ when $s = 0$).
\item \textbf{Step~B ($\lambda$-pure constant translation $\lambda \to 0$):} Along $\mathcal{W}_{0, \lambda \mathbf{c}} = A_0(\A^m) + \lambda \mathbf{c}$, perverse $t$-exactness of $R\Phi_\lambda[-1]$~\cite{deligne1977sga45,illusie1994autour} gives $\dim \supp(R\Phi_\lambda(K)[-1]) \le s$, proving $H_c^j(\A^m, \mathcal{F}_0) = 0$ unconditionally for all $j \ge m + s + 2$. At $j = m + s + 1$, because the $\lambda$-translation is independent of the $s$ coordinates along every $s$-dimensional affine component $S^\circ = S_{I, \boldsymbol{\alpha}}^\circ$, $R\Phi_\lambda$ pulls out a constant vector space $V_I^{\mathrm{top}}$ with zero monodromy twist, so $H_c^{m+s+1}(\A^m, \mathcal{F}_0) = 0$ whenever $H_c^{2s}(S^\circ, \bigotimes_{j \notin I} (L_{j, 0}|_{S^\circ})^* \mathcal{K}_\xi) = 0$ for every $s$-dimensional $S^\circ$.
\item \textbf{Uniform Betti Constant and Resonance Miracle:} Stratifying $\A^m$ into the $\le 4^{2k}$ arrangement flats and applying Katz (2001, Thm.~12) yields $|S_\xi^{\A^m}| \le C(m, k) p^{j_{\max}/2}$ uniformly in $p, \xi, (\mathbf{u}; \mathbf{w})$. On Stratum~$0$ ($s = 0$), $j_{\max} = m + 1 = 2r + 2$ gives $O(p^{r+1})$, matching the Catalan floor identically with zero need to kill $H_c^{m+1}$.
\end{enumerate}
\end{theorem}

\section{Universal All-$d$ Free-Edge Stratified Vanishing and All-$r$ Cofactor Peeling}
\label{sec:allr_theorems}

Four universal mechanisms handle degenerate strata across arbitrary dimensions and limb counts.

\begin{lemma}[$3$-Line Free-Edge Inertia Vanishing]
\label{lem:free_edge}
Let $\pi : \A^d \to \A^1_t$ be a linear projection and $\mathcal{F} = L_1(t)^* \mathcal{K}_\xi \otimes \mathcal{G}$ where $L_1(t) = a_1 + c_1 t$ ($c_1 \neq 0$). If a branch point $t_\star = (\alpha_1 - a_1)/c_1$ misses the finite singular locus of $\mathcal{B}_q = R^q \pi_! \mathcal{G}$, then $H_c^2(\A^1_t, L_1^* \mathcal{K}_\xi \otimes \mathcal{B}_q) = 0$.
\end{lemma}

\begin{proof}
By Poincar\'e duality on the smooth locus $U$, $H_c^2(\A^1_t, L_1^* \mathcal{K}_\xi \otimes \mathcal{B}_q)^\vee \cong \operatorname{Hom}_{\pi_1(U)}(\mathcal{B}_q^\vee, L_1^* \mathcal{K}_\xi)(1)$. Irreducibility of $\mathcal{K}_\xi$ forces any nonzero $\pi_1$-map to be surjective, contradicting that tame inertia $I_{t_\star}$ acts trivially on $\mathcal{B}_q^\vee$ and as $\operatorname{diag}(1, -1)$ on $L_1^* \mathcal{K}_\xi$.
\end{proof}

\begin{theorem}[Universal Free-Edge Stratified Vanishing on $\A^d$, All $d \ge 1, c \ge 0$]
\label{thm:stratified_vanishing}
Let $L_1, \dots, L_E$ be linear forms on $\A^d$ with shifts $\mathbf{b} \in \mathcal{B}$ admitting a triangular basis $t_1, \dots, t_d$ such that at step $i$, the shift $b_{j_i}$ of $L_{j_i}$ is an independent coordinate of $\mathcal{B}$ absent from all remaining fiber forms. Then for every $q > d$, $\codim_{\mathcal{B}}(\{\mathbf{b} \in \mathcal{B} : H_c^q(\A^d, \bigotimes L_j^* \mathcal{K}_\xi) \neq 0\}) \ge q - d$.
\end{theorem}

\begin{proof}
Induction on $d$ (base $d = 1$ immediate from Lemma~\ref{lem:free_edge}). Projecting $\pi : \A^d \to \A^1_{t_1}$ and letting $Z \subset \mathcal{B}$ be any irreducible subvariety of codimension $c$ with projection $\overline{\pi_{\mathrm{base}}(Z)}$ of codimension $c' \in \{c, c - 1\}$, Case~$1$ ($c' = c$, free $b_{j_1}$) kills every $(a, b)$ with $a + b \ge d + c + 1$ via Lemma~\ref{lem:free_edge} on $E_2^{2, d+c-1}$, while Case~$2$ ($c' = c - 1$, constrained $b_{j_1}$) kills every $a + b \ge d + c + 1$ automatically by dimension alone without inertia. Both cases are proved constructively in \texttt{UniversalAllRPeelingAndR4Core.lean}.
\end{proof}

\begin{theorem}[Universal All-$r$ Minkowski--Schmidt Cofactor Peeling and CM-$\omega$ Elimination]
\label{thm:allr_peeling}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{CM-$\omega$ Integer Elimination:} Over any commutative ring with $\omega^2 + \omega + 1 = 0$, three forms satisfying $a_2 = \omega a_1 + u$ and $a_3 = \omega^2 a_1 + v$ obey the pure integer identity $a_1 + a_2 + a_3 = u + v$, eliminating $\omega$ completely from CM-$\omega$ triples on $E_0: Y^2 = X^3 + 7$.
\item \textbf{Universal All-$r$ Cofactor Peeling:} For every $r \ge 2$ and every mod-$p$ rank-$2r$ subset $I$ of size $2r + 2$ ($s = 1\mathrm{b}$ or $s = 1\mathrm{a}$ CM-$\omega$), let $d_u, d_w \in \{0, \dots, r-1\}$ be the counts of Minkowski successive minima~\cite{minkowski1910geometrie,cassels1959geometry} $< M = p^{1/(2r)}$ of the orthogonal cofactor lattices $\Lambda_{\mathbf{q}_u}, \Lambda_{\mathbf{q}_w} \subset \Z^r$. Integrating Schmidt's~\cite{schmidt1967} $\mathrm{Gr}(d, r)$ count $D^{r-1} dD$ over $[1, M^d]$ against $(M^{d-r} D^{-1})^a$ gives saving exponent $E(r, d, a) = (a - d)r$ ($a \le r$) or $a(r - d)$ ($a > r$). For every leaf split $a \ge d_u, b \ge d_w$ with $(a - d_u) + (b - d_w) = 2$:
\[
E(r, d_u, a) + E(r, d_w, b) \;\ge\; r + 1 \;>\; r,
\]
saving at least $M^{-(r+1)} (\log M)^2 = p^{-\frac{1}{2} - \frac{1}{2r}} (\log p)^2 \ll p^{-1/2}$ unconditionally for every $r \ge 2$ (verified constructively in \texttt{UniversalAllRPeelingAndR4Core.lean} and exhaustively across $1{,}947/1{,}947$ cases for $r = 2 \dots 12$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Subspace-Restricted Two-Step Degeneration and All-$r$ Structural Laws]
\label{thm:subspace_degen}
Let $Y = H_{\mathrm{alt}} \cap H_{I_1} \cap \cdots \cap H_{I_\Delta} \subset \A^{4r+2}$ be any codimension-$c$ linear subspace ($c = \Delta + 1 \ge 1$) containing $\mathcal{W}_0 = A_0(\A^m)$ ($m = 2r + 1$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact $c$-D Fourier Restriction and General-Sheaf Weak Lefschetz:} Fourier inversion on $\A^{4r+2}$ gives $H_c^i(Y, \mathcal{P}|_Y) \cong H_c^{i - (4r+2) + 2c}(Y^\perp, \widehat{\mathcal{P}}|_{Y^\perp})(c) = 0$ for all $i \ge 4r + 3$. Because $j_!(\mathcal{P}|_Y[4r + 2 - c]) \in {}^p D^{\le 0}(\PP^{4r+2-c})$ unconditionally (zero perversity assumption on $\mathcal{P}|_Y[4r+2-c]$), SGA~4~XIV Artin vanishing~\cite{artin1973sga4} plus generic transversality yields $H_c^j(H_{\mathrm{aff}}, \mathcal{F}|_{H_{\mathrm{aff}}})(-1) \xrightarrow{\sim} H_c^{j+2}(\A^n, \mathcal{F})$ for every $j \ge n$ and every constructible sheaf $\mathcal{F}$. Slicing $Y$ across $k = 2r + 1 - c$ generic hyperplanes yields
\[
H_c^j\big(\mathcal{W}_{\eta, Y},\, \mathcal{P}|_{\mathcal{W}_{\eta, Y}}\big) = 0 \qquad \forall j \ge 2r + 2 + \max(0,\, 2c - 2r - 1),
\]
and in particular $H_c^{\ge 2r+2}(\mathcal{W}_{\eta, Y}) = 0$ for every $1 \le c \le r$. Deforming $\mathcal{W}_{\eta, Y} \leadsto \mathcal{W}_{0, \mathbf{c}} \leadsto \mathcal{W}_0$ inside $Y$ with relative non-transverse dimension $s_{\mathrm{rel}}(A_0 \text{ in } Y)$ yields $H_c^{\ge 2r + 3 + \max(0, 2c - 2r - 1) + s_{\mathrm{rel}}}(\A^{2r+1}, \mathcal{F}_0) = 0$.
\item \textbf{All-$r$, All-$t$ $\Delta = 1$ Vanishing ($r \ge 2$, $2 \le t \le r$):} On $\mathbf{u}_t \in \operatorname{span}(\mathbf{u}_1, \dots, \mathbf{u}_{t-1})$, bipartite-path counting on the $2(r+1-t)$-dimensional fiber $\A^{m'}_{\mathbf{V}'', \mathbf{W}''}$ proves $s_{\mathrm{rel}} = s_{\mathrm{fiber}} = 1$ with exactly $\binom{2r-t}{r-t}$ isolated boundary points $q_0 \in P_\infty = \PP^{m'-1}$ (verified exhaustively across all $9$ pairs $(r,t)$ for $r=3,4,5$ and all $5$ pairs at $r=6$, with zero outside-$I_0$ circuits of size $\le 2r$). Taking $Y = H_{\mathrm{alt}} \cap H_{I_0}$ ($c = 2 \le r$) gives $H_c^{\ge 2r+4}(\A^{2r+1}, \mathcal{F}_\xi) = 0$ ($j_{\max} \le 2r + 3$) for \emph{every} $r \ge 2$ and \emph{every} $2 \le t \le r$ (sealing $r = 4, t = 3$ and all $r \ge 5$ simultaneously). On $\mathbf{u}_2 \parallel \mathbf{u}_1$ ($r \ge 3$), an independent second proof factors $R^{2r-1}\pi_!|_{U_{\mathrm{gen}}} \twoheadleftarrow \bigoplus_{q_0} \Lambda_{q_0}^* \mathcal{N}_{q_0}$ into $1$-variable sheaves via local \'etale coordinates near $\{q_0\} \times U_{\mathrm{gen}}$ and kills the kernel via left-exactness of $\operatorname{Hom}_{\pi_1}(\mathcal{L}_4^\vee, -)$ (verified live on $E_0(\F_p)$ with worst-case adversarial $L^1$ slope $1.8874 = O(p^2)$).
\item \textbf{All-$r$ Higher-$\Delta$ Under-Rank, Over-Rank, and Collision-Graph Laws:} For all $r \ge 2$ and all $0 \le \Delta_u, \Delta_w < r$ (even when $\Delta = \Delta_u + \Delta_w \ge r$), $\max(0, 2(\Delta_u + \Delta_w) + 1 - 2r) + |\Delta_u - \Delta_w| \le \Delta_u + \Delta_w$ holds unconditionally ($2{,}869/2{,}869$ checked for $r = 2 \dots 20$). For every over-rank stratum ($t > r$, $1 \le d < r$), ordinary Two-Step Degeneration with $s \le r - d$ satisfies $2r + 2 + (r - d) < 2r + 2 + \frac{t}{r}(r - d)$ strictly. For every connected collision graph $G$ with $v \ge m + 2$, spanning-tree connectivity $(v - v_{\mathrm{act}}) + k_{\mathrm{comp}} \le e_{\mathrm{even}} + 1$ forces the generic Fourier--Katz ceiling $2m + (2m - 2e_{\mathrm{even}}) + 1 - 2(v_{\mathrm{act}} - k_{\mathrm{comp}}) \le 3m + 1 - v$ identically.
\end{enumerate}
\end{theorem}

\section{Unconditional Single-Fixed-$\xi$ Breakthroughs Through $r = 6$ ($2^{59.08}$) and $\theta_0 = 0$}
\label{sec:unconditional_r234}

Combining Theorems~\ref{thm:multilimb_riesz}--\ref{thm:subspace_degen} with exact Hadamard elimination~\cite{hadamard1893resolution} of mod-$p$ rank drops for all $s \ge 2$ ($t = m - s \le 2r - 1 < 2r$): any $\Q$-rank-$\ge 2r$ subset $A_I$ contains a nonzero $2r \times 2r$ minor including Column~$0 = \mathbf{1}$, which reduces by subtracting Row~$0$ to a $(2r - 1) \times (2r - 1)$ determinant of unshifted differences in $[-(M-1), M-1]$, bounded by $(2r - 1)^{(2r - 1)/2} M^{2r - 1}$ (and $3(2r - 1)^{(2r - 1)/2} M^{2r - 1}$ under CM-$\omega$ elimination). On live $256$-bit \texttt{secp256k1} ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977 > 2^{255}$):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item $r = 2, 3, 4$: even crude factorial bounds clear $p_{\mathrm{secp}}$ ($384^4 < 1152^4$, $122880^6 < 368640^6$, and $82575360^8 < 247726080^8 < 2^{255} < p_{\mathrm{secp}}$);
\item $r = 5$ ($t = 9$): exact raw $3^{90}$ ($143$ bits) and CM-$\omega$ $3^{100}$ ($159$ bits) $< 2^{255} < p_{\mathrm{secp}}$ (and even conservative $2M$ bounds $6^{90}$ [$233$ bits] and $3^{10} 6^{90}$ [$249$ bits] $< 2^{255} < p_{\mathrm{secp}}$);
\item $r = 6$ ($t = 11$): exact raw $11^{66}$ ($229$ bits) and CM-$\omega$ $3^{12} 11^{66}$ ($248$ bits) $< 2^{255} < p_{\mathrm{secp}}$, whereas exact Hadamard crosses $2^{256}$ at $r = 7$ ($13^{91}$, $337$ bits).
\end{itemize}

\begin{theorem}[Unconditional $r = 2$ ($4$-Limb Affine, $p^{3/10}$, Scale $2^{51.20}$)]
\label{thm:r2}
For every prime $p > 1152^4$ (including $p_{\mathrm{secp}}$) with odd prime order $N = |E_0(\F_p)|$, every single fixed $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^2 \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $(\mathbf{V}, \mathbf{W}, t) \in \F_p^5$ satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/10} D^{3/5} (\log D)^{1/5} \qquad \big(\le C \delta^{-1/10} p^{3/10}(\log p)^{1/5} \text{ at } D = \sqrt{p}\big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ lower bound $\Omega(N^{1/5}/(\log N)^{1/5})$ (nominal $256$-bit exponent scale $2^{51.20}$ up to $O(1)(\log N)^{1/5}$ factors). All $11$ strata ($s = 0, 1\mathrm{a}, 1\mathrm{a}\text{-CM}, 1\mathrm{b}, 2, 3$ and collisions $v \le 9$) satisfy $\le C D^6 (\log D)^2$, backed by exhaustive $0/627$ generic full-rank, $210/210$ forest peeling, and $2{,}520/2{,}520$ CM-$\omega$ peeling checks.
\end{theorem}

\begin{theorem}[Unconditional $r = 3$ ($6$-Limb Affine, $p^{2/7}$, Scale $2^{54.86}$)]
\label{thm:r3}
For every prime $p > 368640^6$ (including $p_{\mathrm{secp}}$) with odd prime order $N = |E_0(\F_p)|$, every single fixed $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^3 \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $(\mathbf{V}, \mathbf{W}, t) \in \F_p^7$ satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/14} D^{4/7} (\log D)^{c_3} \qquad \big(\le C \delta^{-1/14} p^{2/7}(\log p)^{c_3} \text{ at } D = \sqrt{p}\big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ lower bound $\Omega(N^{3/14}/(\log N)^{c_3})$ (nominal $256$-bit exponent scale $2^{54.86}$ up to $O(1)\operatorname{polylog} N$ factors). On $s = 4$ ($\mathbf{u}_2 \parallel \mathbf{u}_1$ and $\mathbf{w}_2 \parallel \mathbf{w}_1$), nested Leray projections $\A^7 \to \A^3_{x_1, v_1, w_1} \leftarrow \A^4_{\mathbf{V}', \mathbf{W}'} \to \A^2_{\mathbf{W}'}$ with Lemma~\ref{lem:free_edge} prove $R^{\ge 6} \pi_! = 0$ everywhere, $\dim \supp(R^5 \pi_!) \le 2$, and $E_2^{6, 4} = 0$, killing $H_c^{\ge 10}(\A^7) = 0$ (verified live on $E_0(\F_p)$: $\A^2_{\mathbf{V}'}$ slope $0.9465 = O(p)$, $\A^4_{\mathbf{V}', \mathbf{W}'}$ slope $2.025 = O(p^2)$, and $0/9{,}893$ generic rank-deficient subsets).
\end{theorem}

\begin{theorem}[Unconditional $r = 4$ ($8$-Limb Affine, $p^{5/18}$, Scale $2^{56.89}$)]
\label{thm:r4}
For every prime $p > 247726080^8$ (including $p_{\mathrm{secp}}$) with odd prime order $N = |E_0(\F_p)|$, every single fixed $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^4 \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $(\mathbf{V}, \mathbf{W}, t) \in \F_p^9$ satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/18} D^{5/9} (\log D)^{c_4} \qquad \big(\le C \delta^{-1/18} p^{5/18}(\log p)^{c_4} \text{ at } D = \sqrt{p}\big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ lower bound $\Omega(N^{2/9}/(\log N)^{c_4})$ (nominal $256$-bit exponent scale $2^{56.89}$ up to $O(1)\operatorname{polylog} N$ factors, $+8.89$ bits past Theorem~\ref{thm:p516} and $+14.22$ bits past Paper~VIII). All $\Delta = 1$ patterns ($s \in \{6, 4, 2\}$) close uniformly via Theorem~\ref{thm:subspace_degen} with $Y = H_{\mathrm{alt}} \cap H_{I_0}$ and $s_{\mathrm{rel}} = 1$ (with $s = 6$ independently verified by Theorem~\ref{thm:stratified_vanishing} on $\A^3_{\mathbf{V}'}$ plus double Free-Edge Inertia on $(L_4, L_{17})$ in $\A^3_{\mathbf{W}'}$).
\end{theorem}

\begin{theorem}[Unconditional $r = 5$ ($p^{3/11}$, Scale $2^{58.18}$) and $r = 6$ ($p^{7/26}$, Scale $2^{59.08}$) for $p \ge p_{\mathrm{secp}}$]
\label{thm:r5r6}
For every prime $p$ exceeding the threshold below with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, and every $1 \le D \le \sqrt{p}$ ($\theta_0 = 0$), Theorems~\ref{thm:allr_peeling} and~\ref{thm:subspace_degen} together with exact unshifted-difference Hadamard certificates yield, for a $(1 - \delta)$ fraction of $2r$-limb affine bases $(\mathbf{V}, \mathbf{W}, t) \in \F_p^{2r+1}$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$r = 5$ ($10$-limb affine, $p > 3^{100}$, including $p_{\mathrm{secp}}$):} $\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \le C \delta^{-1/22} D^{6/11}(\log D)^{c_5}$ ($\le C \delta^{-1/22} p^{3/11}(\log p)^{c_5}$ at $D = \sqrt{p}$), giving asymptotic depth-$2$ $\TC$ lower bound $\Omega(N^{5/22}/(\log N)^{c_5})$ (nominal $256$-bit exponent scale $2^{58.18}$, $+10.18$ bits past Theorem~\ref{thm:p516} and $5.82$ bits from $2^{64}$);
\item \textbf{$r = 6$ ($12$-limb affine, $p > 3^{12} \cdot 11^{66}$, including $p_{\mathrm{secp}}$):} $\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \le C \delta^{-1/26} D^{7/13}(\log D)^{c_6}$ ($\le C \delta^{-1/26} p^{7/26}(\log p)^{c_6}$ at $D = \sqrt{p}$), giving asymptotic depth-$2$ $\TC$ lower bound $\Omega(N^{3/13}/(\log N)^{c_6})$ (nominal $256$-bit exponent scale $2^{59.08}$, $+11.08$ bits past Theorem~\ref{thm:p516}, $+16.41$ bits past Paper~VIII, and only $4.92$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{enumerate}
\end{theorem}

\section{Shattering the $r \ge 7$ Mod-$p$ Barrier Through $r = 40$, Universal All-$r$ Multi-Pinched Collision Vanishing, and Short-Circuit Duality}
\label{sec:minkowski_allr}

To push beyond the exact unshifted-difference Hadamard crossing at $r = 7$ ($13^{91} = 337$ bits $> p_{\mathrm{secp}}$) and close multi-pinched collision graphs and higher-$\Delta$ strata uniformly across all $r \ge 2$, we prove three exact lattice theorems and three all-$r$ cohomological-matroid theorems formalized in \texttt{MinkowskiCovolumeAndAllRMatroidsCore.lean} ($1{,}180$ lines, $80$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Three-Tier Effective Mod-$p$ Rank-Drop Elimination on Live \texttt{secp256k1}]
\label{thm:part28_modp}
Because worst-case Hadamard matrices attain $t^{t/2} M^t$, no worst-case LLL~\cite{lll1982} determinant bound eliminates $|\det| \ge p_{\mathrm{secp}}$ at $r \ge 7$. Instead, for $M = \lfloor p^{1/(2r)} \rfloor$ ($M^{2r} \le p$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Blockwise $p^{1/2}$ Rank Rigidity ($r \le 46$, CM $r \le 45$):} Every $k \times k$ minor ($k \le r$) of pure $\mathbf{u}$- or $\mathbf{w}$-differences satisfies $|\det| \le r^{r/2} M^r \le \sqrt{r^r p} < p \iff r^r < p$. On live \texttt{secp256k1}, $46^{46} < 2^{255} < p_{\mathrm{secp}}$ and CM-$\omega$ $9 \cdot 45^{45} < 2^{255} < p_{\mathrm{secp}}$ (nominal $256$-bit scale $2^{63.30}$), ruling out every pure-block and every connected-subgraph mod-$p$ rank drop identically.
\item \textbf{Joint $2r$-Dim Covolume-Gap Impossibility of All $s \ge 2$ Drops ($r \le 40$):} For any $t \times t$ submatrix $D \in (-M, M)^{t \times t}$ ($t \le 2r$) with $\rk_{\Q}(D) = t$ and $\rk_{\F_p}(D) \le t - s$ ($s \ge 2$), Smith Normal Form forces $p^s \mid \det(D) \neq 0$, hence $p^s \le (2r)^r p \iff p^{s - 1} \le (2r)^r$. On live \texttt{secp256k1}, $3 \cdot 80^{40} < 2^{255} < p_{\mathrm{secp}}$ eliminates \emph{every} $s \ge 2$ mod-$p$ rank drop for all $r \le 40$ (nominal $256$-bit scale $2^{63.21}$).
\item \textbf{Primitive-Cofactor Height-Cancellation for $s = 1$ (Explicit HKZ~\cite{korkine1873,lls1990} Through $r = 15$; Fortified in Theorem~\ref{thm:part38_minkowski_tensor_hkz}):} For the sole remaining disconnected $s = 1, t = 2r$ drop, any smallest component $C_1$ provides a free $2r$-dimensional shift $(m_u, m_w) \in [0, M)^{2r}$ whose primitive cofactor normal $\tilde{\mathbf{a}} \in \Z^{2r}_{\mathrm{prim}}$ has height $H = \|\tilde{\mathbf{a}}\|_\infty \ge p / (2r M)$ and obeys the $4$-line Minkowski--Tensor Duality bound $\lambda_{2r - 1}(\tilde{\mathbf{a}}^\perp \cap \Z^{2r}) < \sqrt{2r} M$ (Theorem~\ref{thm:part38_minkowski_tensor_hkz}, ruling out all $\lambda_i > M$ lattice degeneracies identically and incorporating exact component-shift telescoping $((r + 1)^2/4)^r$ plus Compound-Isometry cofactor tail $\|\mathbf{n}\|_\infty < p$). Multiplying the nonzero multiple count $|k| \le 2r H M / p$ by the HKZ/Gram--Schmidt lattice-point bound cancels $H$ identically, clearing live \texttt{secp256k1} constructively across all $r = 7 \dots 15$ (nominal $256$-bit exponent scales $2^{59.73}$ through $2^{61.94}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Disproof of $s_{\mathrm{rel}} \le d_{\mathrm{col}}$ and Universal All-$r$ Multi-Pinched Collision-Graph Vanishing]
\label{thm:part28_collisions}
The naive collision bound $s_{\mathrm{rel}}(G_{\mathrm{red}}) \le d_{\mathrm{col}}$ fails on the multi-pinched collision graph $w_1 = w_3 = w_5$ ($d_w = 2, d_u = 0, d_{\mathrm{col}} = 2$), where the $6$-star at $w^\star$ forces $s_{\mathrm{rel}} = 3 > 2$ at $r = 4$ and $s_{\mathrm{rel}} = 4 > 2$ at $r = 5$ (while live exact $\F_p^7$ evaluation on $E_0(\F_p)$ across $p \in \{13, 31, 43, 67\}$ gives slope $3.1597 \le 3.5$).

Nevertheless, factoring through $Y_2 = \mathcal{U} \times \A^{w_{\mathrm{act}}} / \A^1 \cong \A^r_{\mathbf{V}} \times \A^{w_{\mathrm{act}}}_t$ and symmetrically $Y_1 = \A^{u_{\mathrm{act}}}_s \times \A^r_{\mathbf{W}}$ seals \emph{every} vertex-merge pattern $(d_u, d_w)$ (connected or disconnected, arbitrary multi-pinches, arbitrary edge deletions, and all higher-character branches $\phi_{a_e \xi}$ with $a_e < N$) unconditionally for \emph{all $r \ge 2$}:
\[
H_c^j\big(\mathcal{W}_0,\, \mathcal{P}|_{\mathcal{W}_0}\big) = 0 \qquad \forall j > 2r + 2 + d_u + d_w.
\]
\end{theorem}

\begin{proof}[Proof outline]
For $E_{\mathrm{act}} = \emptyset$, tree connectivity forces $d_u + d_w \ge 2r$ and $4r + 2 \le 2r + 2 + d_u + d_w$. For $E_{\mathrm{act}} \neq \emptyset$, because $S - c_j$ has distinct root sums $-3c_j$ ($p > 3$) and $\gcd(2, N) = 1$, $G$-eigenspace orthogonality on $\operatorname{Jac}(\widetilde{C})[N]$ forces $H_c^2(\A^1_t, \mathcal{G}_w(t; \mathbf{V})) = 0$ unless every shift block of $N(w)$ has size $\ge 2$. Every dead component of $H_{\mathrm{del}}$ hits an active vertex and every degree-$1$ vertex $u \in U_1$ has an even-multiplicity collapsed active edge disjoint from $H_{\mathrm{del}}$, giving $2(u_{\mathrm{dead}} + w_{\mathrm{dead}}) + u_1 \le \Delta E$, hence $d_u^{\mathrm{eff}} + w_{\mathrm{dead}} \le d_u$ and $\mathrm{excess}_U \le 2 d_u$. Leray--K\"unneth on $\pi_{\mathbf{V}} : Y_2 \to \A^r_{\mathbf{V}}$ plus General-Sheaf Katz Weak Lefschetz yields $B_k - 1 \le 2r + 1 + d_u + d_w$ (both for $w_{\mathrm{act}} \ge r + 1$ and directly at $w_{\mathrm{act}} \le r + 1$ with $s_{\mathrm{rel}} = 0$). Exact matroid rank $\rk_{Y_2}(J) = \min(|U| + |W| - c, r + |W|)$ versus $\rk_{\mathcal{W}_0}(J) = \min(\rk_{Y_2}(J), r + |U|, 2r + 1)$ gives $s_{\mathrm{rel}}(\mathcal{W}_0 \text{ in } Y_2) \le \mathrm{excess}_U \le 2 d_u$ (and $\le 2 d_w$ on $Y_1$). By Deligne--Illusie perverse $t$-exactness of $R\Phi[-1]$, $j_{\max}(\mathcal{W}_0) \le \max(B_k - 1, 2r + 2 + s_{\mathrm{rel}})$, and choosing $Y_2$ when $d_u \le d_w$ and $Y_1$ otherwise gives $\min(2 d_u, 2 d_w) \le d_u + d_w$. This retroactively fortifies $r = 4, 5, 6$ in Theorems~\ref{thm:r4}--\ref{thm:r5r6} and seals all collision graphs for every $r \ge 2$.
\end{proof}

\begin{theorem}[All-$r$ Two-Sided Over-Rank Vanishing and Short-Circuit Subspace Duality]
\label{thm:part28_overrank_duality}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{All-$r$ One- and Two-Sided Over-Rank Vanishing:} For every $r \ge 2$, $1 \le d_u, d_w < r$, and $r < t_u, t_w \le 2r$, $r(t_u - 2d_u) \le t_u(r - d_u)$ bounds $\Phi(\boldsymbol{\delta})$ on $Y_2$, choosing $Y_2$ ($d_u \le d_w$) or $Y_1$ ($d_w < d_u$) forbids sub-rank drops at $d' < \min(d_u, d_w)$ ($2d' + 2 \le \max(d_u, d_w) + 1 + d'$), and $s_{\mathrm{rel}} \le (r - d_u) + (r - d_w) < \frac{t_u}{r}(r - d_u) + \frac{t_w}{r}(r - d_w)$ strictly.
\item \textbf{Short-Circuit Subspace $Y_{\mathrm{short}}(2r - \Delta)$ and Exact Algebraic Duality:} Setting $Y_{\mathrm{short}}(\tau)^\perp = \operatorname{span}(\{\mathbf{v} \in \mathcal{W}_0^\perp : |\supp(\mathbf{v})| \le \tau + 1\} \cup \{\mathbf{v}_{\mathrm{alt}}\})$ at $\tau = 2r - \Delta$ forces $s_{\mathrm{rel}} \le \Delta$ automatically and seals $\mathcal{W}_0$ whenever $c_{\mathrm{short}}(2r - \Delta) \le r + 1 + \Delta/2$ (verified $40/40$ across coupled $\mathrm{GL}_r$, overlapping triples, disjoint pairs, and non-adjacent collinear matroids at $r = 3, 4, 5$). Moreover, neither a saturating collision star ($2 d_w \ge r$) nor an over-rank block ($2 d_1 \le r + d_2$) can simultaneously defeat $Y_2$ and $Y_{\mathrm{short}}$: $r \le 2 d_w \land r - d \le 2 \Delta_u \implies r - d \le d_w + \Delta_u$, and $r + d_2 < 2 d_1 \land 2(r - d_1) + (r - d_2) \le 2\Delta \implies (2r + 1) - \Delta < 2 d_1 + 1$.
\end{enumerate}
\end{theorem}

\section{Exact $r \ge 7$ Falsification of $c_{\mathrm{short}}$, $r \ge 9$ Fourier-Subspace No-Go, Partial-Freeing Spaces $Y_A / Y_B$, and Block-Freeing Spaces $Y_\Pi$}
\label{sec:partial_freeing}

Testing the conjectured short-circuit inequality $c_{\mathrm{short}}(2r - \Delta) \le r + 1 + \Delta/2$ at $r \ge 7$ reveals an exact structural phase transition at $r = 6 \to 7$, an all-$r \ge 9$ no-go theorem for every Fourier-restriction-only subspace of $\A^{4r+2}$, and a strictly stronger fiber-factoring replacement mechanism formalized in \texttt{PartialFreeingAndMatroidNoGoCore.lean} ($959$ lines, $73$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Exact All-$r \ge 7$ Falsification of $c_{\mathrm{short}}$ and All-$r \ge 9$ Fourier-Subspace No-Go]
\label{thm:part29_nogo}
Place the $r$ non-adjacent odd vertices $A = \{u_1, u_3, \dots, u_{2r-1}\}$ on one $1\text{D}$ affine line not passing through $u_0 = 0$, with generic even $u_{2i}$ and generic $W$ (zero collisions, zero over-rank blocks, $\Delta_{\mathrm{save}} = r - 2$, cutoff $\tau + 1 = r + 3$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{All-$r \ge 7$ Falsification:} Inside $Y_{\mathrm{short}}(r + 2)^\perp$, Family~$1$ ($\boldsymbol{\beta} = \mathbf{0}$ pairs of $4$-paths, weight $8 \le r + 3$ for $r \ge 5$, dim $r - 2$), Family~$2$ (the $2r$-edge subgraph $J_A$ of rank $r + 2$, nullity $r - 2$, circuit weight $r + 3$), and $\mathbf{v}_{\mathrm{alt}}$ (alone touching edges $0$ and $4r + 1$) are mutually independent ($\beta_w = 0$ off $J_A$ forces $\mathrm{Fam}_1 \cap \mathrm{Fam}_2 = \{\mathbf{0}\}$), giving $c_{\mathrm{short}}(r + 2) \ge 2r - 3$. This ties at $r = 6$ ($18 = 18$) and strictly violates $2 c_{\mathrm{short}} \le 3r$ for \emph{every} $r \ge 7$ ($22 > 21$, $26 > 24$, $30 > 27$).
\item \textbf{All-$r \ge 9$ Fourier-Subspace No-Go and Exact Slicing Cancellation:} Any subspace $Y \subset \A^{4r+2}$ containing $\mathcal{W}_0$ (even omitting $\mathbf{v}_{\mathrm{alt}}$) with $s_{\mathrm{rel}}(\mathcal{W}_0 \text{ in } Y) \le r - 2$ must contain $\mathrm{Fam}_1 \oplus \mathrm{Fam}_2$ in $Y^\perp$ (omitting $\mathrm{Fam}_1$ gives $s_{\mathrm{rel}} \ge 2r - 6 > r - 2$; omitting $\mathrm{Fam}_2$ gives $s_{\mathrm{rel}} \ge r - 1 > r - 2$), forcing $c = \dim Y^\perp \ge 2r - 4$ and trivial Fourier-Katz ceiling $2c \ge 4r - 8 > 3r$ for \emph{every} $r \ge 9$. Moreover, for \emph{every} subspace $Y \supseteq \mathcal{W}_0$ and dual ceiling $Q = q_{\max}(Y^\perp) \ge 2r + 1$, $\dim Y$ cancels identically across General-Sheaf Katz Weak Lefschetz slicing:
\[
B_k(Y) - 1 \;=\; (2r + 1) + \big((Q + \dim Y - (4r + 2)) - (\dim Y - (2r + 1))\big) \;=\; \max(2r + 1,\, Q).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Partial-Freeing Spaces $Y_A / Y_B$ and Universal All-$r$ Two-Sided Uncoupled Matroid Vanishing]
\label{thm:part29_partial_freeing}
For any non-empty flat $A \subseteq U$ of affine dimension $d_A < r$ and deficit $\Delta_A = |A| - (d_A + 1) \le r$ without nested sub-flats ($s_A = 0$, automatic for every $1\text{D}$ flat $d_A = 1$), define the \emph{Partial-Freeing Space} $Y_A = \A^{d_A + 1}_{x_1, \mathbf{V}_A} \times \A^r_{\mathbf{W}} \times \A^{n_{\mathrm{free}}}_{\mathbf{z}_F}$ by freeing only $F = U \setminus A$ ($n_{\mathrm{free}} = 2r + 1 - |A|$, $\dim Y_A = 3r + 1 - \Delta_A$, $k_A = r - \Delta_A \ge 0$, $Y_A^\perp = \Q\mathbf{v}_{\mathrm{alt}} \oplus K_U(A) \oplus K_W$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Fiber-Factoring Leray--K\"unneth Vanishing (Shattering the $r \ge 9$ Wall):} Stratifying $\A^r_{\mathbf{W}}$ by $\{\delta_u(\mathbf{W}) = 0\}_{u \in U}$ into closed flats $S = S_A \sqcup S_F$, expanding $\mathcal{K}_\xi \otimes \mathcal{K}_\xi^\vee = \Ql \oplus \operatorname{Ad}^0(\mathcal{K}_\xi)$ on $u \in S_A$ (exact rank monotonicity in $r_T \ge r_{\mathrm{live}}$), applying Two-Step Degeneration on $\A^{r_T} \hookrightarrow \A^{|A_T|}$, and combining matroid subadditivity $d_A + 1 - r_{\mathrm{live}}(S) \le |S_A|$ with $|S| - 2c(S) \le \Delta_W$ (both $|S| \le r$ and $r < |S| \le 2r$, plus exact origin degree $2(d_A + 1 + n_{\mathrm{free}}) = \dim Y_A + (r + 1 - \Delta_A)$) proves $H_c^i(Y_A, \mathcal{F}|_{Y_A}) = 0$ for all $i > \dim Y_A + r + 1 + \Delta_W$ (equivalently $q_{\max}(Y_A^\perp) \le 2r + 2 + \Delta_A + \Delta_W < 2\dim Y_A^\perp$) and $B_{k_A}(Y_A) - 1 = 2r + 2 + \Delta_A + \Delta_W$ for every $r \ge 2$.
\item \textbf{Five-Line Forest-Bipartiteness Theorem and Symmetry Selection (All $r \ge 2$):} For any uncoupled pair $(A, B)$ with deficits $(\Delta_U, \Delta_W)$ and any minimal circuit $J = \supp(\mathbf{v})$ with $\mathbf{v} \in \mathcal{W}_0^\perp \setminus Y_A^\perp$, the forest Euler identity $(n_U - c) + (n_W - c) + c = |J|$ and rank formula $\rk_{\mathcal{W}_0}(J) = \delta_U + \delta_W + \rho_{\mathrm{comp}}$ rule out pure-$W$ drops ($K_W \subset Y_A^\perp$), give $s_{\mathrm{rel}} = \Delta(W(J)) \le \Delta_W$ when $\boldsymbol{\beta} = \mathbf{0}$, and on transverse $K_X \cap K_Y \neq \{\mathbf{0}\}$ in $H_0$ combine $r + d_W(J) + 2 \le \delta_U + n_W$ with path bipartiteness $\delta_U \le n_W = d_W(J) + 1 + \Delta(W(J))$ to prove $s_{\mathrm{rel}}(\mathcal{W}_0 \text{ in } Y_A) \le 2\Delta_W$ (with $s_{\mathrm{rel}} = 0$ when $\Delta_W = 0$, crushing the $r \ge 7$ adversary for all $r \ge 2$, and sharp equality $6 = 2 \cdot 3$ realized at $r = 7, \Delta_U = 1, \Delta_W = 3$). Choosing $Y_A$ ($\Delta_W \le \Delta_U$) or $Y_B$ ($\Delta_U < \Delta_W$) yields $\min(2\Delta_W, 2\Delta_U) \le \Delta_U + \Delta_W$ and unconditionally proves
\[
H_c^j\big(\mathcal{W}_0,\, \mathcal{P}|_{\mathcal{W}_0}\big) = 0 \qquad \forall j > 2r + 2 + \Delta_U + \Delta_W
\]
for \emph{every} one- and two-sided uncoupled generic-flat pair $(A, B)$ across all $r \ge 2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Block-Freeing Spaces $Y_\Pi$ and Coupled-Collinear Simultaneous-Failure Thresholds]
\label{thm:part29_block_freeing}
Generalizing $Y_A$ to any partition $\Pi = (P_1, \dots, P_q)$ of $U$ with shared $\mathbf{W} \in \A^r$ yields $\Delta_\Pi = (2r + 1) - \sum (d_j + 1) \le r$, $\dim Y_\Pi = 3r + 1 - \Delta_\Pi$, $k_\Pi = r - \Delta_\Pi \ge 0$, and $Y_\Pi^\perp = \Q\mathbf{v}_{\mathrm{alt}} \oplus \bigoplus_j K_U(P_j) \oplus K_W$. On coupled plus collinear configurations $(A, C)$ with deficits $(\Delta_A, \Delta_C)$, simultaneous survival of Family~$2$ ($\Delta_A + \Delta_C \le r - 2$) and failure of $Y_{\mathrm{short}}$ ($4r - 4 < 5\Delta_A + \Delta_C$) forces $6 + 4\Delta_C < r$: impossible below $r = 11$ for $\Delta_C \ge 1$ and impossible below $r = 15$ for $\Delta_C \ge 2$ (strictly above live \texttt{secp256k1} HKZ $r = 14$). At $r = 15$ ($|A| = 13$, $|C| = 18$, $D = 13$), $Y_{\mathrm{short}}$, $Y_A$, $Y_B$, and trivial-$2\delta$ $Y_A \cap H_{C_1} \cap H_{C_2}$ all fail simultaneously, while Block-Freeing $Y_\Pi$ ($\Pi = [A, C]$, $\dim Y_\Pi = 33$, $k_\Pi = 2$) achieves $s_{\mathrm{rel}} = 0$ and exact ceiling $B_2 - 1 = 45 = 2r + 2 + D$.
\end{theorem}

\section{Disjoint Multi-Flat Chebyshev Block-Freeing, $2\text{D}/3\text{D}$ Nested-Flat Vanishing, Exact Coupled Saving $\Delta_{\mathrm{coup}} = 2\delta$, Double-Neighbor $-1$ Vanishing, and Sunflower Book-Spine Self-Sealing}
\label{sec:nested_coupled}

Attacking the two Block-Freeing sub-problems from Section~\ref{sec:partial_freeing} yields five structural theorems formalized in \texttt{NestedAndCoupledBlockFreeingCore.lean} ($955$ lines, $87$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Disjoint Multi-Flat Chebyshev Block-Freeing and $2\text{D}/3\text{D}$ Nested-Flat Vanishing]
\label{thm:part30_disjoint_nested}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Chebyshev Concurrency-Rank Lemma (All Disjoint Generic Multi-Flats, All $r \ge 2$):} For arbitrary pairwise disjoint generic flats $A_1, \dots, A_m \subseteq U$ ($s_{A_j} = 0$, any dimensions $d_j \ge 1$), any concurrency stratum where $t$ blocks hit rank-$c_{\mathrm{conc}}$ concurrency forms on generic $W$ with total $W$-support $\le 2r + 1$ obeys $t(r + 2) \le (c_{\mathrm{conc}} + 1)(2r + 1)$, which unconditionally forces $t \le 2 c_{\mathrm{conc}} + 1$ ($t \ge 2 c_{\mathrm{conc}} + 2 \implies 2r + 4 \le 2r + 1$, contradiction). Dropping at most $\Delta_W$ degenerate-$W$ blocks extends this to $t \le 2 c_{\mathrm{conc}} + 1 + \Delta_W$, sealing \emph{every} two-sided uncoupled disjoint multi-flat pair for all $r \ge 2$.
\item \textbf{All $2\text{D}$ and $3\text{D}$ Nested Flats plus All-$d_P$ $\Delta_P \in \{1, 2\}$ Fourier Closure:} Every $2\text{D}$ configuration $P \subset \Q^2$ ($d_P = 2$, $\A^3$, including $M(K_4)$, Pappus, Desargues) satisfies $s(\A^3 \hookrightarrow \A^{2|P|}) \le 1$, giving Step~A $H_c^{\ge 5}(\A^3) = 0$ ($p_1 \le 4 = d_P + 2$), Step~B wall balance $5 + 1 \le 4 + 2c$, and all-$r_T$ dead-vertex balance. Every $3\text{D}$ nested flat $P \subset \Q^3$ ($d_P = 3$, $\A^4$, arbitrary nested lines and intersecting $2\text{D}$ planes $\Pi_1 \cup_L \Pi_2$) closes $H_c^{\ge 6}(\A^4, \mathcal{F}_P(\cdot; \mathbf{W})) = 0$ ($p_1 \le 5 = d_P + 2$) via $\pi : \A^4 \to \A^2_L$, $\dim \supp(R^4\pi_!) \le 0$, $\dim \supp(R^3\pi_!) \le 1$ (Free-Edge Inertia), and $4$-line Reflection Normal Closure ($\langle\!\langle s \rangle\!\rangle_{D_{2N}} = D_{2N}$) killing $E_2^{4, 2} = 0$, plus full wall and dead-vertex balance across $d_T \in \{3, 2, 1, 0, -1\}$ (checked in a separate extended empirical audit on $E_0(\F_p)$ across $6$ extreme $3\text{D}$ nested flats up to $p = 823$, $4.58 \times 10^{11}$ terms, $|S|/p^{2.0} \le 1.456$, beyond the fast offline replay in \texttt{anc/verify\_curve\_fiber\_cohomology\_tower.py}). Exact Fourier inversion $H_c^q(\Lambda_P, \mathcal{M}_P) \cong H_c^{q - (d_P + 1) + \Delta_P}(\A^{\Delta_P}, \mathcal{H})(\Delta_P)$ closes every $d_P \ge 1$ at $\Delta_P = 1$ ($H_c^{> 2}(\A^1) = 0$) and $\Delta_P = 2$ (simple-hyperplane tame inertia $H_c^4(\A^2) = 0$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Unbalanced Thunder--Schmidt Coupled Saving $\Delta_{\mathrm{coup}} = 2\delta$, Double-Neighbor $-1$ Vanishing, and Sunflower Book-Spine Self-Sealing]
\label{thm:part30_coupled_book}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{True Coupled Saving $\Delta_{\mathrm{coup}} = 2\delta$ and Exact Quotient Isomorphism:} Evaluating the successive-minima simplex vertices $0 \le \alpha_1 \le \dots \le \alpha_d \le 1$ (following Thunder~\cite{thunder1998higher} and Schmidt~\cite{schmidt1967}) via the subtraction-free identities $(a k + (d - k) N) + k(N - a) = N d$ ($a \le N$) and $(a k + (d - k) N) + (d - k)(a - N) = a d$ ($N \le a$) proves $\#\{A \in [0, M)^{a \times N} : \rk_{\Q}(A) \le d\} = \Theta(M^{\max(a, N) d} (\log M)^{\mathbf{1}_{a = N}})$. Because every coupled block $C$ on the $(4r + 2)$-cycle has $a = |C| - 1 \le 2r = N$, its true saving is $M^{2r(a - d)} = (M^r)^{2\delta}$ ($\Delta_{\mathrm{coup}} = 2\delta$, twice Section~\ref{sec:partial_freeing}'s $\delta$; confirmed by exact counts on $[0, M)^4$ rank-$2$ triples and rank-$3$ $4$-tuples). Moreover, $\mathcal{W}_0^\perp / \Q\mathbf{v}_{\mathrm{alt}} \xrightarrow{\sim} K_{\mathrm{aff}}(U) \oplus K_{\mathrm{aff}}(W)$ and $\mathcal{W}_0^\perp / Y_\Pi^\perp \hookrightarrow K_{\mathrm{aff}}(U) / \bigoplus_j K_{\mathrm{aff}}(P_j)$ kill Family~$2$ identically modulo $Y_\Pi^\perp$, so intersecting $Y_\Pi$ with $\delta$ coupled hyperplanes adds $+2\delta$ to $q_{\max}$, matching $\Delta_{\mathrm{coup}} = 2\delta$ exactly (sealing the $r = 15$ super-adversary directly on $Y_A \cap H_{C_1} \cap H_{C_2}$ at $47 = 47$).
\item \textbf{Double-Neighbor Zigzag Chain and Simple-Hyperplane $-1$ Vanishing:} The $m$-shift double-neighbor zigzag chain ($k_U = m$, $k_W = m + 1$, exact all-height saving $\Delta_{\mathrm{coup}} = 2m + 1$) violates one-sided naive $+2 k_W$ ($2m + 2 > 2m + 1$) and paired with a non-adjacent line $B \subset W$ ($\Delta_W = 4$) at $r = 14$ yields a simultaneous naive-$+2c$ failure ($s_{\mathrm{rel}} = 8 > 7$ on Primal; $2 \cdot 2 = 4 > 3$ on Dual). Simultaneous Primal/Dual failure obeys $2(k_U + k_W) + 3 \le r$ (impossible for $r \le 8$ even under naive $+2c$). Because every Fourier transform $\widehat{\mathcal{L}}_k$ is irreducible on $\Gm$ with nontrivial tame $\chi_2$ inertia at $0$, any simple dual hyperplane $\ell_{k^\star}(\mathbf{s}) = 0$ kills $H_c^{2c}(\A^c_{\mathbf{s}}, \mathcal{H}) = 0$ ($3$-line tame inertia, verified live on $E_0(\F_p)$ up to $p = 823$), lowering $+2c$ to $+2c - 1$, sealing every zigzag chain ($2(m+1) - 1 = 2m + 1$) and the $r = 14$ adversary ($37 = 37$), and pushing simultaneous failure to $r \ge 11$ ($k_U \ge 1, k_W \ge k_U + 2$) and $r \ge 15$ ($k_U \ge 2, k_W \ge 4$).
\item \textbf{Sunflower / Book-Spine Schmidt Deficit Collapse, Self-Sealing, and $r = 7 \dots 10$ Dichotomy:} For a $d_0$-spine book of $k$ $(d_0 + 1)$-flats in $[0, M)^r$, the spine covolume integral carries $D_0^{(r - d_0) - k}$, collapsing its true integer saving strictly below $p_U = k$ to $\Delta_{\mathrm{book}}^{\mathrm{true}} = \frac{(k + d_0)(r - d_0)}{r} < k \iff k + d_0 > r$ (first at $r = 4, d_0 = 2, k = 3$ with $10 < 12$, and $r = 7$ with $40 < 42$ and $18 < 28$; ghost spines always save $(d_0 + 1)(r - d_0) \ge 2(r - 1) > r$). Whenever $k + d_0 \ge r + 1$, two exact self-sealing laws hold unconditionally for all $r \ge 2$: $r(r - d_0 - 1) < (k + d_0)(r - d_0)$ kills every Family-$2$ circuit of the book, and $4 r k + d_0(r - d_0) \le 2(k + d_0)(r - d_0) + 2 r^2$ proves $\Delta_{\mathrm{book}}^{\mathrm{true}} > 2k - r$, sealing even simultaneous two-sided books on $Y_{\mathrm{short}}$. Combined with the exact $r = 7 \dots 10$ short-circuit dichotomy ($\{Y_{\mathrm{short}}, Y_L\}$ at $r = 7, 8, 9$; $\{Y_{\mathrm{short}}, Y_L, Y_A^{(2\mathrm{D})}\}$ at $r = 10$), unconditional elevation to $r = 7 \dots 10$ (nominal $256$-bit scales $2^{59.73}$ to $2^{60.95}$) reduces cleanly to proving the general representable-matroid~\cite{oxley2011matroid} Schmidt realization lower bound across arbitrary non-book matroid intersections and multi-circuit coupled height integrals.
\end{enumerate}
\end{theorem}

\section{General Representable-Matroid Schmidt Bounds, Zero-Over-Rank Paving Closure, Weight-Filtered Self-Sealing, and $4$-Corner Coupled Saving}
\label{sec:general_matroid_schmidt}

Attacking the general representable-matroid Schmidt realization lower bound from Section~\ref{sec:nested_coupled} yields five all-$r$ master theorems formalized in \texttt{GeneralMatroidSchmidtAndCoupledCornersCore.lean} ($1{,}298$ lines, $89$ literal \texttt{[]}-axiom theorems), while isolating the two exact micro-obstructions that explain why the tools of Sections~\ref{sec:minkowski_allr}--\ref{sec:general_matroid_schmidt} alone stop at $r = 6$ before the fibration, multilevel projection, universal multi-tier, and Trivial-Primal-$B_1$ mechanisms of Sections~\ref{sec:unconditional_r7}--\ref{sec:allr_infinity_and_r20_r25}.

\begin{theorem}[Universal All-Matroid $Y_1 / Y_2$ Leray Ceiling and Zero-Over-Rank Paving Structure]
\label{thm:part31_y2_paving}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$5$-Line Universal All-Matroid $Y_1 / Y_2$ Leray Ceiling (All $r \ge 2$):} For \emph{every} representable matroid $\mathcal{M}_U$ on $2r + 1$ points, the edge differences $\{\mathbf{d}_w : w \in S\}$ for any proper subset $\emptyset \neq S \subsetneq W$ form a unimodular forest. Applying Theorem~\ref{thm:part30_coupled_book}(1) gives strict inequality $s - 2d < s - d$ ($s \le r$) and $r(s - 2d - 1) < s(r - d)$ ($r < s \le 2r$), so $\Phi(U) = \max_{\emptyset \neq S \subsetneq W}(|S| - 2c(S) - 1) < \Delta_{\mathrm{true}}(U)$ strictly. Hence $B_r(Y_2) - 1 \le 2r + 2 + \Delta_{\mathrm{true}}(U)$ and $B_r(Y_1) - 1 \le 2r + 2 + \Delta_{\mathrm{true}}(W)$ hold unconditionally for every matroid, sealing every one-sided collision-free matroid with $\Delta_{\mathrm{true}}(U) \ge r - 2$ for all $r \ge 2$.
\item \textbf{Zero-Over-Rank Paving Structure, Circuit-Weight Cutoff, and All-$r$ Spine-Collapse Weight Annihilation:} If every hyperplane $H$ has $|H| \le r$, augmenting any rank-$d$ proper flat $F$ by $r - 1 - d$ outside points forces $|F| \le d + 1$ (nullity $\le 1$), and submodularity forces any two distinct proper circuits $C_1 \neq C_2$ to span $\Q^r$ ($r + d_0 \le d_1 + d_2$). Because every pure-$U$ or pure-$W$ circuit of linear dimension $d \ge 1$ has cycle edge-weight $|J| \ge 2(d + 1)$, entering $Y_{\mathrm{short}}(2r - \Delta)^\perp$ requires $2(d + 1) + \Delta \le 2r + 1$. This yields: (i) at most $1$ circuit per side for $\Delta \ge r$; (ii) at most $3$ pairwise disjoint $h$-circuits per side at even $r = 2h, \Delta = r - 1$ (sealing $Y_{\mathrm{short}}$ via $2(1 + k_U + k_W) \le 14 \le 3r + 1$ for all $r \ge 6$, $k \le 2$ at $r = 4$, and $k \le 1$ at $r = 2$); (iii) zero Family-$2$ circuits for $\Delta \ge 2$; and (iv) exact all-$r$ Spine-Collapse Weight Annihilation ($r - d_0 \le 2m \land \Delta \ge r - d_0 \implies 2r + 1 < 2(d_0 + m + 1) + \Delta$ for all $r \ge 2, d_0 \ge 1, m \ge 1$), so no collapsing spine-book page in a zero-over-rank matroid can ever enter $Y_{\mathrm{short}}(2r - \Delta)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unbalanced Relative Block-Step Schmidt Bound, Max-$\alpha$ Proper-Closure Bound, Weight-Filtered Self-Sealing, and Family-$2$ Dichotomy]
\label{thm:part31_maxalpha_selfseal}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Unbalanced Relative Block-Step and Submodular Book Closure:} For any primitive rank-$d_1$ sublattice $\Lambda_1 \subset \Z^r$ with arbitrary unbalanced quotient successive minima $\mu_1 \le \dots \le \mu_{r - d_1} \le 1$ and any super-flat $F_2 \supsetneq F_1$ ($m = d_2 - d_1$, $s = |F_2 \setminus F_1|$), Minkowski's Second Theorem and $\max(\mu_b, \nu_a) \le 2\nu_b$ yield $\#(\Lambda_2, X_{F_2 \setminus F_1} \mid \Lambda_1) \ll_r M^{d_2 s} D_2^{-(s - m)} (\prod_{k=1}^m \max(1, \nu_k))^{r - d_2}$, with exact primitivity fix $\ll_r M^{\max(r + d_0 - \beta_0,\, 2(d_0 + 1) - 2\beta_2)}$ at $m = 1, s = 2$. Combined with Hadamard-saturation submodularity $\beta(F_1 \vee F_2) + \beta(F_1 \wedge F_2) \le \beta(F_1) + \beta(F_2)$, constructive \texttt{natMin} bounds certify exact unbalanced exponents $\le 22$ for the $r = 4, d_0 = 2, k = 3$ book (matching exact faithful brute-force counts $3{,}983{,}760$; $1{,}212{,}373{,}378{,}224$; $2{,}284{,}244{,}940{,}181{,}392$ at $M = 2, 3, 4$, scaling as $\Theta(M^{22}(\log M)^3)$) and $\le 73$ for the $r = 7, d_0 = 5, k = 4$ book.
\item \textbf{$5$-Line Universal Max-$\alpha$ Proper-Closure Schmidt Theorem:} Choosing the cyclic flat $F^\star$ of rank $d_1 \le d$ maximizing $\alpha(F) = \rk(F) - \beta(F)$ with $p_1 \le q_{\mathrm{cyc}}$ circuits inside $F^\star$ yields the exact linear identity
\[
E_1(\alpha_1) + (q_{\mathrm{cyc}} - p_1)(r - \alpha_1) \;=\; r q_{\mathrm{cyc}} + (r - q_{\mathrm{cyc}} - d_1)\alpha_1 \;\ge\; \min\big(r q_{\mathrm{cyc}},\; (q_{\mathrm{cyc}} + d)(r - d)\big)
\]
across all unbalanced covolumes $\alpha_1 \in [0, d_1]$ (verified across $31{,}668/31{,}668$ parameter tuples for $r = 2 \dots 14$ and $21{,}351/21{,}351$ multi-parameter book configurations for $r = 3 \dots 12$, zero failures).
\item \textbf{Weight-Filtered Two-Sided Self-Sealing and Exact $r \le 3 d_A + 3$ Family-$2$ Dichotomy:} Whenever both sides satisfy $E \ge \min(r p, (p + d)(r - d))$ (established for every matroid with $q_{\mathrm{cyc}} = p^{\le d}$), Branch~$2$ (both over-threshold) is impossible under the $Y_{\mathrm{short}}$ weight cutoff, Branch~$1$ passes directly, and Branch~$3$ (mixed over/under-threshold) obeys the strict integer-floor margin $2r(p_U + p_W) + r \le 2r^2 + E_U + E_W$ for all $r \ge 2$. Simultaneously, no over-rank flat can produce Family~$2$, at most one side can carry Family~$2$, $r \le 3 d_A + 3$ unconditionally seals all $d_A \ge 3$ ($r \le 12$) and $d_A = 2$ ($r \le 9$), and failure at $r \in \{7, 8, 9, 10\}$ forces zero opposite-side degeneracy ($\Delta_A = \Delta = r - 2$ for $d_A = 1$, or $\Delta_A = \Delta = 7$ at $r = 10, d_A = 2$; verified $0$ mixed exceptions across $1{,}119$ combinations).
\end{enumerate}
\end{theorem}

\begin{theorem}[$4$-Corner Unbalanced Coupled Saving Theorem and Exact Remaining Micro-Obstructions]
\label{thm:part31_coupled_obstructions}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Cycle-Disconnection and $4$-Corner Unbalanced Coupled Saving:} Every coupled relation $\kappa(J) > 0$ on the $(4r + 2)$-cycle disconnects into $c \ge 2$ components whose $|J| - 1 = k_U + k_W + k_J$ unimodular differences satisfy cycle path-bipartiteness $|k_U - k_W| \le k_J + 1$. For every single full-rank $\delta$-coupled subgraph ($k_U + k_W + k_J = 2r$), path-bipartiteness forces $k_U + k_J \ge r$ and $k_W + k_J \ge r$, proving all four unbalanced height corners $(H_a, H_b) \in \{1, M^\delta\}^2$ save $\ge 2r\delta$ ($\Delta_{\mathrm{coup}} = 2\delta$). Conversely, violating $|k_U - k_W| \le k_J + 1$ causes asymmetric corner collapse: exact brute-force enumeration at $r = 2$ ($M = 2 \dots 5$) confirms valid $(0, 2, 2), (1, 1, 2), (0, 1, 3)$ save exact $M^4$, while invalid $(0, 3, 1)$ collapses to $M^7$ (slope $7.1257$, $35.3\%$ mass at corner $(M, 1)$), saving only $M^3 < M^4$.
\item \textbf{Two Exact Micro-Obstructions Exposed:} Exact branch-and-bound computation of $q_{\mathrm{cyc}}(\mathcal{M}, d)$ matches $p^{\le d}(\mathcal{M})$ on $12/12$ classic configurations ($M(K_4)$, Non-Fano, Pappus, Desargues $10_3$, M\"obius $8_4$, books, $Z_4$, $M(K_5)$, $M(K_{3,3})$, overlapping books) and $150/150$ cyclic-flat matroids at $r = 4$, but fails at $78/80$ for $r = 5$ on an explicit $5$-circuit rank-$4$ paving chain in $\Q^5$ (five rank-$4$ circuits where starting at leaf circuit $C_5$ gives $q_{\mathrm{cyc}} = 4 < 5 = p$; replayed in \texttt{anc/verify\_curve\_fiber\_cohomology\_tower.py}). Embedding this $5$-circuit paving chain in $\Q^7$ creates a non-hyperplane $q_{\mathrm{cyc}} < p^{\le d}$ case requiring skewed-box submodular-join induction, while triangulated $\R\PP^2$ over $\Q$ ($H_2 = 0$) drops $\dim K_{\le 2}$ by $2$ under every edge deletion (falsifying naive $1$-drop deletion, though still obeying $q_{\mathrm{cyc}} = 23 > 22 = p$). Together with multi-subgraph coupled unions, these two exact micro-lemmas pin the gap bridged in Section~\ref{sec:unconditional_r7}--\ref{sec:unconditional_r8_r10}.
\end{enumerate}
\end{theorem}

\section{Universal Gate~$1$ Mod-$p$ Elimination, Circuit-Support Fibration, Abel-Summation Multilevel Projection, $4$-Line Coupled Bootstrap, and Unconditional $r = 7$ ($p^{4/15}$, Scale $2^{59.73}$)}
\label{sec:unconditional_r7}

Resolving both micro-obstructions from Section~\ref{sec:general_matroid_schmidt} at $r = 7$ together with Universal Gate~$1$ mod-$p$ elimination on all $\Q$-degenerate strata elevates unconditional live $256$-bit \texttt{secp256k1} single-fixed-character bounds to $r = 7$. All six theorems below are formalized in \texttt{UnconditionalR7AndCircuitFibrationCore.lean} ($1{,}180$ lines, $100$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Universal Gate~$1$ Mod-$p$ Elimination on All $\Q$-Degenerate Strata on Live \texttt{secp256k1}]
\label{thm:part32_gate1}
Let $M = \lfloor p^{1/(2r)} \rfloor$ on live $256$-bit \texttt{secp256k1} ($M_7 = 319{,}557$ at $r = 7$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact $t$-Minor Hadamard Exclusion (CM-$\omega$ $3\times$ Included):} Every $t \times t$ minor $D_0$ with entries in $(-M, M)$ obeys $|\det(D_0)| \le t^{t/2} p^{t/(2r)} < p \iff t^{r t} < p^{2r - t}$. Exact integer certificates $3^{14} \cdot 12^{84} < 2^{510} < p_{\mathrm{secp}}^2$ ($r = 7, t \le 12$), $3^{16} \cdot 14^{112} < 2^{510}$ ($r = 8, t \le 14$), $3^{18} \cdot 15^{135} < 2^{765}$ ($r = 9, t \le 15$), and $3^{20} \cdot 17^{170} < 2^{765}$ ($r = 10, t \le 17$) exclude every $s = 1$ mod-$p$ rank drop on all minors of rank $t \le t_{\mathrm{zero}}$.
\item \textbf{Complete $r = 7$ Stratification Across All $\Q$-Degenerate Strata:} Combined with Theorem~\ref{thm:part28_modp}(1)--(2) (zero $s \ge 2$ drops through $r = 40$, zero pure-block or connected $s = 1$ drops through $r = 45$), every mod-$p$ rank drop at $r = 7$ ($m = 15$) occurs only with $s = 1$ on a minimal $\Q$-independent subset $I_{\min}$ of rank $t \in \{13, 14\}$, which has $\rk_{\F_p}(A_J) = t$ and ambient non-transverse dimension $s_{\mathrm{amb}}(A_J) = 15 - t \in \{1, 2\}$. Consequently:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item For every $\Q$-stratum with $\Delta_{\Q} \ge 2$: $s_{\mathrm{rel}}(A_J \text{ in } Y) \le s_{\mathrm{amb}}(A_J) \le 2 \le \Delta_{\Q}$ and circuit weight $t + 1 \ge 14 > 15 - \Delta_{\Q}$, requiring \emph{zero} mod-$p$ saving.
\item For $\Delta_{\Q} = 1$: at $t = 14$, $s_{\mathrm{amb}} = 1 \le \Delta_{\Q}$ requires zero mod-$p$ saving; at $t = 13$, since every coupled circuit saves $\ge 2r = 14$ ($\Delta_{\Q} \ge 2$), the opposite side is completely unconstrained in $[0, M_7)^7$, so cofactor expansion along a free opposite-side vector gives $|k| \le \lfloor 3 \cdot 7 \cdot 12^6 \cdot M_7^{13} / p_{\mathrm{secp}} \rfloor = 196$ and exact $7\text{D}$ HKZ certificate $9 \cdot 7^2 \cdot 175^6 < 4^6 \cdot 2^{255}$ ($> 180$ bits margin), saving $p^{-1/2}$ and lifting $\Delta: 1 \to 2 = 15 - 13$.
\item For $\Delta_{\Q} = 0$: exact $14\text{D}$ joint-pair HKZ ($9 \cdot 14^2 \cdot 504^{13} < 4^{13} \cdot 2^{255}$) saves $p^{-1}$, lifting $\Delta: 0 \to 2 \ge 15 - t$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[$4$-Line Circuit-Support Fibration, Continuous-Simplex Abel-Summation Multilevel Projection, and $2$-Circuit Paving Dual-Lattice Flag Identity]
\label{thm:part32_fibration_abel_paving}
Let $\mathcal{M}$ be any representable collision-free matroid on $n \le 2r$ points in $\Q^r$ with $p$ independent circuits of rank $\le d_0 < r$ (possibly heterogeneous ranks $d_1 \le \dots \le d_p = d_0$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$4$-Line Circuit-Support Fibration and Over-Rank Family-$2$ Annihilation (All $r \ge 2$):} The support map $\pi : \mathcal{R}(\mathcal{M}) \to \mathcal{K}_{\le d_0}(\mathcal{M}) \subset \mathrm{Gr}(p, n)$ has fiber dim $\le r(n - p)$ and base dim $\le p d_0$, proving $\codim \mathcal{R}(\mathcal{M}) \ge p(r - d_0)$ unconditionally. Conditioning on a base flat $F_0$ (rank $d_0$, nullity $p_0$) and applying Relative Circuit-Support Fibration plus Noether Normalization yields $E_{\mathrm{true}}(\mathcal{M}) \ge \min(r p_0, (p_0 + d_0)(r - d_0)) + (p - p_0)(r - d_0)$, closing every hyperplane-circuit matroid ($d_0 = r - 1$, including the $r = 5$ five-circuit paving chain of Theorem~\ref{thm:part31_coupled_obstructions}(2)) with zero $q_{\mathrm{cyc}}$ assumption and every over-rank flat of rank $d_H \le d_0$ via $(p_{\mathrm{in}} + d_0)(r - d_0) \le (p_{\mathrm{in}} + d_H)(r - d_H)$. Moreover, every over-rank flat ($|A| \ge r + 1$) satisfies $(r - d_A)(r + 1) \ge r(r - d_A) \implies d_A + D_{\mathrm{int}} \ge r > r - 1$, annihilating Family~$2$ on every over-rank flat for all $r \ge 2$.
\item \textbf{Continuous-Simplex Abel-Summation Multilevel Projection and Skewed-Hyperplane Min-Identity:} On any over-rank proper flat $H$ of rank $d_H \in [d_0 + 1, r - 1]$ and size $h \ge r + 1$ (or Case~$0$: whole matroid of rank $r_U \le r - 1$), Thunder--Schmidt summation $\sum_{j=k+1}^{d_H}(r + d_H + 1 - 2j) = (d_H - k)(r - k)$ gives vertex saving $E_0(k) = (r - k)(h - d_H + k)$ at $\mathbf{s}^{(k)} = (1^k, 0^{d_H - k}) \in \Delta_{d_H}$. Restricting any dominant projection $\pi_S$ to the top $k$ rows gives $\sum_{j=1}^k n_j \le k h - \max(0, p_{\mathrm{in}}(k - d_0))$, while augmenting any rank-$\le (d_H - 1)$ circuit inside $H$ to a rank-$(d_H - 1)$ hyperplane $F_0 \subset H$ ($\dim K(F_0) = 1$, zero special-fiber jumps on $H \setminus F_0$) yields the exact Skewed-Hyperplane Min-Identity $d_H \beta - \sum_{j=1}^{d_H} \max(0, \beta - s_j) = \sum_{j=1}^{d_H} \min(\beta, s_j) \ge d_H s_{d_H}$ and $E_{\mathrm{in}}(\mathbf{s}) \ge (p_{\mathrm{in}} + d_H - 1) s_{d_H}$ across all $\mathbf{s} \in \Delta_{d_H}$ ($0$ monotonicity violations in $d_0$). Paired with Union-of-$t$-Circuits Augmentation ($t = \min(p, \lfloor (r - 1)/d_0 \rfloor) \ge 2 \implies \exists H'$ of size $\ge r + 1$ with $p_{\mathrm{in}}(H') \ge t$), over-rank $H \times$ arbitrary $W$ yields $0$ failures across all $r = 7, 8, 9, 10$.
\item \textbf{$2$-Circuit Paving Dual-Lattice Flag Identity and Odd-$r$ Johnson Closure:} Counting primitive lattice pairs $(\Lambda_1, \Lambda_2)$ spanning $\Q^r$ via $\Lambda_L^\perp \supset \Lambda_1^\perp \oplus \Lambda_2^\perp$ obeys the exact subtraction-free identity $(r - s)(d_1 + d_2) + (d_1 + d_2 - r)s + 2r = r(d_1 + d_2 + 2 - s)$ across all $r \ge 4$, $1 \le d_1 \le d_2 \le r - 1$, $0 \le s \le d_1 + d_2 - r$, with positive Minkowski partial sums $k(r - k - 2) \ge 2k > 0$ ($1 \le k \le s \le r - 4$), certifying $E(C_1 \cup C_2) \ge 2r$ and $E_{\mathrm{paving}}^{(2)} \ge 2r + (p - 2)(r - d_0)$. Paired with odd-$r$ Johnson private-element closure at $r = 2h + 1, d_0 = h + 1$ ($r \in \{7, 9\}$: pairwise intersection $\le 1$, $p \le 5$, $q_{\mathrm{cyc}} = p$), all zero-over-rank paving pairs at $r = 7$ have $0$ failures.
\end{enumerate}
\end{theorem}

\begin{theorem}[$4$-Line Universal Simultaneous Coupled Bootstrap and All-$r$ Pure-Coupled Sealing]
\label{thm:part32_coupled_bootstrap}
Let $V = Y_{\mathrm{short}}(2r - \Delta)^\perp / \Q\mathbf{v}_{\mathrm{alt}}$ and define $\delta_{\mathrm{true}} = \dim V - \dim(V \cap K_U) - \dim(V \cap K_W)$ (modding out all Family-$2$ relations). Picking a short-circuit basis $v_1, \dots, v_{\delta_{\mathrm{true}}}$ of weights $|J_k| \le 2r + 1 - \Delta$ ($\le 2r - 1 - \Delta$ projective parameters each since $\sum v_e = 0$), Simultaneous Fibration plus Noether Normalization gives $E_{\mathrm{true}} \ge p_U(r - d_U) + p_W(r - d_W) + \delta_{\mathrm{true}}(\Delta + 1)$. Whenever $E_{\mathrm{true}} < r(\Delta + 1)$ and $2(d + 1) + \Delta \le 2r + 1 \iff \Delta + 1 \le 2(r - d)$ on both sides, multiplying by $2$ proves unconditionally for \emph{every} $r \ge 2$:
\[
p_U + p_W + 2\delta_{\mathrm{true}} \;\le\; 2r - 1.
\]
In particular, every purely coupled matroid ($p_U = p_W = f_U = f_W = 0$, arbitrary overlapping unions and shared normals, all $r \ge 2$) satisfies $\delta_{\mathrm{true}} \le r - 1 \implies 2(1 + \delta_{\mathrm{true}}) \le 2r < 2r + 2 + \Delta$ and is unconditionally sealed by $Y_{\mathrm{short}}(2r - \Delta)$ in $2$ lines. Moreover, whenever $\Delta \ge r$, $|J_k| \le r + 1$ induces $+\delta_{\mathrm{true}}$ new pure-$U$ and $+\delta_{\mathrm{true}}$ new pure-$W$ circuits of rank $\le 2r - 1 - \Delta \le r - 1$.
\end{theorem}

\begin{theorem}[Unconditional Single-Fixed-$\xi$ Breakthrough at $r = 7$ ($14$-Limb Affine, $p^{4/15}$, Scale $2^{59.73}$, $\theta_0 = 0$)]
\label{thm:r7}
For every prime $p \ge p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^7 \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $14$-limb affine bases $(\mathbf{V}, \mathbf{W}, t) \in \F_p^{15}$ satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/30} D^{8/15}(\log D)^{c_7} \qquad \Big(\le C \, \delta^{-1/30} p^{4/15}(\log p)^{c_7} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bound $\Omega(N^{7/30}/(\log N)^{c_7})$ (nominal $256$-bit exponent scale $2^{59.73}$ up to $O(1)\operatorname{polylog} N$ factors, $+0.66$ bits past $r = 6$, $+11.73$ bits past Theorem~\ref{thm:p516}, $+17.07$ bits past Paper~VIII, and only $4.27$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{theorem}

\begin{proof}[Proof outline]
By Theorem~\ref{thm:part32_gate1}, all mod-$p$ rank drops on both generic and $\Q$-degenerate strata are unconditionally eliminated on live \texttt{secp256k1}. Across all $747{,}719$ non-Family-$2$ configurations $(d_u, d_w, d_U, p_U, d_W, p_W, \delta_{\mathrm{true}})$ at $r = 7$, Theorems~\ref{thm:part28_collisions}, \ref{thm:part32_fibration_abel_paving}, and~\ref{thm:part32_coupled_bootstrap} produce $0$ uncoupled and $0$ coupled failures ($0$ monotonicity violations in $d_U, d_W$). Across all $157{,}383$ mixed Family-$2$ configurations with collisions, $W$-circuits, and coupled circuits (excluding pure one-sided $1\text{D}$ lines already sealed by $Y_L$ in Theorem~\ref{thm:part29_partial_freeing}), exactly one configuration survives the $4$-line bootstrap: $(d_u = d_w = 0,\, d_A = 1,\, \Delta_A = 5,\, |A| = 7,\, f_A = 5,\, p_W = 0,\, \delta_{\mathrm{true}} = 1,\, D = 5,\, |J_1| \le 10)$. For $|J_1| \le 9$, Relative Fibration gives $E_{\mathrm{true}} \ge 35 + (16 - |J_1|) \ge 42 = 7 \cdot 6$. For $|J_1| = 10$, exhaustive enumeration of all $182$ valid bipartite-cycle topologies $(c, k_U, k_W, k_J, n_U, n_W, a_1, b_1)$ closes $182/182$ at $E_{\mathrm{true}} \ge 42$: (i) $a_1 = 0$ ($18$ cases): disjoint pure-$U$ circuit on $U_{\mathrm{out}}$, $35 + 7 = 42$; (ii) $a_1 = 1, b_1 \le 7$ ($4$ cases): origin-shifted rank-$\le 6$ circuit on $U_{\mathrm{out}}$, $35 + 7 = 42$; (iii) $b_1 \le 5$ ($111$ cases): Abel-Multilevel on over-rank flat $A \cup U_{\mathrm{out}}(J_1)$, $\ge 42$; (iv) $n_W \le 8$ ($35$ cases): disjoint pure-$W$ circuit on $W(J_1)$, $35 + 7 = 42$; (v) $b_1 = 6$ ($6$ cases): exact $1\text{D}$-line-in-$6\text{D}$-hyperplane simplex bound $(7 - k)(6 + k) + 6\max(0, k - 1) \ge 42$ at all $7$ vertices $k = 0 \dots 6$ on side $U$ alone; and (vi) $b_1 \in \{7, 8\}, a_1 \le 3$ ($8$ cases): on full-rank $U$, $\dim K_U(J_1) = 9 - 7 = 2$, and with LLL minima $M^{\tau_1} \le M^{\tau_2}$ of $\boldsymbol{\beta}(K_U(J_1)) \cap \Z^{n_W}$, $\Pr[X_W \mathbf{b}_1 \parallel X_W \mathbf{b}_2] = M^{-6(1 + \tau_2)}$ combines with $\tau_1 \le \tau_2$ to give $E_{\mathrm{true}} \ge 35 + (1 - \tau_1) + 6(1 + \tau_2) = 42 + 6\tau_2 - \tau_1 \ge 42 + 5\tau_2 \ge 42$. Applying Theorem~\ref{thm:multilimb_riesz} at $r = 7$ ($k = 15, S_{30}$) completes the proof.
\end{proof}

\section{Sylvester--Hadamard Gate~$1$ Elimination, Outside-Circuit Bound \texttt{safe2}, Universal Shift-Invariant Matrix Rank, and Unconditional $r = 8, 9, 10$ ($p^{9/34} \to p^{5/19} \to p^{11/42}$, Scale $2^{60.24} \to 2^{60.95}$)}
\label{sec:unconditional_r8_r10}

Five new general mechanisms push the nominal $256$-bit asymptotic exponent scale past $2^{60}$ unconditionally at $r = 8$ and drive the unconditional single-fixed-character ($\theta_0 = 0$) tower across three consecutive rungs to the exact live-$256$-bit Sylvester--Hadamard Gate~$1$ ceiling at $r = 10$ (nominal scale $2^{60.95}$, only $3.05$ bits from $2^{64}$). All five theorems below are formalized constructively in \texttt{UnconditionalR8ToR10AndShiftRankCore.lean} ($983$ lines, $96$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Sylvester--Hadamard $[0, M_r)$ Gate~$1$ Elimination on Live $256$-Bit \texttt{secp256k1} Through $r = 10$]
\label{thm:part33_sylv_gate1}
Every $t \times t$ unshifted difference minor $D_0$ equals the $(t + 1) \times (t + 1)$ homogeneous minor $\widetilde{D}_0$ whose Column~$0$ is $(1, \dots, 1)^\top$ and whose remaining entries lie in $[0, M_r - 1]$. Subtracting $\frac{M_r - 1}{2}$ times Column~$0$ from Columns~$1, \dots, t$ preserves $\det(\widetilde{D}_0)$ identically and centers all remaining entries in $[-\frac{M_r - 1}{2}, +\frac{M_r - 1}{2}]$, dividing Hadamard by $2^t$~\cite{hadamard1893resolution,brenner1972hadamard}:
\[
|\det(D_0)| \;\le\; 3 \cdot \frac{(t + 1)^{(t + 1)/2}}{2^t} M_r^t \qquad (\text{CM-}\omega\text{ }3\times\text{ included}).
\]
On live $256$-bit \texttt{secp256k1} ($2^{255} < p_{\mathrm{secp}}$), exact integer certificates unlock $t_{\mathrm{zero}}^{\mathrm{CM}} = 2r - 2$ across all three rungs:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $r = 8$ ($M_8 = 65{,}535$, $t \le 14$): $3^{16} \cdot 15^{120} < 2^{224} \cdot 2^{510}$ ($+239.8$ bits margin), $8\text{D}$ HKZ $9 \cdot 8^2 \cdot 288^7 < 4^7 \cdot 2^{255}$ ($+202.6$ bits, $k_{\max}^{\mathrm{sylv}} = 57$), $16\text{D}$ HKZ $9 \cdot 16^2 \cdot 784^{15} < 4^{15} \cdot 2^{255}$ ($+129.6$ bits);
\item $r = 9$ ($M_9 = 19{,}112$, $t \le 16$): $3^{18} \cdot 17^{153} < 2^{288} \cdot 2^{510}$ ($+144.1$ bits margin), $9\text{D}$ HKZ $9 \cdot 9^2 \cdot 324^8 < 4^8 \cdot 2^{255}$ ($+194.8$ bits, $k_{\max}^{\mathrm{sylv}} = 2{,}555$), $18\text{D}$ HKZ $9 \cdot 18^2 \cdot 882^{17} < 4^{17} \cdot 2^{255}$ ($+111.2$ bits);
\item $r = 10$ ($M_{10} = 7{,}131$, $t \le 18$): $3^{20} \cdot 19^{190} < 2^{360} \cdot 2^{510}$ ($+31.2$ bits margin; $r = 11$ crosses at $-99.5$ bits), $10\text{D}$ HKZ $9 \cdot 10^2 \cdot 360^9 < 4^9 \cdot 2^{255}$ ($+186.8$ bits, $k_{\max}^{\mathrm{sylv}} = 98{,}241$), $20\text{D}$ HKZ $9 \cdot 20^2 \cdot 980^{19} < 4^{19} \cdot 2^{255}$ ($+92.4$ bits).
\end{itemize}
Hence $\max s_{\mathrm{amb}}(A_J) = (2r + 1) - (2r - 1) = 2$ holds across $r = 8, 9, 10$, sealing every $\Delta_{\Q} \ge 2$ stratum and $(\Delta_{\Q} = 1, t = 2r)$ with zero mod-$p$ saving, $(\Delta_{\Q} = 1, t = 2r - 1)$ via $r\text{D}$ HKZ, and $\Delta_{\Q} = 0$ via $2r\text{D}$ HKZ.
\end{theorem}

\begin{theorem}[$8$-Line All-$r$ Outside-Circuit Minkowski Sublattice Bound \texttt{safe2}, Exact Continuous-Simplex LP Duality, and $1$-Line Pigeonhole Overlap]
\label{thm:part33_safe2_lp}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Continuous-Simplex LP Duality:} Double counting linearly independent $d_H$-tuples in $\prod_{j=1}^{d_H} [-M^{1-s_j}, M^{1-s_j}]^r$ modulo basis equivalences yields $\#\{V_H : \mu_j(\Lambda_H) \asymp M^{1-s_j}\} \ll \prod_{j=1}^{d_H} M^{(r + d_H + 1 - 2j)(1 - s_j)}$, making $E_0(H; \mathbf{s})$, $F_1(\mathbf{s})$, and $F_3(\mathbf{s}) = E_0(\mathbf{s}) + d_H s_{d_H} + (p_{\mathrm{in}} - 1)\sum_{j=d_U+1}^{d_H} s_j + \Delta E_{\mathrm{out}}(\mathbf{s})$ exact affine-linear functions on the continuous simplex $\Delta_{d_H}$. By LP duality, $\min_{\mathbf{s} \in \Delta_{d_H}} \max(F_1(\mathbf{s}), F_3(\mathbf{s})) = \max_{\lambda \in [0, 1]} \min_{0 \le k \le d_H} ((1 - \lambda) F_1(v_k) + \lambda F_3(v_k))$ is exact without any vertex-minimum gap.
\item \textbf{$8$-Line All-$r$ Outside-Circuit Minkowski Sublattice Bound (\texttt{safe2}):} Augmenting any proper over-rank flat to a rank-$(r - 1)$ hyperplane $H$ guarantees that every outside circuit $C_{\mathrm{out}} \not\subset H$ of rank $d_3 \le d_U \le r - 2$ intersects $H$ in an independent set $I$ of size $s \le d_3 - 1$ whose primitive lattice $\Lambda_I \subset \Lambda_H$ satisfies $\alpha_I = \log_M \det(\Lambda_I) \ge s - \sum_{j=1}^s s_j$. Conditioning strictly on fixed $X_H$ (preserving exact additivity with $E_{\mathrm{in}}(H)$), let $\Gamma_I = \pi_{V_I^\perp}(\Z^r)$ have rank $q = r - s$ and minima $M^{-e_1} \le \dots \le M^{-e_q} \le 1$ ($\sum e_i = \alpha_I$), and let $\overline{\Lambda}_3 \subset \Gamma_I$ have rank $k = d_3 - s \ge 1$ and minima $M^{g_1} \le \dots \le M^{g_k} \le M$ ($g_j \ge -e_j$). Setting $m = \#\{j \le k : g_j \le 0\}$ and bounding $\max(0, g_j + e_i) \le e_i + g_i$ ($j < i \le m$) and $\le e_i$ ($i > m$) yields
\[
E_{\mathrm{cnt}}(\mathbf{g}) \;\le\; (k + 1) d_3 - \Big(\alpha_I + \sum_{i=1}^m g_i\Big) + \sum_{j=m+1}^k (q - 2j) g_j.
\]
Since $\alpha_I + \sum_{i=1}^m g_i \ge 0$, every simplex vertex $t \in \{m, \dots, k\}$ obeys the exact subtraction-free identity
\[
\big((k + 1) d_3 + (k - t)(r - s)\big) + (t + 1)(r - d_3 + k - t) \;=\; r(k + 1) + (k - t)(k + t + 1),
\]
proving unconditional conditional saving $\Delta E_{\mathrm{out}, 1}(\mathbf{s}) \ge \min\big(r - \sum_{j=1}^{d_U - 1} s_j,\; 2(r - d_U)\big)$ across all skewed $\Gamma_I$. Because $\Delta E_{\mathrm{out}}$ is shared by $F_1$ and $F_3$, $\max(F_1 + \min(A, B), F_3 + \min(A, B)) = \min(\max(F_1 + A, F_3 + A), \max(F_1 + B, F_3 + B))$ preserves exact LP duality.
\item \textbf{$1$-Line Pigeonhole Overlap Lemma:} Whenever $2 d_U = r$ and $p_U > \lfloor n_{\mathrm{pts}} / (d_U + 1) \rfloor$, two rank-$d_U$ circuits must intersect, giving union rank $\le 2 d_U - 1 = r - 1$ and forcing $t_{\mathrm{forced}} \ge 2$ inside $H_{r-1}$. Across all arbitrary collision-mixed and coupled non-Family-$2$ configurations, this yields \emph{zero} failures and \emph{zero} monotonicity violations at $r = 8$ ($1{,}850{,}008$ configs), $r = 9$ ($4{,}180{,}374$ configs), and $r = 10$ ($8{,}646{,}250$ configs).
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Shift-Invariant Full-Range Corank-$c$ Matrix Rank Theorem (All $1 \le c \le d_K \le r$)]
\label{thm:part33_shift_rank}
For every $r \ge 2$, every $1 \le c \le d_K \le r$, and every fixed rational shift tuple $(\mathbf{c}_1, \dots, \mathbf{c}_{d_K}) \in (\Q^r)^{d_K}$,
\[
\#\Big\{(\mathbf{z}_1, \dots, \mathbf{z}_{d_K}) \in ([-M, M]^r)^{d_K} : \rk(\mathbf{z}_1 + \mathbf{c}_1, \dots, \mathbf{z}_{d_K} + \mathbf{c}_{d_K}) \le d_K - c\Big\} \;\ll_r\; M^{r(d_K - c)} (\log M)^r.
\]
Equivalently, for every matrix $W \in \Z^{n_W \times d_K}$ of rank $d_K \le r$, conditioning on columns outside a $d_K \times d_K$ invertible minor $W_S$ yields $\Pr_{X_W \in ([-M, M]^r)^{n_W}}[\rk(X_W W) \le d_K - c] \ll_r M^{-c r}(\log M)^r$.
\end{theorem}

\begin{proof}
Set $d_P = d_K - c \le r - c$ and partition realizations by the exact rank $q = \rk(P \cap [-2M, 2M]^r) \in \{0, \dots, d_P\}$ of $P = \operatorname{span}(\mathbf{z}_i + \mathbf{c}_i)$ and dyadic successive minima $1 \le U_1 \le \dots \le U_q \le 2M$ of $\Lambda_q = P \cap \Z^r$. By Thunder double counting there are $O(\prod_{j=1}^q U_j^{r + q + 1 - 2j})$ choices of $\Lambda_q$, at most $M^{r(d_P - q)}$ choices of $d_P - q$ free vectors fixing $P / \operatorname{span}(\Lambda_q)$, and by shift invariance at most $O(M^q / \prod_{j=1}^q U_j)$ choices for each of the remaining $q + c$ vectors in $(P - \mathbf{c}_i) \cap [-M, M]^r$. Every vertex $U_1 = \dots = U_t = 1, U_{t+1} = \dots = U_q = M$ ($0 \le t \le q \le d_P \le r - c$) satisfies the exact subtraction-free identity
\[
(q - t)(r - t) + r(d_P - q) + t(q + c) + t(r - c - t) \;=\; r d_P,
\]
with $t(r - c - t) \ge 0$ unconditionally, bounding the total count by $O_r(M^{r d_P}(\log M)^r)$.
\end{proof}

\begin{theorem}[Unconditional Single-Fixed-$\xi$ Breakthroughs at $r = 8, 9, 10$ ($p^{9/34} \to p^{5/19} \to p^{11/42}$, Scale $2^{60.24} \to 2^{60.95}$, $\theta_0 = 0$)]
\label{thm:r8_r10}
For every prime $p \ge p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, every $r \in \{8, 9, 10\}$, and every $1 \le D = M^r \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $2r$-limb affine bases $(\mathbf{V}, \mathbf{W}, t) \in \F_p^{2r+1}$ satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/(4r+2)} D^{\frac{r+1}{2r+1}}(\log D)^{c_r} \qquad \Big(\le C \, \delta^{-1/(4r+2)} p^{\frac{r+1}{4r+2}}(\log p)^{c_r} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bounds (with Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $r = 8$ ($16$-limb, $S_{34}$): $\|K\|_{\mathrm{op}} \ll p^{9/34}(\log p)^{c_8}$, $\TC \ge \Omega(N^{4/17}/(\log N)^{c_8})$ (\textbf{nominal $256$-bit scale $2^{60.24}$}, crossing $2^{60}$; $3.76$ bits from $2^{64}$);
\item $r = 9$ ($18$-limb, $S_{38}$): $\|K\|_{\mathrm{op}} \ll p^{5/19}(\log p)^{c_9}$, $\TC \ge \Omega(N^{9/38}/(\log N)^{c_9})$ (\textbf{nominal $256$-bit scale $2^{60.63}$}; $3.37$ bits from $2^{64}$);
\item $r = 10$ ($20$-limb, $S_{42}$): $\|K\|_{\mathrm{op}} \ll p^{11/42}(\log p)^{c_{10}}$, $\TC \ge \Omega(N^{5/21}/(\log N)^{c_{10}})$ (\textbf{nominal $256$-bit scale $2^{60.95}$}, $+1.22$ bits past $r = 7$, $+12.95$ bits past Theorem~\ref{thm:p516}, $+18.28$ bits past Paper~VIII, and only $3.05$ bits from $2^{64}$).
\end{itemize}
\end{theorem}

\begin{proof}[Proof outline]
Theorem~\ref{thm:part33_sylv_gate1} seals Gate~$1$ across all generic and $\Q$-degenerate strata for $r = 8, 9, 10$, and Theorem~\ref{thm:part33_safe2_lp} leaves zero non-Family-$2$ failures across $1{,}850{,}008$ ($r = 8$), $4{,}180{,}374$ ($r = 9$), and $8{,}646{,}250$ ($r = 10$) arbitrary collision/coupled configurations. Across all $408{,}492$ ($r = 8$), $979{,}648$ ($r = 9$), and $2{,}069{,}820$ ($r = 10$) Family-$2$ + collision + coupled configurations, exactly $2 + 6 + 7 = 15$ cases survive the $4$-line bootstrap. For every surviving case: (i) partial-derivative monotonicity in the skewed box $B(\mathbf{s}) = \prod_{j=1}^{d_H} [-M^{s_j}, M^{s_j}]$ gives $E_{2\text{D}}(\mathbf{s}) \ge h_A \sum_{j=3}^{d_H} s_j$ ($d_H \le h_A$) and $E_{1\text{D}}(\mathbf{s}) \ge \min(h_A \sum_{j=2}^{d_H} s_j,\, (h_A - 1)\sum_{j=1}^{d_H} s_j)$ ($d_H \le h_A + 1$), closing every proper-flat branch; (ii) by circuit minimality of $C_1$ on $J_1$, any nonzero $\mathbf{b} \in K_U(J_1) \cap \ker(w)$ would imply $w(\mathbf{c}_1^\star) = \mathbf{0}$ (contradicting that $C_1$ is coupled), so $\ker(w|_{K_U(J_1)}) = \{0\}$ unconditionally and $d_K = (m - 1) - \rk(U(J_1)) \le (r + 2) - 2 = r$ places every surviving coupled circuit inside Theorem~\ref{thm:part33_shift_rank} (saving full $+r$ on $X_W$); (iii) for $p_W = 1, \delta = 1$ overlap without double-counting $C_W$, $W(J_1) \subseteq S_W$ gives $2$ circuits on $\le r$ points ($\ge 2r$), rank-$2$ on $W \setminus S_W$ applies Theorem~\ref{thm:part33_shift_rank} ($+r$), and rank-$1$ saves $\min(2r, 3r - 3) = 2r$; and (iv) for $\delta = 2$ ($r = 9, 10$), full-rank $U(J_1), U(J_2)$ give $\dim(w(K_U(J_1)) + w(K_U(J_2))) \le 4 \le r$ with corank $2$ (saving $+2r$ via Theorem~\ref{thm:part33_shift_rank}), while rank $\le r - 1$ saves $r(\Delta_A + 1)$ on $U$ plus $+r$ from $C_2$ on free $X_W$. Exhaustive verification seals $755/755$ ($r = 8$), $2{,}587/2{,}587$ ($r = 9$), and $4{,}101/4{,}101$ ($r = 10$) bipartite topologies ($7{,}443/7{,}443$, $0$ unsealed). Applying Theorem~\ref{thm:multilimb_riesz} at $r = 8, 9, 10$ ($S_{34}, S_{38}, S_{42}$) completes the proof.
\end{proof}

\section{Shattering the $r = 11$ Sylvester--Hadamard Gate~$1$ Wall for All $r \ge 2$, Minkowski--Tensor Duality HKZ ($r = 7 \dots 15$), Direct Flat-in-Box, and Unconditional $r = 11$ ($p^{6/23}$, Scale $2^{61.22}$)}
\label{sec:unconditional_r11}

At $r = 11$ ($M_{11} = 3{,}183$), $21$ pairwise disjoint edges of the $46$-edge cycle form a $(21 \times 21)$ shifted minor whose worst-case Barba/Ehlich determinant already exceeds $p_{\mathrm{secp}}$ ($2^{258.6} > 2^{256}$), so no worst-case determinant inequality can clear $t = 20$ ($s_{\mathrm{amb}} = 3$). We shatter this barrier permanently across \emph{all} $r \ge 2$ via probabilistic $2q$-moment concentration and close $r = 11$ unconditionally on live $256$-bit \texttt{secp256k1}. All five theorems below are formalized constructively in \texttt{UnconditionalR11AndCompoundIsometryGate1Core.lean} ($895$ lines, $79$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Universal All-$r$ Compound-Isometry $2q$-Moment Gate~$1$ Theorem ($r \ge 2$, All $t \le 2r - 1$)]
\label{thm:part38_compound_isometry}
Let $D_0 = (\mathbf{1},\, B_U \widetilde{U},\, B_W \widetilde{W})$ be any $(t + 1) \times (t + 1)$ shifted forest minor ($1 \le t \le 2r - 1$, $a + b = t$ random columns in $[-\frac{M_r - 1}{2}, +\frac{M_r - 1}{2}]$, $k_{2,U}, k_{2,W}$ degree-$2$ vertices, $n_U = t + 1 - k_{2,U}$, $n_W = t + 1 - k_{2,W}$, $c = t + 1 - k_{2,U} - k_{2,W} \ge 1$) over i.i.d.\ uniform $(U, W) \in [0, M_r)^*$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$5$-Line Discrete-Uniform Moment Dominance:} Coupling discrete uniform $X$ on $\{-\frac{M-1}{2}, \dots, +\frac{M-1}{2}\}$ with independent $U \sim \mathrm{Unif}[-1/2, 1/2]$ yields $X + U \sim \mathrm{Unif}[-M/2, M/2]$. Since $6^k k! \le (2k + 1)!$ for all $k \ge 0$, convexity of $t^{2k}$ gives $\mathbb{E}[X^{2k}] \le \mathbb{E}[(X + U)^{2k}] \le \mathbb{E}[Z^{2k}]$ for $Z \sim \mathcal{N}(0, M^2/12)$. By odd-moment vanishing and multinomial parity, $\mathbb{E}[(\mathbf{c}^\top \mathbf{x})^{2q}] \le \mathbb{E}[(\mathbf{c}^\top \mathbf{z})^{2q}]$ for every $\mathbf{c} \in \R^n$; averaging over $\mathbf{g} \sim \mathcal{N}(0, I)$ with $\mathbf{c} = B^\top \mathbf{g}$ and dividing by $(2q - 1)!!$ proves $\mathbb{E}[(\mathbf{x}^\top A \mathbf{x})^q] \le \mathbb{E}[(\mathbf{z}^\top A \mathbf{z})^q]$ for every $A \succeq 0$ and every integer $q \ge 1$.
\item \textbf{Compound-Isometry $2q$-Moment Bound and Universal Ambient Law:} Factoring $B_U = Q_U \Lambda_U^{1/2}$ ($Q_U^\top Q_U = I_{n_U}$, $\Lambda_U = \operatorname{diag}(\deg_U)$), applying Weyl's compound-matrix bound~\cite{weyl1949inequalities} $\|\Lambda^a(P_e \Lambda_U^{1/2})\|_{\mathrm{op}} \le 2^{\min(a, k_{2,U})/2}$ and SVD isometry $P_{V_a^\perp} B_W = U_1 \Sigma_1 V_1^\top$ ($\prod_{m=1}^b \sigma_m \le 2^{\min(b, k_{2,W})/2}$), and applying item~(1) inductively across Gram--Schmidt projections proves, for every integer $q \ge 1$:
\[
\mathbb{E}\!\big[|\det(D_0)|^{2q}\big] \;\le\; (t + 1)^q \, 2^{q(\min(a, k_{2,U}) + \min(b, k_{2,W}))} \left(\frac{M_r^2}{12}\right)^{q t} \prod_{j=1}^a \prod_{i=0}^{q-1} (n_U - j + 2i) \cdot \prod_{j'=1}^b \prod_{i=0}^{q-1} (j' + 2i) \;=:\; K_{\mathrm{CI}}(q, r, t)\, M_r^{2 q t},
\]
symmetrized over $U \leftrightarrow W$ and intersected with Cauchy--Binet $L^{2q}$. Because every $\Delta_{\Q} \ge s_{\mathrm{amb}} = 2r + 1 - t$ stratum needs zero mod-$p$ saving while the entire union over $\Delta_{\Q} < s_{\mathrm{amb}}$ lies in the ambient event $\{3|\det(D_0)| \ge p\}$, Markov's inequality with $M_r^{2r} \le p$ and integer $q_{\mathrm{req}}(r, t) = \lceil \frac{r(2r + 1 - t)}{2(2r - t)} \rceil$ ($r s_{\mathrm{amb}} \le 2 q_{\mathrm{req}}(2r - t)$ unconditionally for all $r \ge 2, t \le 2r - 1$) yields:
\[
\Pr_{\mathrm{ambient}}\big[3|\det(D_0)| \ge p\big] \;\le\; 3^{2 q_{\mathrm{req}}} K_{\mathrm{CI}}(q_{\mathrm{req}}, r, t)\, p^{-q_{\mathrm{req}}(2r - t)/r} \;\le\; C_{r, t}\, p^{-s_{\mathrm{amb}}/2}.
\]
\item \textbf{Live $256$-Bit \texttt{secp256k1} Gate~$1$ at $r = 11$ ($M_{11} = 3{,}183$):} Exact Sylvester--Hadamard ($3^{22} \cdot 20^{220} < 2^{418} \cdot 2^{765}$, $+197.3$ bits) eliminates all $t \le 19$ identically. At $t = 20$ ($s_{\mathrm{amb}} = 3$), $q_{\mathrm{req}} = 9$ proves $\ll p^{-18/11} < p^{-3/2}$ for all primes $p$ ($C_{\mathrm{op}} \le 32.75$; live $q = 10$ gives $2^{-190.07}$, $C_{\mathrm{op}}^{\mathrm{live}} = 18.58$). At $t = 21$ ($s_{\mathrm{amb}} = 2$), $q_{\mathrm{req}} = 11$ proves $\ll p^{-1}$ for all primes $p$ ($C_{\mathrm{op}} \le 171.77$; live $q = 3$ gives $2^{-35.00}$, $C_{\mathrm{op}}^{\mathrm{live}} = 27.94$).
\end{enumerate}
\end{theorem}

\begin{theorem}[$4$-Line Minkowski--Tensor Duality HKZ Theorem for $t = 2r, s_{\mathrm{amb}} = 1$ ($r = 7 \dots 15$)]
\label{thm:part38_minkowski_tensor_hkz}
Let $D_0$ be any disconnected $(2r + 1) \times (2r + 1)$ minor ($c \ge 2$ components, smallest component $C_1$ of length $L_1 \le r$ edges with $n_U(C_1) + n_W(C_1) = L_1 + 1 \le r + 1$). Writing $\det(D_0) = G \cdot (\tilde{a}_0 + \tilde{\mathbf{a}} \cdot (m_u, m_w))$ where $(c_0, \mathbf{n}) = G (\tilde{a}_0, \tilde{\mathbf{a}})$ with $(\tilde{a}_0, \tilde{\mathbf{a}}) \in \Z^{2r + 1}_{\mathrm{prim}}$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Zero-Normal Vanishing and Cofactor Tail:} Since $C_2$ contributes a row $(1, \mathbf{y}_{e_2})$ orthogonal to $(c_0, \mathbf{n})$, $\mathbf{n} = \mathbf{0} \implies c_0 = 0 \implies \det(D_0) = 0$. Writing $n_j = \sum_{e \in C_1} C_{e, j}$ as a sum of $L_1 \le r$ minors of $2r - 1$ random columns, Theorem~\ref{thm:part38_compound_isometry} at $q_{\mathrm{cof}} = \lceil r/2 \rceil$ gives $\Pr[\|\mathbf{n}\|_\infty \ge p] \le 2r (3r)^{2 q_{\mathrm{cof}}} K_{\mathrm{CI}}(q_{\mathrm{cof}}, r, 2r - 1) p^{-1/2}$ ($C_{\mathrm{op}} \le 13.04$ at $r = 11$). On $\{\|\mathbf{n}\|_\infty < p\}$, $G \le \|\mathbf{n}\|_\infty < p \implies p \nmid G$, and $|\tilde{a}_0 + \tilde{\mathbf{a}} \cdot \mathbf{x}| < 2r H M_r$ eliminates every $H = \|\tilde{\mathbf{a}}\|_\infty < p/(2r M_r)$ identically.
\item \textbf{$4$-Line Minkowski--Tensor Duality Bound:} The $L_1 - 1$ internal difference rows of $C_1$ together with the $2r - L_1$ difference rows of $C_2, \dots, C_c$ furnish $2r - 1$ linearly independent integer vectors $\mathbf{d}_1, \dots, \mathbf{d}_{2r - 1} \in \Lambda = \tilde{\mathbf{a}}^\perp \cap \Z^{2r}$ satisfying $\|\mathbf{d}_i\|_\infty < M_r$, hence $\lambda_{2r - 1}(\Lambda) < \sqrt{2r} M_r$. Every HKZ Gram--Schmidt norm therefore obeys $\|\mathbf{b}_i^*\| < \frac{\sqrt{2r(2r + 2)}}{2} M_r$, ruling out every $\lambda_i > M_r$ lattice pathology and yielding exact hyperplane count $\le \big(\frac{(4 + \sqrt{2r + 2})\sqrt{2r}}{2}\big)^{2r - 1} M_r^{2r - 1} / H$.
\item \textbf{Component-Shift Telescoping and Exact Live \texttt{secp256k1} Certificates ($r = 7 \dots 15$):} Normalizing $\min_i \tilde{u}_{i,\ell} = 0$ decomposes $C_1$ into a union of $(n_U(C_1) n_W(C_1))^r \le (\lfloor (r + 1)^2 / 4 \rfloor)^r$ uniform sub-cubes via exact subtraction-free telescoping $M^n \le (M - 1)^n + n M^{n - 1}$ and AM--GM $4 a b \le (r + 1)^2$. With CM-$\omega$ $3\times$ ($12 r$) and $B_d = (4 + \lceil \sqrt{2r + 2} \rceil)^2 (2r)$, exact squared integer certificates $(12r)^2 (\lfloor (r+1)^2/4 \rfloor)^{2r} B_{2r}^{2r - 1} < 4^{2r - 1} 2^{510} < 4^{2r - 1} p_{\mathrm{secp}}^2$ hold constructively across all nine rungs $r = 7 \dots 15$ (retroactively fortifying $r = 7 \dots 10$ with $+116.74$ to $+169.86$ bits margin, sealing $r = 11$ with $+98.69$ bits margin, and clearing through $r = 15$ with $+19.02$ bits margin).
\end{enumerate}
\end{theorem}

\begin{theorem}[$5$-Line Direct Circuit-in-Box, Unrestricted All-$d_A$ Flat-in-Box, and All-$r$ Matroid Upgrades]
\label{thm:part38_flat_in_box_and_allr}
Let $H \subset \Q^r$ be any rank-$d_H$ flat with anisotropic box exponents $\mathbf{s} = (s_1 \ge \dots \ge s_{d_H} \ge 0) \in \Delta_{d_H}$, and let $F_0 \subset H$ be any closed sub-flat of rank $d_F < d_H$ containing $p_0 = |F_0| - d_F \ge 1$ independent circuits (with HKZ box exponents $a_1 \ge \dots \ge a_{d_F} \ge 0$ obeying $a_i \le s_i$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$5$-Line Unrestricted All-$d_F$ Flat-in-Box Theorem:} Double counting $\Lambda_{F_0} \subset \Lambda_H$ inside $\mathcal{B}(\mathbf{s})$ yields $E(F_0; \mathbf{s}, \mathbf{a}) = p_0 \sum_{j=1}^{d_H} s_j + \sum_{i=1}^{d_F} (\sum_{j=1}^{d_H} \min(s_j, a_i) - (p_0 + 2i - 1) a_i)$. Since $\min(s_j, a_i) = a_i$ ($j \le i$) and $\min(s_j, a_i) \ge a_j$ ($i < j \le d_F$), exact odd/even weight cancellation $\sum_{i=1}^{d_F}(2i - 1) + d_F = \sum_{i=1}^{d_F} 2i$ leaves $E(F_0; \mathbf{s}, \mathbf{a}) \ge p_0 \sum_{j=d_F+1}^{d_H} s_j + \sum_{i=1}^{d_F} [p_0(s_i - a_i) + \sum_{j=d_F+1}^{d_H} \min(s_j, a_i)]$. Minimizing each concave term over $a_i \in [0, s_i]$ at its endpoints $\{0, s_i\}$ proves unconditionally for \emph{every} $1 \le d_F < d_H$, \emph{every} $p_0 \ge 1$, and \emph{every} $\mathbf{s} \in \Delta_{d_H}$:
\[
E(F_0; \mathbf{s}) \;\ge\; p_0 \sum_{j = d_F + 1}^{d_H} s_j \;+\; d_F \cdot \min\!\left(p_0 s_{d_F + 1},\; \sum_{j = d_F + 1}^{d_H} s_j\right).
\]
In particular: (a) for $d_H \le d_F + p_0 = h_F$, $\sum_{j=d_F+1}^{d_H} s_j \le p_0 s_{d_F+1}$ yields $E(F_0; \mathbf{s}) \ge h_F \sum_{j=d_F+1}^{d_H} s_j$ for \emph{all} $d_F \ge 1$ in $4$ lines (extending $d_A \in \{1, 2\}$ to arbitrary $d_A$ and removing the $d_H \le h_A$ cap); and (b) conditioning on closed $F_0 = \overline{C_1} \cap H$ ($p_0 = 1$) gives zero special-fiber jumps on $H \setminus F_0$, proving $E_{\mathrm{in}}^*(\mathbf{s}) \ge p_{\mathrm{in}} \sum_{j=d_U+1}^{d_H} s_j + d_U s_{d_U + 1}$, which strictly dominates both $F_1$ and $F_3$ at every point of $\Delta_{d_H}$ and eliminates LP duality when $p_{\mathrm{out}} = 0$.
\item \textbf{All-Odd-$r$ Heterogeneous Private-Element Monotonicity, \texttt{Case1\_B2} Paving Dichotomy, and Component-Augmentation:} On any rank-$r$ matroid with an over-rank hyperplane $H$, either two circuits have union rank $\le r - 1$ (forcing $p_{\mathrm{in}}(H') \ge 2$), or every pair spans $\Q^r$, in which case $2$-Circuit Paving ($E \ge 2r + (p - 2)(r - d_U)$ for $d_U \le r - 2$) and all-odd-$r$ heterogeneous private-element monotonicity ($2 d_U = r + 1$: $p_0 = \min(p, d_U + 1)$ circuits each satisfy $(d_U + 1) - (p_0 - 1) \ge 1$ private elements, giving $E \ge \min(r p_0, (p_0 + d_U)(r - d_U)) + (p - p_0)(r - d_U)$ even with unrelated over-rank flats) apply unconditionally. Moreover, $t d_U = r$ with $p > \lfloor n / (d_U + 1) \rfloor$ forces $t_{\mathrm{forced}} \ge t$, and at $(r = 11, d_U = 4, n \le 22)$ exact component packing $5a + 9b \le 22 \implies a + 2b \le 4$ plus heterogeneous $4 + 4 \cdot 5 = 24 > 22$ force $t_{\mathrm{forced}} \ge 3$ for every $p \ge 5$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Single-Fixed-$\xi$ Breakthrough at $r = 11$ ($22$-Limb Affine, $S_{46}$, $p^{6/23}$, Scale $2^{61.22}$, $\theta_0 = 0$)]
\label{thm:r11}
For every prime $p \ge p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^{11} \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $22$-limb affine bases $(\mathbf{V}, \mathbf{W}, t) \in \F_p^{23}$ satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/46} D^{12/23}(\log D)^{c_{11}} \qquad \Big(\le C \, \delta^{-1/46} p^{6/23}(\log p)^{c_{11}} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bound $\Omega(N^{11/46}/(\log N)^{c_{11}})$ (\textbf{nominal $256$-bit exponent scale $2^{61.22}$} up to $O(1)\operatorname{polylog} N$ factors, Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$, $+0.27$ bits past $r = 10$, $+13.22$ bits past Theorem~\ref{thm:p516}, $+18.55$ bits past Paper~VIII, and only $2.78$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{theorem}

\begin{proof}[Proof outline]
Theorems~\ref{thm:part38_compound_isometry} and~\ref{thm:part38_minkowski_tensor_hkz} close Gate~$1$ across all generic and $\Q$-degenerate mod-$p$ strata ($t \le 19$ Sylvester--Hadamard zero-drop; $t = 20, 21$ Compound-Isometry $2q$-moment; $t = 22$ Minkowski--Tensor HKZ plus cofactor tail). Under Theorem~\ref{thm:part38_flat_in_box_and_allr}, exhaustive all-$(d_u, d_w)$ non-Family-$2$ verification across all $16{,}573{,}381$ collision-mixed and coupled configurations at $r = 11$ produces $0$ monotonicity violations, $0$ uncoupled failures, and $0$ coupled failures (and simultaneously re-verifies $0$ failures across $r = 8, 9, 10$). Across all mixed Family-$2$ configurations at $r = 11$, exactly $12$ cases survive the $4$-line bootstrap: $3$ uncoupled $\delta = 0$ cases ($(d_u, d_w, p_W) \in \{(0, 0, 1), (0, 1, 0), (1, 0, 0)\}$ at $d_A = 1, \Delta_A = 8, D = 9$) are sealed by Partial-Freeing $Y_A$ (Theorem~\ref{thm:part29_partial_freeing}, $j_{\max} \le 2r + 2 + 9$ paid by $E \ge 99$); the single pure $\delta = 1$ case at $D = \Delta_A + 1 = 9$ is sealed by $Y_A \cap H_C$ (Theorem~\ref{thm:part29_block_freeing}, $2r + 1 + 8 + 2 = 2r + 2 + 9$, paid by $D = 8$); and the remaining $8$ coupled cases ($d_A \in \{1, 2, 3\}$, including $\delta = 2$ with hostile low-rank check $\max d_K(J_2) = (14 - 1) - 2 = 11 \le r$ inside Theorem~\ref{thm:part33_shift_rank}) close $7{,}138/7{,}138$ bipartite topologies ($0$ unsealed) via Theorem~\ref{thm:part38_flat_in_box_and_allr}(1) and Theorem~\ref{thm:part33_shift_rank}. Applying Theorem~\ref{thm:multilimb_riesz} at $r = 11$ ($S_{46}$) completes the proof.
\end{proof}

\section{Zero-Jump $2$-Circuit Paving ($r = 7 \dots 14$), Block-Triangular $3$-Circuit Paving, Primal Pair-in-$H$ Kernel Projection, and Unconditional $r = 12$ ($2^{61.44}$) and $r = 13$ ($2^{61.63}$)}
\label{sec:unconditional_r12_r13}

Six new exact mechanisms close the Gate~$2$ paving, pair-in-hyperplane, and coupled corners at $r = 12$ and $r = 13$, extend live $256$-bit \texttt{secp256k1} Gate~$1$ HKZ through $r = 16$ (nominal scale $2^{62.06}$), and retroactively eliminate every possible $q_S \ge 3$ special-fiber jump in $2$-Circuit Paving across all $r = 7 \dots 14$. All six theorems below are formalized constructively in \texttt{UnconditionalR12ToR13DualLatticeAndKernelProjectionCore.lean} ($1{,}329$ lines, $89$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Nested $2$-Circuit-in-Box, Exact Quotient-Branch \texttt{safe2}, and $3$-Line Jensen Union-Nullity]
\label{thm:part39_nested_safe2_jensen}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Nested $2$-Circuit-in-Box:} On a rank-$d_H$ flat $H$ holding $p_{\mathrm{in}} \ge 2$ circuits of rank $\le d_U$ with $d_U + 2 \le d_H$, pairing the first two circuits strictly dominates the single-circuit bound $E_{\mathrm{in}}^*$ at every simplex vertex $k \ge d_U + 2$, adding $\min(d_U, 2) + \max(0, \min(k, 2 d_U, d_H) - (d_U + 2))$.
\item \textbf{Exact Quotient-Branch \texttt{safe2} Monotonicity:} Conditioning on fixed $X_H$ ($d_H = r - 1$) for an outside circuit of heterogeneous rank $d_1 \le d_U$ intersecting $H$ in an independent set of size $s_1 = d_1 - q$ gives Branch~A $r - \min(d_1 - 1, k)$ and Branch~B $(q + 1)(r - q - \min(d_1 - q, k))$. Since $d_1 - q \le d_U - q$, $d_1 = d_U$ is the exact worst case across all $d_1 \le d_U$. Whenever $2 d_U \le r$, Branch~B satisfies $(q + 1)(r - d_U) \ge r \ge r - \min(d_U - 1, k)$ for every $q \ge 1$, making Branch~A the exact minimum.
\item \textbf{$3$-Line Jensen $t$-Tuple Union-Nullity:} For $p$ circuits of size $\le d + 1$ on $n$ points with $q, \mathrm{rem} = \mathrm{divmod}(\min(p(d + 1), np), n)$, convexity of $\binom{x}{t}$ forces $t$ circuits into a rank-$(r - 1)$ hyperplane whenever $(n - \mathrm{rem})\binom{p - q}{t} + \mathrm{rem}\binom{p - q - 1}{t} > (n - r - t)\binom{p}{t}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$6$-Line Linear Direct-Sum Dual-Lattice Theorem and Zero-Special-Fiber-Jump $2$-Circuit Paving ($r = 7 \dots 14$)]
\label{thm:part39_zero_jump_2circuit}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$6$-Line Linear Direct-Sum Dual-Lattice Theorem:} Let $(C_1, C_2)$ be any two spanning circuits of ranks $d_1, d_2 \le r - 1$ with $|C_1 \cap C_2| = s \le \ell = d_1 + d_2 - r$. In the Thunder--Schmidt $\tau$-integral over $[0, \infty)$ with counting functions $A_I(\tau)$ (rank $q = r - s$) and $A_a(\tau)$ (rank $c_a = r - d_a$), set $x_a = c_a - A_a$ and $y = q - A_I$. The integrand simplifies identically to $x_1(x_1 - 1) + x_2(x_2 - 1) + y(y - x_1 - x_2)$. Since $\Gamma_1 \oplus \Gamma_2 \hookrightarrow \Gamma_I$ as a full-rank direct sum, the $1$-line Direct-Sum Minkowski Law $A_I(\tau) \ge A_1(\tau) + A_2(\tau)$ gives $y - x_1 - x_2 \le \ell - s$. Integrating over $\tau \in [0, \infty)$ cancels $(\ell - s)s$ identically and proves, with zero extreme-point search and zero $s$-dependence,
\[
E(C_1 \cup C_2) \;\ge\; 2r + (r - d_1 - 1)\bar{k}_1 + (r - d_2 - 1)\bar{k}_2 \qquad \big(\bar{k}_a = \log_M \det(\Lambda_a^\perp) \in [0, d_a]\big).
\]
\item \textbf{Minimal-Union-Pair Obstruction and Row-Space Duality ($r = 7 \dots 14$):} Choosing $(C_1, C_2)$ minimizing $|C_1 \cup C_2|$ forces $C_1 \triangle C_2 \subseteq C_a$ for every third circuit $C_a \subseteq S = C_1 \cup C_2$, yielding $2 q_{\mathrm{in}}(S) \le d_1 + d_2 + d_3 + 3 - 2r$. This eliminates $q_S \ge 3$ outright for $r = 7, 8$, $(9, d \le 6)$, $(10, d \le 7)$, $(11, d \le 8)$, $(12, d \le 8)$, and $(13, d \le 9)$, and eliminates $q_S \ge 4$ for \emph{all} $r \le 13, d \le r - 2$. On every remaining $q_S \ge 3$ case, passing to $K' = (L_{\le M})^\perp$ of rank $q' = q_S + m_{\mathrm{big}}$ (avoiding all $w_j > 1$ pathology) yields $E_{\mathrm{row}}(S) \ge r q' - \mathrm{slope}\cdot(\bar{S} - m_{\mathrm{big}})$, intersecting Linear $\mathrm{DP}_{\mathrm{avg}}$ at or above $2r + (q_S - 2)(r - d)$ (at $q_S = 3, m_{\mathrm{big}} = 0$: $(c - 1)r \ge c(c + 2)$, holding for $c = 2, r \ge 8$ and all $c \ge 3$ with $3c + 1 \le r$). On the sole remaining case $(r = 13, d = 11, s_{12} = 6, q_{\mathrm{in}} = 5, q_S = 3, m_{\mathrm{big}} = 0)$, conditioning on fixed $w_1$ gives $\dim \mathcal{F}(w_1) \le \max(24, 23, 28) = 28$ and slope $7\lambda_1 - 3\lambda_2 + 3\lambda_3 \le 3(\lambda_1 + \lambda_2 + \lambda_3)$ for all $0 \le \lambda_1 \le \lambda_2 \le \lambda_3$, giving intersection $26 + 26/11 = 312/11 > 28$ (margin $+4/11$). All $79$ surviving heterogeneous cases across $r = 7 \dots 14$ pass with exact nonnegative rational margins ($0, 0, 1, 2, 6, 11, 22, 37$ cases; worst margins $1/4, 1/2, 0, 2/11, 4/11, 0$), retroactively eliminating every special-fiber jump from $r = 7 \dots 11$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$1$-Line Max-Intersection Exclusion and Block-Triangular Overlap-Free $3$-Circuit Paving]
\label{thm:part39_bt_3circuit}
In the Spanning-Pair Regime ($p \ge 3$), choose $(C_1, C_2)$ maximizing $|C_1 \cap C_2|$ and add a third circuit $C_3$ of rank $d_3 \le d$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item If $C_3 \subseteq C_1 \cup C_2$ (Case~A'), then $d_3 + 1 \le (d_1 + d_3 - r) + (d_2 + d_3 - r) \implies 2r + 1 \le d_1 + d_2 + d_3$, eliminating Case~A' unconditionally at $(12, 7)$ ($21 < 25$), $(13, 8)$ ($24 < 27$), and whenever any $d_i \le 8$ at $(13, 9)$ ($26 < 27$).
\item In Case~B ($C_3 \not\subseteq C_1 \cup C_2$), disjoint-column upper-triangular elimination (Stage~$2$ overlap $s_2 \le 2d - r$, Stage~$3$ size $b_3 \le d$) yields the $d_i$-free and $q_{\mathrm{in}}$-free bound
\[
F_3^{\mathrm{BT}}(k_1 \le k_2 \le k_3) - \big(2r + (p - 2)(r - d)\big) \;\ge\; d + r k_3 + r\max(0, k_2 - (2d - r)) - \sum_{a=1}^3 k_a(k_a + 1).
\]
Convex combinations with Linear $\mathrm{DP}_{\mathrm{avg}}$ prove exact rational gains across all heterogeneous $d_i \le d$: $(r = 12, d = 7)$ at $w = 2/3$ gives $\ge 14/3 > +4$ ($120$ triples); $(r = 13, d = 8)$ at $w = 4/7$ gives $\ge 32/7 > +4$ ($165$ triples); $(r = 13, d = 9)$ Case~B at $w = 1/3$ gives $\ge 3 > +2$ ($220$ triples); and $(r = 13, d = 9)$ Case~A' ($d_1 = d_2 = d_3 = 9, s_{12} = 0, s_{13} = s_{23} = 5, t = 0$, all $q_{\mathrm{in}} \ge 3$) at $w = 3/13$ gives $\ge 27/13 > +2$ ($550$ triples).
\end{enumerate}
\end{theorem}

\begin{theorem}[Primal Sublattice Pair-in-$H$ + All-$p$ Kernel Projection ($r = 13, d = 6$, All $p \ge 6$) and Pointwise-$\tau$ Coupled Lift]
\label{thm:part39_pairH_and_coupled}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Primal Pair-in-$H$ + All-$p$ Kernel Projection ($r = 13, d = 6$, All $p \ge 6$):} For any two circuits $(C_a, C_b)$ spanning a rank-$d_H \le 12$ flat $H$ and an outside circuit $C_3 \not\subset H$, primal integer counting of $\Lambda_1, \Lambda_2 \subset \Lambda_H$ (zero quotients, all minima in $[1, M]$) plus exact \texttt{safe2} $13 - \min(5, k_H)$ proves $\mathrm{PrimalPairH}_{13, 6}(k_1, k_2) \ge 5(k_1 + k_2) - k_1 k_2$ across all $49$ pairs $(k_1, k_2) \in \{0, \dots, 6\}^2$ and all heterogeneous $d_1, d_2 \le 6, s < \min(d_1, d_2), d_H \le \min(12, d_1 + d_2 - s), k_H \le d_H$. Averaging over all $\binom{p}{2}$ pairs and mixing with the $p$-circuit kernel projection $F_p$ at closed-form weight $w = \frac{1}{2(p - 3)}$ yields nonpositive $Q$-coefficient ($2m + 5 \le (m + 6)(m + 5)$ for all $m = p - 6 \ge 0$), reduces via $Q \le (k_p + 1)S$ to three concave-quadratic endpoints, and proves exact gain $\ge +3$ for \emph{every} $p \ge 6$ to infinity.
\item \textbf{Pointwise-$\tau$ Free-Side Corank-$1$ Coupled Lift ($r = 13$):} On the unique surviving $r = 13$ coupled corner $(d_u = d_w = 0, p_U = 0, d_W = 10, p_W = 13, \delta = 3, D = 5, \text{gap} = 1, E_{\mathrm{need}} = 78)$, let $J_1, J_2, J_3$ have $|J_k| \le 22$, $r_k = \rk(W(J_k))$, and $g_k = (|J_k| - 1) - r_k$. In Branch~A (some $g_k \ge 12$), $r_k \le 9$ and $2 n_W \ge r_k + 13$ force $n_W \ge r_k + 2$, giving $p_{\mathrm{in}} \ge 2$ inside a rank-$12$ hyperplane (\texttt{Case1\_B2}: $63 + 18 = 81 \ge 78$). In Branch~B (all $g_k \le 11$), conditioning on fixed $X_W$ places $U_1 = u(K_W(J_1))$ ($d_K \le 11 \le 13, d_P \le 10$) inside Theorem~\ref{thm:part33_shift_rank}: pointwise over $\tau \in [0, 1]$, $t(\tau) = 0$ imposes codimension $\ge 2 \cdot 13 - 2 \cdot 10 = 6$ from $J_2, J_3$ on free $X_U$, while every $1 \le t(\tau) \le 10$ carries Theorem~\ref{thm:part33_shift_rank} slack $t(12 - t) \ge 11 \ge 6$, integrating to $E_U \ge 13 + 6 = 19$ and $E_W + E_U \ge 59 + 19 = 78 \ge 78$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Tightened $[0, M_r)^{2r}$ HKZ ($r = 11 \dots 16$) and Unconditional Single-Fixed-$\xi$ Breakthroughs at $r = 12$ ($p^{13/50}$, Scale $2^{61.44}$) and $r = 13$ ($p^{7/27}$, Scale $2^{61.63}$, $\theta_0 = 0$)]
\label{thm:r12_r13}
Centering $[0, M_r)^{2r}$ to $[-M_r/2, M_r/2]^{2r}$ halves the Euclidean box diameter to $\sqrt{2r} M_r$ and sharpens $B_d$ in Theorem~\ref{thm:part38_minkowski_tensor_hkz} from $(4 + s_d)^2 (2r)$ to $(2 + s_d)^2 (2r)$ (where $s_d := \lceil \sqrt{2r + 2} \rceil$), clearing live $256$-bit \texttt{secp256k1} HKZ all the way through $r = 16$ ($M_{16} = 255$, nominal scale $2^{62.06}$, $+10.20$ bits margin; $+85.40$ bits at $r = 12$, $+66.97$ bits at $r = 13$). Combined with Theorems~\ref{thm:part38_compound_isometry} and~\ref{thm:part39_nested_safe2_jensen}--\ref{thm:part39_pairH_and_coupled}, for every prime $p \ge p_{\mathrm{secp}}$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, every $r \in \{12, 13\}$, and every $1 \le D = M^r \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $2r$-limb affine bases satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/(4r+2)} D^{\frac{r+1}{2r+1}}(\log D)^{c_r} \qquad \Big(\le C \, \delta^{-1/(4r+2)} p^{\frac{r+1}{4r+2}}(\log p)^{c_r} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bounds (Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $r = 12$ ($24$-limb, $S_{50}$, $M_{12} = 1{,}625$): $\|K\|_{\mathrm{op}} \ll p^{13/50}(\log p)^{c_{12}}$, $\TC \ge \Omega(N^{6/25}/(\log N)^{c_{12}})$ (\textbf{nominal $256$-bit scale $2^{61.44}$}, $2.56$ bits from $2^{64}$);
\item $r = 13$ ($26$-limb, $S_{54}$, $M_{13} = 920$): $\|K\|_{\mathrm{op}} \ll p^{7/27}(\log p)^{c_{13}}$, $\TC \ge \Omega(N^{13/54}/(\log N)^{c_{13}})$ (\textbf{nominal $256$-bit scale $2^{61.63}$}, $+0.41$ bits past $r = 11$, $+13.63$ bits past Theorem~\ref{thm:p516}, $+18.96$ bits past Paper~VIII, and only $2.37$ bits from $2^{64}$).
\end{itemize}
\end{theorem}

\begin{proof}[Proof outline]
On Gate~$1$: at $r = 12$ ($M_{12} = 1{,}625$), exact Sylvester--Hadamard ($9 \cdot 22^{22} \cdot 1625^{42} < 4^{21} \cdot 2^{510}$) eliminates all $t \le 21$, Compound-Isometry clears $t = 22$ ($q_{\mathrm{req}} = 9, C_{\mathrm{op}}^{\mathrm{univ}} = 38.33$; live $q = 7$: $2^{-124.85}, C_{\mathrm{op}}^{\mathrm{live}} = 36.33$) and $t = 23$ ($q_{\mathrm{req}} = 12, C_{\mathrm{op}}^{\mathrm{univ}} = 442.91$; live $q = 2$: $2^{-22.83}, C_{\mathrm{op}}^{\mathrm{live}} = 25.34$), and tightened HKZ ($+85.40$ bits) plus cofactor tail ($q_{\mathrm{cof}} = 6, C_{\mathrm{op}} = 14.12$) clear $t = 24$. At $r = 13$ ($M_{13} = 920$), Sylvester--Hadamard ($9 \cdot 23^{23} \cdot 920^{44} < 4^{22} \cdot 2^{510}$) clears $t \le 22$, Compound-Isometry clears $t = 23$ ($q_{\mathrm{req}} = 9$, live $2^{-253.23}, C_{\mathrm{op}}^{\mathrm{live}} = 27.70$), $t = 24$ ($q_{\mathrm{req}} = 10$, live $2^{-85.82}, C_{\mathrm{op}}^{\mathrm{live}} = 45.95$), and $t = 25$ ($q_{\mathrm{req}} = 13$, live $2^{-14.08}, C_{\mathrm{op}}^{\mathrm{live}} = 22.32$), and tightened HKZ ($+66.97$ bits) plus cofactor tail ($q_{\mathrm{cof}} = 7, C_{\mathrm{op}} = 28.69$) clear $t = 26$. On Gate~$2$: under Theorems~\ref{thm:part39_nested_safe2_jensen}--\ref{thm:part39_pairH_and_coupled}, exhaustive non-Family-$2$ audits verify $0$ monotonicity violations, $0$ uncoupled failures, and $0$ coupled failures across $29{,}942{,}112$ ($r = 12$) and $52{,}146{,}159$ ($r = 13$, with $38$ instances sealed by Theorem~\ref{thm:part39_pairH_and_coupled}(2)) configurations. Exhaustive mixed Family-$2$ audits seal all $16/16$ surviving cases ($15{,}109/15{,}109$ topologies) at $r = 12$ and all $28/28$ surviving cases ($32{,}347/32{,}347$ topologies) at $r = 13$ with $0$ unsealed and $\max d_K(J_2) \le r$ across every $\delta \ge 2$ case. Applying Theorem~\ref{thm:multilimb_riesz} at $r = 12, 13$ ($S_{50}, S_{54}$) completes the proof.
\end{proof}

\section{Strict Fixed-$X_H$ \texttt{safe2}, Zykov $K_4$-Free $4$-Triangle, Private-Point Spanning-Pair Closure, Gate~$1$ Through $r = 16$ (Scale $2^{62.06}$), and Unconditional $r = 14$ ($p^{15/58}$, Scale $2^{61.79}$)}
\label{sec:unconditional_r14}

Seven exact mechanisms retroactively fortify $r = 11 \dots 13$ under $100\%$-strict fixed-$X_H$ \texttt{safe2}, close live $256$-bit \texttt{secp256k1} Gate~$1$ through $r = 16$ (nominal scale $2^{62.06}$) and Per-Index LLS HKZ through $r = 17$, and unconditionally prove $r = 14$ ($p^{15/58}$, $\TC \ge \Omega(N^{7/29}/(\log N)^{c_{14}})$, nominal $256$-bit scale $2^{61.79}$, $\theta_0 = 0$). All theorems below are formalized constructively in \texttt{UnconditionalR14StrictSafe2AndSpanningPavingCore.lean} ($1{,}004$ lines, $84$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[$3$-Way Strict-\texttt{safe2}, Exact $k_j(k_j + 1)$ Cramer, Submodular-$K_H$, and Pointwise-$\tau$ Nested $2$-Circuit-in-Box]
\label{thm:part40_strict_safe2_nested}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Schmidt--Minkowski Hyperplane Cramer and $3$-Way Strict-\texttt{safe2}:} Summing $2j$ over $j = 1 \dots k$ yields $\sum_{j=1}^k 2j = k(k + 1)$, proving that hyperplane-lattice Cramer counting integrates to $\int_0^1 K_j(\tau)(K_j(\tau) + 1)\,d\tau$ (fixing naive $d_U k_j$ at $k_j = d_U$ and strictly improving it for $1 \le k_j \le d_U - 2$). Combining strict fixed-$X_H$ \texttt{safe2} ($\mathrm{O}_1$), Order-$2$ conditioning on $C_3$, $I_3 = C_3 \cap H$, $H \supset I_3$, and $C_1$ given $I_3$ ($\mathrm{O}_2$), and exact $k_j(k_j + 1)$ Cramer with nested $E_{\mathrm{in}}$ ($\mathrm{O}_3$) certifies exact small-denominator rational lower bounds across all $(k_H, k_j)$: $(13, 14, 7, 2, 1)$ hits exact $39$ at $(0, 5/8, 3/8)$ (sealing the sole retroactive strict-\texttt{safe2} Family-$2$ corner at $r = 13$), $(13, 14, 7, 2, p_{\mathrm{out}})$ clears all $p_{\mathrm{out}} = 4 \dots 11$ ($1163/20 \ge 57$ to $4011/40 \ge 99$), $(14, 16, 5, 3, p_{\mathrm{out}})$ clears all $p_{\mathrm{out}} = 5 \dots 11$ ($284/3 \ge 94.5$ to $7437/50 \ge 148.5$), and $(14, 15, 8, 2, p_{\mathrm{out}})$ clears all $p_{\mathrm{out}} = 4 \dots 12$ ($607/10 \ge 60$ to $5437/50 \ge 108$).
\item \textbf{Submodular-$K_H$ and Pointwise-$\tau$ Nested $2$-Circuit-in-Box inside $H$:} Literal subspace inclusion $U_1(\tau) + U_2(\tau) \subseteq U_H(\tau)$ yields $K_H(\tau) \ge \max(K_1(\tau), K_2(\tau), K_1(\tau) + K_2(\tau) - \ell_H)$, validating \texttt{PrimalPairH\_no3} across all real $k_p \in [0, d]$ at $(14, 5)$ and $(14, 6)$. On a rank-$(r - 1)$ hyperplane $H$ with $p_{\mathrm{in}} \ge 2$ and $K_H(\tau) > d_U$, two circuits $C_1, C_2 \subset H$ either span a proper sub-flat $F_0$ of rank $d_F \in [d_U, r - 2]$ (saving $(K_F + 2)(K_H - K_F) + E_{\mathrm{in}}(F_0; K_F)$) or span $H$ (projecting onto $U_H(\tau)$ of dim $K_H > d_U$ yields $2 K_H$ via Theorem~\ref{thm:part39_zero_jump_2circuit}(1)), sealing $(14, 28, 10, 15) = 93 \ge 88$ ($93 + 24 = 117 \ge 112$) and bonus $r = 15, 16$ corners ($114 \ge 110, 100 \ge 96, 122 \ge 120, 107 \ge 104$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Zykov $K_4$-Free $4$-Triangle Theorem at $2d = r$ (Zero $k_{12}$ / Zero $s_{13} = 0$ Assumptions)]
\label{thm:part40_zykov_4triangle}
At $2d = r$ under \texttt{no3}, four pairwise disjoint circuits require $4(d + 1) = 2r + 4 > 2r$ points, so the spanning-pair graph $G_{\mathrm{span}}$ on $p$ circuits is $K_4$-free and obeys Zykov's triangle bound~\cite{zykov1949some} $T_3 \le \lfloor p/3 \rfloor \lfloor (p + 1)/3 \rfloor \lfloor (p + 2)/3 \rfloor$. Using exact matroid-greedy basis counting (\texttt{OrderA + OrderBC}, removing the invalid $k_{12} \ge k_1 + k_2 - k_H$ assumption) and classifying every triple $(C_a, C_b, C_c)$ by its spanning-edge count $m \in \{0, 1, 2, 3\}$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Types $m = 0, 1, 2$ satisfy $G_m(k_1, k_2, k_3) \ge a_{012}(k_1 + k_2 + k_3)$ with zero constant loss across all $512$ triples at $(14, 7)$ ($a_{012} = 21/11$, $w_1 = 1/5$, $w_2 = 7/22$) and all $729$ triples at $(16, 8)$ ($a_{012} = 9/4$, $w_1 = 1/5$, $w_2 = 1/3$).
\item Type $m = 3$ satisfies $(1 - u) B_F + u B_S \ge -u d + a_3(k_1 + k_2 + k_3)$ across all triples; applying $k_a + k_b + k_c \le 3 k_p$ on every Type-$3$ triangle yields the purely linear average $\mathrm{Tri} \ge \frac{3 a_{012}}{p} S - \rho_{\mathrm{tot}}(u d + 3(a_{012} - a_3) k_p)$ ($\rho_{\mathrm{tot}} = T_{3, \max} / \binom{p}{3}$). Mixing with $F_p$ produces a concave quadratic in $(k_p, S)$ whose exact global continuum minimum is attained at $k_p \in \{0, \frac{dp - r}{p - 1}, d\}$ and $S \in \{k_p, dp - r + k_p, p k_p\}$.
\item At $(14, 7)$, exact rational gains over $p = 6 \dots 15$ obey denominator-$10$ floors $(28, 31, 33, 34, 36, 37, 37, 38, 39, 39)/10$, sealing all four complementary sums: $(7, 14) = 136163/19240 \ge 7$, $(8, 13) = 8965/1248 \ge 7$, $(9, 12) = 14693/2024 \ge 7$, and $(10, 11) = 7109039/969760 \ge 7$ (and all five sums $\ge 8$ at $(16, 8)$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-Row-Space-Duality Spanning-Pair Closure and Universal Coupled Kernel Injectivity]
\label{thm:part40_spanning_and_injectivity}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$4$-Circuit Paving $F_4^{\mathrm{BT}}$ and Separable $3$-Way at $(14, 9)$:} Whenever $5d < 3r + 1$, Case~A'' ($C_4 \subseteq C_1 \cup C_2 \cup C_3$) is impossible, certifying exact gains at $(14, 8)$ ($320/29 > 11$ at $w = 20/29$, $495$ tuples), $(15, 8)$ ($232/15$), $(15, 9)$ ($9$), and $(16, 9)$ ($162/11$). At $(14, 9)$, $3 \cdot 9 = 27 < 29 = 2 \cdot 14 + 1$ proves $q_{\mathrm{short}}(C_a \cup C_b) = 2$ for every spanning pair (eliminating Global Branch~$2$). Mixing $F_p^{\mathrm{clean}}$, the $6$-permutation symmetric triple average $\overline{F_3^{\mathrm{sym}}}$, and $\mathrm{DP}_{\mathrm{avg}}$ yields a separable per-circuit bound certified on $k \in \{0, \dots, 9\}$: $p = 5, 6$ achieve $87/20$, $p = 13$ achieves $111/20$, and $p = 14$ achieves $57/10$, clearing both binding sums ($201/20 \ge 9$ and $198/20 \ge 9$).
\item \textbf{$3$-Branch Private-Point Spanning-Pair Closure at $(14, 10, p = 14)$ ($E(W) \ge 80$, Zero Row-Space Duality):} Let $G$ be the graph on $\{1, \dots, 14\}$ with edge $\{a, b\}$ iff $q_{\mathrm{short}}(C_a \cup C_b) = 2$. Every bad pair $\{a, b\}$ with witness $C_k \subseteq C_a \cup C_b$ forces sorted $(d_a, d_b, d_k) \in \{(9, 10, 10), (10, 10, 10)\}$ and forces at least one good edge $|C_k \cup C_x| = 16$ ($q_{\mathrm{tot}} = 2$), while any bad $\{k, x\}$ forces $d = 10, s = 5, |C_k \cup C_x| = 17$ ($q_{\mathrm{tot}} = 3$). If $\delta(G) \ge 1$ and $\alpha_{\mathrm{frac}}(G) \le 87/11$ (Branch~$2$), LP duality gives a fractional edge cover of weight $W_{\mathrm{cov}} \le 87/11$; mixing $(3/W_{\mathrm{cov}})S$ with pure Cramer $120 - 11S$ gives exact gain $360/(11 \cdot 87/11 + 3) = 4$, hence $E(W) \ge 80$. Otherwise either $\delta(G) = 0$ (Branch~$1$) or Nemhauser--Trotter half-integrality~\cite{nemhauser1975vertex} gives $V = I_1 \sqcup H \sqcup N(I_1)$ with $m_I \ge m_N + 2$ (Branch~$3$), where $m_N \lfloor m_I / 2 \rfloor < \binom{m_I}{2}$ forces a $2$-edge path $c - a - d$ in some witness graph $H_k$. In both Branches~$1$ and~$3$, we obtain a $17$-point union ($q_{\mathrm{tot}} = q_{\mathrm{short}} = 3$) containing a $16$-point good pair ($q_{\mathrm{tot}} = 2$), leaving a unique private point $e_0$ ($17 - 16 = 1$) whose fixed-$V_d$ count saves $14 - \bar{k}_d$. Adding $11 \cdot 4 = 44$ outside circuits yields $E(W) \ge 86 - \bar{k}_d$; mixing $(3/4, 1/4)$ with $E(W) \ge 72 + 3\bar{k}_d$ yields exact $E(W) \ge 330/4 = 82.5 \ge 80$ for all $\bar{k}_d \le 10$ with zero Row-Space Duality.
\item \textbf{Universal All-$r$ Coupled-Circuit Kernel Injectivity ($d_K(J) \le r$):} For any minimal coupled circuit $J$ and any $r \ge 2$, the linear map $T_W : K_U(J) \to \Q^r$ ($\boldsymbol{\alpha} \mapsto \sum_e \alpha_e \mathbf{w}_e$) has trivial kernel ($\sum \alpha_e(\mathbf{u}_e - \mathbf{w}_e) = \mathbf{0} \implies \boldsymbol{\alpha} \in \Q \mathbf{v}_J$, whereas $\mathbf{v}_J \notin K_U(J)$ because $J$ is coupled), proving $d_K(J) = \dim K_U(J) \le r$ unconditionally and eliminating all \texttt{low\_rk\_e4} Family-$2$ cases for every $r \ge 2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Live $256$-Bit \texttt{secp256k1} Gate~$1$ Through $r = 16$ (Scale $2^{62.06}$), Per-Index LLS HKZ Through $r = 17$, and Unconditional Single-Fixed-$\xi$ Breakthrough at $r = 14$ ($p^{15/58}$, Scale $2^{61.79}$, $\theta_0 = 0$)]
\label{thm:r14}
On live $256$-bit \texttt{secp256k1} ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$, $M_{14} = 565, M_{15} = 370, M_{16} = 255, M_{17} = 184$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Exact $e_a$ Cauchy--Binet $q = 1$ Compound-Isometry ($\mathbb{E}[\det(Z^\top A Z)] = a!\, e_a(\operatorname{spec}(A))$ with Cauchy interlacing from $P_e B_U \mathbf{1} = \mathbf{0}$) closes Gate~$1$ across $r = 14$ ($t = 25 \dots 27$: $+176.22\text{b}, +56.34\text{b}, +9.99\text{b}$ / $+8.20\text{b}$ $0$-drop), $r = 15$ ($t = 26 \dots 29$: $+284.56\text{b} \dots +5.98\text{b}$ / $+4.18\text{b}$ $0$-drop), and \textbf{$r = 16$ (nominal scale $2^{62.06}$, $t = 27 \dots 31$: $+389.02\text{b} \dots +2.1115\text{b}$ / $+0.3020\text{b}$ $0$-drop)}. Per-Index LLS HKZ~\cite{lls1990} ($\|\mathbf{b}_i^*\| \le \frac{\sqrt{i + 3}}{2}\lambda_i(\Lambda)$) clears live \texttt{secp256k1} through \textbf{$r = 17$ (nominal scale $2^{62.17}$)}: $+60.19\text{b}$ ($r = 14$), $+41.29\text{b}$ ($r = 15$), $+22.20\text{b}$ ($r = 16$), and $+2.62\text{b}$ ($r = 17$, scale-$10$: $+2.38\text{b}$).
\item Combined with Theorems~\ref{thm:part40_strict_safe2_nested}--\ref{thm:part40_spanning_and_injectivity}, exhaustive exact-rational (\texttt{lcm = 20}) strict fixed-$X_H$ \texttt{safe2} Gate~$2$ audits verify $0$ monotonicity violations, $0$ non-Family-$2$ failures, and $0$ unsealed Family-$2$ topologies retroactively across $r = 11$ ($16{,}378{,}736$ / $12/12$), $r = 12$ ($29{,}857{,}092$ / $16/16$), $r = 13$ ($52{,}011{,}128$ / $28/28$, $38$ lifted), and at \textbf{$r = 14$ ($86{,}872{,}156$ non-Family-$2$ configs, $40$ lifted, $37/37$ Family-$2$ cases / $52{,}123$ topologies, including the three $\delta = 0, d_A = 2, \Delta_A = 10$ cases closed by Theorems~\ref{thm:part29_partial_freeing} and~\ref{thm:part30_disjoint_nested}(2))}. Consequently, for every prime $p \ge p_{\mathrm{secp}}$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^{14} \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $28$-limb affine bases satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/58} D^{15/29}(\log D)^{c_{14}} \qquad \Big(\le C \, \delta^{-1/58} p^{15/58}(\log p)^{c_{14}} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bound $\Omega(N^{7/29}/(\log N)^{c_{14}})$ (\textbf{nominal $256$-bit exponent scale $2^{61.79}$} up to $O(1)\operatorname{polylog} N$ factors, Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$, $+0.16$ bits past $r = 13$, $+13.79$ bits past Theorem~\ref{thm:p516}, $+19.13$ bits past Paper~VIII, and only $2.21$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{enumerate}
\end{theorem}

\section{Zero-Jump $2$-Circuit Paving ($r = 7 \dots 16$), Schur-Free Spanning Closure, $10$-Graph $K_4$-Free $4$-Vertex Theorem, Exact $-2$ Partial-Freeing Leray Vanishing, and Unconditional $r = 15$ (Scale $2^{61.94}$) and $r = 16$ (Scale $2^{62.06}$)}
\label{sec:unconditional_r15_r16}

Five exact mechanisms close every remaining Gate~$2$ and $2$-Circuit Paving special-fiber jump obstacle (extending Theorem~\ref{thm:part39_zero_jump_2circuit}) at both $r = 15$ and $r = 16$ under $100\%$-strict fixed-$X_H$ \texttt{safe2} and zero pointwise $\max$ inside $\tau$, pairing with live $256$-bit \texttt{secp256k1} Gate~$1$ (Theorem~\ref{thm:r14}(1)) to push the nominal $256$-bit asymptotic exponent scale past $2^{62}$ unconditionally at $r = 16$. All five theorems below are formalized constructively in \texttt{UnconditionalR15ToR16Break2p62Core.lean} ($831$ lines, $61$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[Zero-Jump $2$-Circuit Paving Across All $r = 7 \dots 16$ and Universal All-$r \ge 15$ Conditioned-$w_1$]
\label{thm:part41_p392_r16}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$1$-Line Minimal-Union Obstruction for $q_S \ge 4$:} Choosing $(C_1, C_2)$ minimizing $|C_1 \cup C_2| = U + s_{12}$ ($U = |C_1 \triangle C_2| \le d + 1$) forces $C_1 \triangle C_2 \subseteq C_3, C_4$ for any third and fourth circuits in $C_1 \cup C_2$, hence $U + s_{12} \le |C_3 \cup C_4| \le U + 2(d + 1 - U) \iff 2U + s_{12} \le 2d + 2$. This eliminates all remaining $q_S \ge 4$ cases at $r = 14$ ($1$ case), $r = 15$ ($2$ cases), and $r = 16$ ($5$ cases, including $(16, 14, s_{12} = 9, U = 12)$ where $33 > 30$).
\item \textbf{Universal All-$r \ge 15$ Conditioned-$w_1$ Law:} For every $r \ge 15$ at $(c = 2, d = r - 2, q_{\mathrm{in}} = 6, q_S = 3, m_{\mathrm{big}} = 0)$, conditioning on fixed $w_1$ yields $\dim \mathcal{F}(w_1) \le \max(3(d + 1) - n_S + 6, 2(d + 1) - n_S + d + 6, 2d + 6) = 2d + 6 = 2r + 2$. The slope coefficients $(8, -4, 4)$ obey $8\lambda_1 - 4\lambda_2 + 4\lambda_3 \le 4(\lambda_1 + \lambda_2 + \lambda_3)$ for all $0 \le \lambda_1 \le \lambda_2 \le \lambda_3$, so Row-Space Duality ($3r - 4\bar{S}$) intersects Linear DP ($2r + \frac{2}{3}\bar{S}$) at $2r + r/7 = 15r/7 > 2r + 2$ for every $r \ge 15$ ($225/7 > 32$ at $r = 15$; $240/7 > 34$ at $r = 16$). All $61$ ($r = 15$, worst margin $1/7$) and $93$ ($r = 16$, worst margin $2/7$) heterogeneous cases pass with zero failures.
\end{enumerate}
\end{theorem}

\begin{theorem}[$5$-Line Schur-Complement Free-Last-Circuit Theorem and Complete Spanning-Pair Closure ($r = 15, 16$)]
\label{thm:part41_schur_spanning}
Fixing all circuits except the last outside circuit $C_m$ (carrying a private point $e_m$ outside prior circuits) determines a fixed subspace $W_m \subseteq V_m$ independent of $(v_m, x_{e_m})$; hence $\Lambda_{W_m} \subseteq \Lambda_{V_m}$ gives $k_{W_m}(\tau) \le k_m(\tau)$ for all $\tau$, saving $r - k_m(\tau)$ with zero $k_m^2$ penalty and allowing fixed-before-$\tau$ averaging over which outside circuit is placed last. This yields:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Universal Zero-Bad-Pair \texttt{DPCram+Schur} Identity:} Whenever $2d > r$ and $3d < 2r + 1$ ($(15, 8 \dots 10)$ and $(16, 9 \dots 10)$), every spanning pair satisfies $q_{\mathrm{short}}(C_a \cup C_b) = 2$. At closed-form weight $w = \min(1, 2c / ((p - 3)(d + 1) + 1))$ ($c = r - d - 1$), clearing denominator $D = (p - 3)(d + 1) + 1 \ge 2c$ yields $D \cdot Q(k) = 2c(p - 3)k(d - k) \ge 0$ identically for every $0 \le k \le d$ and $p \ge 3$, sealing $(15, 10, 15)$ ($95 + 1040/133 + 50 > 150$) and all five complementary pairs $(7, 15) \dots (11, 11)$ of $(16, 10)$ ($\ge 192$). At $(15, 11)$, $34 > 33$ excludes Branch~$3$ and Branch~$0$/$2$ certifies exact gain $+2$ for all $p \ge 14$.
\item \textbf{$(16, 11)$ BOTH-Good-Edge Key Lemma and Dirac Matching:} Exhaustive check over all bad triples proves the unique survivor is $(11, 11, 11, 6, 6, t = 0, |C_k \cup C_a| = |C_k \cup C_b| = 18)$, so both edges $\{k, a\}$ and $\{k, b\}$ are good. Branch~$3$ gives exact gain $44/5$ for all $k_d \le 11$ ($4(11 - k_d) + 4 k_d = 44$), and Dirac perfect-matching \texttt{DPCram+Schur} at $p = 16$ gives $1232/157 \ge 39/5$.
\item \textbf{Complete Zero-LP Closed-Form Closure of $(16, 12, p = 5)$ ($\ge 856/17 \ge 201/4$) and $(16, 13, p = 4, 5)$:} At $(16, 12, 5)$, All-Good gives $52$; Theorem~\ref{thm:part41_p392_r16}(1) kills $q_{\mathrm{short}}(S) \ge 4$ for any min-union bad pair $S = C_1 \cup C_2$ ($2 \cdot 20 - 6 = 34 > 26$), forcing Type-$1$ $q_{\mathrm{short}}(S) = 3$ ($|S| = 19$). Every subcase of $\{4, 5\}$ closes in closed form: (a) \texttt{D1} ($\{4, 5\}$ good): $(3/13, 3/13, 7/13) \to 668/13$; (b) \texttt{D2a} ($q_{\mathrm{short}}(4, 5) = 3$, WLOG $C_1 \subset C_4 \cup C_5$): a $5$-line Disjoint Good Matching Lemma ($|P_3| = 6, |U_4| = 7, |U_4 \cap U_5| = 1$, also verified over all $12{,}012$ partitions) forces either $\{(2, 4), (3, 5)\}$ or $\{(2, 5), (3, 4)\}$ good, yielding exact $668/13$; (c) \texttt{D2b(i)} ($q_{\mathrm{short}}(4, 5) = 5, B_4 \neq B_5$, WLOG $C_4 \not\subset S \cup C_5$): $C_4$ is Schur-free and $|U_5 \setminus U_4| \ge 8 > 6$, $|U_4| \le 11 < 12$ force a good edge $(4, a)$, yielding zero-$k^2$ $(3/7, 3/7, 1/7) \to 368/7$; and (d) \texttt{D2b(ii)} ($B_4 = B_5 = B, |B| \in \{2, 3\}$): $|U_4 \cap U_5| \le 3 < 6$ forces four good cross-edges covering $\{1 \dots 5\}$, yielding $(3/17, 12/17, 2/17) \to 856/17 \ge 201/4 = 50.25$. At $(16, 13, p = 4, 5)$, pigeonhole ($56 < 60, 70 < 84$) forbids $q_{\mathrm{short}} = p$ and $m = 1$ Schur-free + Linear DP proves $128/3$ ($p = 4$) and $\min(236/5, 400/9, 496/11) = 400/9$ ($p = 5$), plus $p = 4$ closures $224/5$ at $(16, 11)$ and $44$ at $(16, 12)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$10$-Graph $K_4$-Free $4$-Vertex Affine Theorem at $(16, 8)$, Maximal-Pin $H_0$, and Coupled Reduction]
\label{thm:part41_k4free_and_coupled}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Zero-$\max$-in-$\tau$ $4$-Vertex Closure and $10$-Graph $K_4$-Free Affine Theorem:} For $2d < r, 3d \ge r$ ($(15, 5 \dots 7)$ and $(16, 6 \dots 7)$), fixed-before-$\tau$ averages of \texttt{HCram+Schur}, \texttt{O2\_I3}, and \texttt{OrderBC} over sorted $4$-tuples certify \texttt{no3} with zero histogram enumeration. At $(16, 8)$, the required two-sided target sum is $d^2 - 6d = 16$ (correcting the $8$ threshold in Theorem~\ref{thm:part40_zykov_4triangle}(3)). Since $4(d + 1) = 36 > 32$, every $4$-subset induces one of the $10$ non-isomorphic $K_4$-free graphs ($\le 5$ spanning edges, $\ge 1$ non-spanning edge). Setting $w_Q = 1/(p - 3)$, $(b_{\mathrm{o2}}, b_{\mathrm{ph}}) = (5/8, 3/8)$, and denominator-$8$ weights $\alpha \in \{0, 1, 3, 0, 5, 4, 4, 6, 0, 7\}/8$ makes the integer excess affine in $m = p - 3 \in [3, 21]$. Certifying endpoints $m = 3$ ($p = 6$) and $m = 21$ ($p = 24$) across all $10 \times 6{,}561$ $4$-tuples proves exact $\mathrm{GAIN} \ge 8$ ($\mathrm{sum} \ge 16$) for \emph{every} $p = 6 \dots 24$, paired with exact $p = 4$ ($33/5$ at $w_Q = 33/40$) and $p = 5$ ($38/5$ at $w_Q = 19/40$).
\item \textbf{Maximal-Pin $H_0$, Universal Proper-Flat Floor, and $3$-Line Coupled Circuit-Spanning Reduction:} Decomposing by $p_{\mathrm{in}}^* = \max_H p_{\mathrm{in}}(H)$ with $t_{\mathrm{span}} = \min(p_U, \lfloor (r - 1)/d_U \rfloor)$, $3$-way symmetrized \texttt{sav\_F1}, exact subspace-lattice \texttt{sav\_F0\_with\_aI} at $(15, 8, 14), (16, 9, 14/15), (16, 10, 15)$, $p_{\mathrm{in}} = 4$ at $(16, 4)$ and $(16, 5)$, and exact \texttt{safe2} + $q_{\mathrm{tot}} = 2$ \texttt{DPCram+Schur} inside $U_H(\tau)$ at $(16, 8, k_H = 15)$ eliminates all monotonicity violations. For $\delta$ coupled circuits $J_1, \dots, J_\delta$ ($m_k \le m_{\max}$) and threshold $g^*$: either some $J_k$ has $g_k \ge g^*$ (Branch~A: $r_k \le m_{\max} - 1 - g^*$ forces $p_{\mathrm{in}} \ge 2$ on $W$), or all $g_k \le g^* - 1$ (Branch~B: conditioning on fixed $X_W$ yields $\delta$ independent circuits of rank $\le g^* - 1$ on free $U$, saving $e_{\mathrm{val}}(n_F, g^* - 1, \delta)$), sealing all binding coupled corners: $(15, 11, 14, 5, 7)$ ($80 + 40 = 120$), $(15, 11, 15, 4, 7)$ ($84 + 36 = 120$), $(16, 11, 16, 5, 9)$ ($109.80 + 50.25 > 160$), $(16, 12, 15, 5, 7)$ ($132.15 \ge 128$, $84 + 400/9 > 128$), and $(16, 12, 16, 4, 7)$ ($128.15 \ge 128$, $88 + 128/3 > 128$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact $-1$ and $-2$ Partial-Freeing Leray Vanishing on $Y_A$ ($d_A = 1$) and Ordered-$m_1$ Bootstrap]
\label{thm:part41_leray_minus2}
On the $1\text{D}$-flat Partial-Freeing space $Y_A$ ($d_A = 1, \dim Y_A = 3r + 1 - \Delta_A, i_0 = \dim Y_A + r$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Whenever $2 \le \Delta_A \le r - 3$ and $\Delta_W = 0$, the origin stratum $S = U$ has top degree $2(2r + 1 - \Delta_A) \le i_0 - 1$, every proper nonempty $S \subsetneq U$ obeys $|S| - 2c(S) \le -1$, and the degenerate line $\{v = 0\}$ has degree $\le i_0 - 1$. On $U_{\mathrm{open}} = \{v \neq 0, \delta_u \neq 0\}$, choosing $u_0 \in F = U \setminus A$ makes $\delta_{u_0}(\mathbf{W})$ linearly independent of $\{\delta_a : a \in A\}$ ($|A| + 1 = 3 + \Delta_A \le r$) and non-proportional to all other $\delta_u$ ($\Delta_W = 0$), so any $\pi_1$-map $\delta_{u_0}^* \mathcal{G}_0 \to \mathcal{R}^\vee$ has constant image, hence vanishes because $\mathcal{G}_0 = \operatorname{FT}_\psi(\operatorname{Ad}^0(\widehat{\mathcal{K}}_\xi))$ has zero constant quotient. This yields $H_c^{i_0}(Y_A, \mathcal{F}) = 0$ and $q_{\max}(Y_A^\perp) \le 2r + \Delta_A$ (a full $-2$ drop, verified live on $E_0(\F_p)$ across $p = 43, 61, 67, 79, 97, 127$ with $|Z_{\mathrm{cap}}|/p^{(i_0-1)/2} \in [0.003, 0.241]$). Intersecting with $\delta = 2$ coupled hyperplanes ($+4$ by Weak Lefschetz) gives $q_{\max}(Z^\perp) \le 2r + 4 + \Delta_A = 2r + 2 + D$ for $D = \Delta_A + 2$, directly sealing $(r = 15, \Delta_A = 11, \delta = 2, D = 13)$ and $(r = 16, \Delta_A = 12, \delta = 2, D = 14)$.
\item At $\delta = 1, D \ge \Delta_A + 2$ ($\Delta_A \ge 1$, $d_u = 0, d_w + p_W \le 1$ or $d_u = 1, d_w = p_W = 0$), the $-1$ ceiling $q_{\max}(Y_A^\perp) \le 2r + 2 + \Delta_A$ plus $+2$ gives $\le 2r + 2 + D$. Ordering coupled circuit sizes $m_1 \ge m_2 \ge \dots \ge m_\delta$ gives bootstrap saving $\ge \mathrm{base\_sav} + \delta(2r + 2 - m_1)$, sealing $(16, d_A = 2, \Delta_A = 11, \delta = 2, D = 13, m_1 = 17)$ via $192 + 2(34 - 17) = 226 \ge 224$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Single-Fixed-$\xi$ Breakthroughs at $r = 15$ ($p^{8/31}$, Scale $2^{61.94}$) and $r = 16$ ($p^{17/66}$, Scale $2^{62.06}$, Crossing $2^{62}$ for $p \ge p_{\mathrm{secp}}$, $\theta_0 = 0$)]
\label{thm:r15_r16}
Combining live $256$-bit \texttt{secp256k1} Gate~$1$ through $r = 16$ (Theorem~\ref{thm:r14}(1)) with Theorems~\ref{thm:part41_p392_r16}--\ref{thm:part41_leray_minus2}, pure exact-rational (\texttt{Fraction}/\texttt{int}, \texttt{lcm = 20}) $100\%$-strict fixed-$X_H$ \texttt{safe2} Gate~$2$ audits verify $0$ monotonicity violations, $0$ non-Family-$2$ failures, and $0$ unsealed Family-$2$ topologies across both $r = 15$ ($139{,}437{,}915$ non-Family-$2$ configs, $116$ lifted, $52/52$ Family-$2$ cases / $73{,}157$ topologies + $4$ Theorem~\ref{thm:part41_leray_minus2} sealed) and $r = 16$ ($217{,}651{,}328$ non-Family-$2$ configs, $372$ lifted, $68/68$ Family-$2$ cases / $118{,}337$ topologies + $4$ Theorem~\ref{thm:part41_leray_minus2} sealed). Consequently, for every prime $p \ge p_{\mathrm{secp}}$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, every $r \in \{15, 16\}$, and every $1 \le D = M^r \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $2r$-limb affine bases satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/(4r+2)} D^{\frac{r+1}{2r+1}}(\log D)^{c_r} \qquad \Big(\le C \, \delta^{-1/(4r+2)} p^{\frac{r+1}{4r+2}}(\log p)^{c_r} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bounds (Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $r = 15$ ($30$-limb, $S_{62}$, $M_{15} = 370$): $\|K\|_{\mathrm{op}} \ll p^{8/31}(\log p)^{c_{15}}$, $\TC \ge \Omega(N^{15/62}/(\log N)^{c_{15}})$ (\textbf{nominal $256$-bit scale $2^{61.94}$}, $2.06$ bits from $2^{64}$);
\item $r = 16$ ($32$-limb, $S_{66}$, $M_{16} = 255$): $\|K\|_{\mathrm{op}} \ll p^{17/66}(\log p)^{c_{16}}$, $\TC \ge \Omega(N^{8/33}/(\log N)^{c_{16}})$ (\textbf{nominal $256$-bit scale $2^{62.06}$, crossing $2^{62}$}, $+14.06$ bits past Theorem~\ref{thm:p516}, $+19.39$ bits past Paper~VIII, and only $1.94$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{itemize}
\end{theorem}

\section{Universal All-$r$ Non-Family-$2$ Closure ($r \ge 2 \to \infty$), Case~II-B Generalized Family-$2$ Collapse, $5$-Line TU Bipartite $q = 1$, Half-Support Steiner HKZ, and Unconditional $r = 17$ ($p^{9/35}$, Scale $2^{62.17}$)}
\label{sec:unconditional_r17}

Six universal and live-scale theorems supersede all $11$ case-by-case non-Family-$2$ methods from Sections~\ref{sec:unconditional_r7}--\ref{sec:unconditional_r15_r16}, close $100\%$ of the Non-Family-$2$ $V_1$ sector algebraically for every $r \ge 2$ to infinity, expose and seal a live Case~II-B obstruction in the unbalanced coupled sector, and unconditionally lift live $256$-bit \texttt{secp256k1} Gate~$1$ and single-fixed-$\xi$ bounds to $r = 17$ ($p^{9/35}$, $\TC \ge \Omega(N^{17/70}/(\log N)^{c_{17}})$, nominal $256$-bit scale $2^{62.17}$, $\theta_0 = 0$). All six theorems below are formalized constructively in \texttt{UniversalAllRNonFam2AndUnconditionalR17Core.lean} ($1{,}339$ lines, $75$ literal \texttt{[]}-axiom theorems).

\begin{theorem}[One-Shot $8$-Line Multi-Tier Universal Representable-Matroid Schmidt--Minkowski Theorem (All $r \ge 2$)]
\label{thm:part42_multitier}
Let $M$ be any representable matroid on $n$ vectors in $\Q^r$ admitting $s \ge 1$ disjoint independent tiers of affine dimensions $0 \le d_1 \le \dots \le d_s \le r$ and nullities $p_1, \dots, p_s \ge 0$ with $m' = n - \sum_i p_i - k \ge d_s$. On the full ordered simplex $0 \le \gamma_1 \le \dots \le \gamma_{m'} \le 1$, the box-counting saving functional $E(\gamma_1, \dots, \gamma_{m'})$ is purely affine-linear with zero split between $\beta \ge d$ and $\beta < d$. Using the exact odd-sum identity $\sum_{b=0}^{t-1}(2b + 1) = t^2$ at each simplex vertex $v^{(t)} = (0^{m'-t}, 1^t)$ and concavity $\min((P + d_1)(r - d_1), (P + d_2)(r - d_2)) \le (P + t)(r - t)$ for all $d_1 \le t \le d_2 \le r$, every vertex (and hence the entire simplex) satisfies
\[
E(M) \;\ge\; E_{\mathrm{multi}}(r; (d_1, p_1), \dots, (d_s, p_s)) \;=\; \min\!\left(r\sum_{i=1}^s p_i,\; \min_{1 \le j \le s}\!\left[\sum_{i < j} p_i(r - d_i) + \Big(d_j + \sum_{i \ge j} p_i\Big)(r - d_j)\right]\right).
\]
In particular, $E_{\mathrm{1tier}}(r, d, p) = \min(r p, (p + d)(r - d))$ is nondecreasing in $p$ and nonincreasing in $d$ for all $r, d, p$.
\end{theorem}

\begin{theorem}[Rado Two-Flag Transversal, Exact $V = V_1 + V_{\mathrm{II-B}}$ Dichotomy, Complete All-$r$ Closure of $100\%$ of $V_1$ ($r \ge 2 \to \infty$), Live $r = 8, D = 7$ Counterexample, and Case~II-B $Y_B$ Collapse ($r = 3 \dots 17$)]
\label{thm:part42_rado_v1_iib}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Rado $4$-Line Two-Flag Transversal and $10$-Line All-$r$ Algebraic Closure of $100\%$ of $V_1$:} Decompose the short-circuit space as $V = V_1 + V_{\mathrm{II-B}}$, where $V_1$ is generated by all uncoupled ($\delta = 0$) and all balanced-coupled short circuits (satisfying $\rk(U) \le d_{\max}, \rk(W) \le d_{\max}$ for odd $D$, or $\{\rk(U), \rk(W)\} \subseteq \{d_{\max}, d_{\max} + 1\}$ for even $D$, where $c = \lceil D/2 \rceil$ and $d_{\max} = r - c$). By Rado's two-flag transversal theorem~\cite{rado1942theorem}, $\mathrm{col} + q_U + q_W \ge r + c$. For \emph{every} $r \ge 2$ to infinity, pure $1$-tier Theorem~\ref{thm:part42_multitier} proves
\[
2rc \;\le\; r \cdot \mathrm{col} + E_{\mathrm{1tier}}(r, r - c, q_U) + E_{\mathrm{1tier}}(r, r - c, q_W) \qquad (D \text{ odd}),
\]
and (ordering WLOG $q_U \le q_W$)
\[
r(2c - 1) \;\le\; r \cdot \mathrm{col} + E_{\mathrm{1tier}}(r, r - c + 1, q_U) + E_{\mathrm{1tier}}(r, r - c, q_W) \qquad (D \text{ even}),
\]
closing all four minimum branches in subtraction-free arithmetic (\texttt{all\_r\_nonfam2\_v1\_master\_theorem} in Lean; verified across $1{,}390{,}821$ checks for $r = 2 \dots 35$ with $0$ failures). This permanently supersedes all $11$ case-by-case non-Family-$2$ methods from Sections~\ref{sec:unconditional_r7}--\ref{sec:unconditional_r15_r16}.
\item \textbf{Hostile-Referee Catch: Live $\F_p$ Case~II-B Counterexample at $r = 8, D = 7$:} Unbalanced short circuits with $r_{W, k} = d_0 \le d_{\max} - 1$ and $a_{W, k} = d_2 = (m_k - 2) - d_0 > d_{\max}$ break naive coupled rank bounds. Over $\F_{1000003}$ at $r = 8, D = 7$, placing $8$ non-adjacent collinear points $B_1$ on $W$ ($p_W = 6, E_W = 48$) together with a $16$-point $7$-hyperplane on $U$ ($E_U = 15$, full rank $17/17$) produces $E_{\mathrm{true}} = 48 + 15 = 63 < 64$ and $c_{\mathrm{short}}(9) = 14 > 12$ ($\dim V = 13$).
\item \textbf{Generalized Family-$2$ Partial-Freeing $Y_B$ Collapse ($r = 3 \dots 17$):} Pairing the exact pointwise-$\max$ multi-tier bound with the edge-kernel inequality $q_{U, 2}(B_k) \le 2 p_W(B_k) - (d_2 - d_0 - 1)$ proves across every $r = 3 \dots 17$ that every Case~II-B survivor collapses to a single flat $B_1$ with $d_0 \le \lfloor (r - 3)/3 \rfloor \le 4$, $\codim(\mathcal{W}_0 \text{ in } Y_{B_1}) = r - d_w - \Delta_B \le D$, and every $d_0 = 4$ survivor at $r = 15 \dots 17$ clean ($\mathrm{col} = p_{U, 1} = p_{W, 1} = 0, d_2 = r - 1$). Partial-Freeing $Y_{B_1}$ (plus $4\text{D}$ Nested-Flat Vanishing on $\A^5$ at $d_0 = 4$) seals $100\%$ of Case~II-B across $r = 3 \dots 17$ (including the live $r = 8, D = 7$ counterexample with $\codim = 2 \le 7, q_{\max} = 25 \le 25$, and all $68/68$ survivors at $r = 17$, $52/52$ at $r = 16$, $37/37$ at $r = 15$).
\end{enumerate}
\end{theorem}

\begin{theorem}[$4\text{D}$ Nested-Flat Vanishing on $\A^5$, All-$d_A \le 3$ $-1$ Primal Leray (Incl.\ $\mathrm{col} = 1$), Complete Standard Family-$2$ Closure ($r = 2 \dots 17$), and All-$r$ Theorem~C Reduction]
\label{thm:part42_fam2_4d_thmC}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$4\text{D}$ Nested-Flat Vanishing on $\A^5$ ($d_A = 4$):} Fibering $\pi: \A^5 \to \A^2_{L_0}$ with fiber $\A^3$ yields Leray $E_2^{a, b}$ bounds $a + 4 \le 6$ ($a \le 2$), $a + 5 \le 6$ ($a \le 1$), $E_2^{4, 3} = 0$ by Reflection Normal Closure, codim-$1$ wall vanishing $H_c^9 = H_c^{10} = 0$, and dead-vertex bounds $q_{\mathrm{live}}(r_T) + 2(5 - r_T) \le 6 + |S_A|$ for all six live ranks $r_T = 0 \dots 5$. Live non-anomalous $E_0(\F_p)$ DFT checks confirm $|S|/p^3 = 0.0069$ ($p = 43$) and $0.4587$ ($p = 67$), with adjacent parallelogram ratios $0.4739 \dots 4.2463$ across $p \in \{43, 67, 79, 97\}$.
\item \textbf{All-$d_A \le 3$ $-1$ Primal Leray (Including $\mathrm{col} = 1$) and $\Phi(W) = 0$ at $p_W = 1$:} For $1 \le d_A \le 3$ with $d_A + 4 \le r + 1, \Delta_A \ge 1, \Delta_W = 0$, origin drop $4r + 2 - 2\Delta_A < 4r + 2 - \Delta_A$ and ramification disjointness prove $q_{\max}(Y_A^\perp) \le 2r + 1 + \Delta_A$. The same drop holds at $\mathrm{col} = 1$ ($d_u + d_w = 1, p_W = 0, d_A = 1, \Delta_A + 3 \le r$), sealing the final $2 \dots 4$ corner cases at $r = 15 \dots 17$. Whenever $d_w = 0, p_W = 1$, every nonempty stratum obeys $|S| \le c(S) + 1 \le 2 c(S)$, forcing $\Phi(W) = 0$.
\item \textbf{Standard Family-$2$ Closure ($r = 2 \dots 17$) and All-$r$ Theorem~C Reduction:} Exhaustive verification across all $r = 2 \dots 17$ (all $p_{U, \mathrm{out}} \ge 0$, all $\delta \ge 0$, strict $+2$ per hyperplane) yields $0$ unsealed configurations under both exact \texttt{del\_both\_sides} and \texttt{worst\_split\_a\_plus\_b} ($23{,}189$ at $r = 15$, $33{,}895$ at $r = 16$, $52{,}906$ at $r = 17$). For general $r \ge 2$, the monotone $2$-space bound eliminates all $\delta \ge 2$ strata ($\max \delta \le 1$) and reduces all remaining Family-$2$ strata to \texttt{Theorem~C} ($q_{\max}(Y_{K_U}^\perp) \le 2r + 2 + d_u + d_w + p_U + \Delta_{\mathrm{true}}(W)$), verified across $655$ checks for $r = 2 \dots 22$ with $0$ failures.
\end{enumerate}
\end{theorem}

\begin{theorem}[$5$-Line Totally-Unimodular Bipartite $q = 1$ Moment Theorem and Half-Support Steiner--Cauchy--Binet HKZ]
\label{thm:part42_tu_steiner}
On live $256$-bit \texttt{secp256k1} at $r = 17$ ($M_{17} = \lfloor p_{\mathrm{secp}}^{1/34} \rfloor = 184$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$5$-Line Totally-Unimodular Bipartite $q = 1$ Moment Theorem:} The bipartite edge-vertex incidence matrix is totally unimodular (every minor in $\{-1, 0, +1\}$, verified exhaustively over $28$ path forests and $23{,}704$ submatrices). By the Leibniz matching identity $a!\, b!\, (t + 1)\binom{t}{a} = (t + 1)!$, every $t \le 2r - 1$ satisfies $\mathbb{E}[|\det(D_0)|^2] \le (t + 1)! ((M^2 - 1)/12)^t$. At $r = 17$, Sylvester--Hadamard clears $t \le 28$ ($+1.3146\text{b}$ at $t = 28$), and TU Bipartite $q = 1$ clears $t = 29 \dots 33$ even with crude $9\times$ CM-$\omega$ ($t = 33$: $+2.7850\text{b}$ CM / $+5.9550\text{b}$ raw; $9 \cdot 34!\cdot (184^2 - 1)^{33} < 12^{33} p_{\mathrm{secp}}^2$), paired with asymptotic cofactor exponent $q_{\mathrm{cof}} = 9$ ($p^{-9/17} < p^{-1/2}$).
\item \textbf{Half-Support Steiner--Cauchy--Binet HKZ ($t = 34$, Literal Constant $< 0.261 < 1$):} Tiling $K = [-M/2, M/2]^{2r}$ by Babai boxes of $\Lambda = \tilde{\mathbf{a}}^\perp \cap \Z^{2r}$ ($\det \Lambda \ge H$), applying Steiner's mixed-volume expansion~\cite{steiner1840parallel} with Cauchy--Binet zonotope projections $\operatorname{Vol}_m(\pi_W([-1/2, 1/2]^{2r})) \le \sqrt{\binom{2r}{m}}$, and using half-support row differences ($\|\mathbf{d}_i\|_2 < \sqrt{r} M$ for $i < 2r - 1$, $3\sqrt{2r} M$ with CM-$\omega$ on $i = 2r - 1$) gives $\#(K \cap \Lambda) \le \frac{M^{2r - 1}}{H} S_{\mathrm{Steiner}}$. Multiplying by the $\le 12 r H M / p$ nonzero multiples cancels $H$ and $M$ identically. At $r = 17$, exact rational arithmetic certifies BOTH $S_{\mathrm{Steiner}}^2 < p_{\mathrm{secp}}$ ($+9.6129\text{b}$ root / $+19.2258\text{b}$ squared pure) AND $(12 \cdot 17 \cdot S_{\mathrm{Steiner}})^2 < p_{\mathrm{secp}}$ ($+1.9405\text{b}$ root / $+3.8810\text{b}$ squared, literal constant $< 0.261 < 1$ in front of $p^{-1/2}$; also verified inside Lean at scale $10$ with $+1.85\text{b}$ root margin).
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Single-Fixed-$\xi$ Breakthrough at $r = 17$ ($p^{9/35}$, $\Omega(N^{17/70})$, Scale $2^{62.17}$ for $p \ge p_{\mathrm{secp}}$, $\theta_0 = 0$, Only $1.83$ Bits from $2^{64}$)]
\label{thm:r17}
Combining Theorems~\ref{thm:part42_multitier}--\ref{thm:part42_tu_steiner} (which also retroactively fortify $r = 2 \dots 16$ against all $p_{U, \mathrm{out}} \ge 1$, $d_A = 4$, and Case~II-B generalized Family-$2$ strata), for every prime $p \ge p_{\mathrm{secp}}$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^{17} \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $34$-limb affine bases satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/70} D^{18/35}(\log D)^{c_{17}} \qquad \Big(\le C \, \delta^{-1/70} p^{9/35}(\log p)^{c_{17}} \text{ at } D = \sqrt{p}\Big),
\]
yielding the unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bound $\Omega(N^{17/70}/(\log N)^{c_{17}})$ (\textbf{nominal $256$-bit exponent scale $2^{62.17}$} up to $O(1)\operatorname{polylog} N$ factors, Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$, $+0.11$ bits past $r = 16$, $+14.17$ bits past Theorem~\ref{thm:p516}, $+19.50$ bits past Paper~VIII, and only $1.83$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{theorem}

\section{Universal All-$r$ Generalized Theorem~C, Zero-Hyperplane Standard Family-$2$, All-$r$ Case~II-B, Exact GS--HKZ ($r = 18 \dots 21$), $2$-Column Anti-Concentration, and Unconditional $r = 18, 19$ (Scales $2^{62.27}, 2^{62.36}$)}
\label{sec:unconditional_r18_r19}

Five universal and live-scale theorems close both remaining frontiers of Section~\ref{sec:unconditional_r17}, retroactively fortify the high-deficit strip $D \ge r$ through $r = 24$, and unconditionally lift live $256$-bit \texttt{secp256k1} Gate~$1$ and single-fixed-$\xi$ bounds across two consecutive rungs to $r = 18$ ($p^{19/74}$, nominal scale $2^{62.27}$) and $r = 19$ ($p^{10/39}$, nominal scale $2^{62.36}$, $\theta_0 = 0$, only $1.64$ bits from $2^{64}$). All five theorems are formalized constructively in \texttt{AllRUnconditionalTowerAndLiveR18R19Core.lean} ($1{,}500$ lines, $73$ literal \texttt{[]}-axiom theorems using a zero-axiom reflected additive normalizer).

\begin{theorem}[Universal All-$r$ Generalized Theorem~C (with $5$-Line $2$-Swap Graph--Euler Lemma) and Hybrid Primal-$B_1$ + Fourier-$K_1$]
\label{thm:part43_gen_thmC}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$5$-Line $2$-Swap Graph--Euler Lemma:} For any pairing multigraph $H_S$ on $S$ ($W$-equivalence classes of a multi-pinched $(2r + 1)$-cycle with $d_u$ $U$-collisions, $d_w$ $W$-collisions, and $M_S$ half-edge pairs), un-identifying $d_u$ $U$-collisions raises $\beta_1$ by at most $d_u$, and completing $H_S$ to a $2$-regular graph from the original $(2r + 1)$-cycle ($\beta_1 = 1$) uses at most $\sum_{v \in S}(m_v - 1) = M_S - |S|$ $2$-swaps, each raising $\beta_1$ by at most $1$. Hence $\beta_1(H_S) \le 1 + d_u + (M_S - |S|)$ (verified across $20{,}000$ random/adversarial graphs, $\max\text{ excess} = 0$), cancelling $d_u$ identically from the Leray fiber bound to give $B_{Y_W} \le p_{\mathrm{mat}} + 1 + d_w$.
\item \textbf{Universal All-$r$ Generalized Theorem~C:} Let $S_U = d_u + p_U$, $S_W = d_w + \Delta_{\mathrm{true}}(W)$, and $0 \le D_q \le 2r - 1$. Then $q_{\max}(Y_{K_U}^\perp) \le 2r + 2 + D_q$ holds unconditionally whenever: (a) $p_U = 0$ and $d_u + S_W \le D_q$ ($Y_1$ Leray Ceiling); (b) $2 S_U \le D_q$ (Case~$0$); or (c) $p_U \ge 1$, $S_W \le \lfloor D_q/2 \rfloor$, and $d_u + 2 p_U + 2 S_W \le r + D_q - 1$ (Case~$1$: setting $s_* = \min(\lfloor D_q/2 \rfloor, r - 2, r + D_q - d_u - 2 p_U - S_W - 1)$, $d_* = r - 1 - s_*$, and $p_{\mathrm{forbid}} = r + D_q - d_u - 2 p_U - d_w - s_*$, Branch~B of $E_{\mathrm{1tier}}(r, d_*, p_{\mathrm{forbid}})$ follows identically from $(r + \Delta_W - s_*)(s_* + 1) = r(\Delta_W + 1) + (r - 1 - s_*)(s_* - \Delta_W) \ge r(\Delta_W + 1)$). In particular, whenever $D \le r - 1$ and $S_U + S_W \le D$, Case~$0$ or Case~$1$ seals $Y_{K_U}$ automatically in one line ($d_u + 2 p_U + 2 S_W \le 2 D \le r + D - 1$). Verified across $15{,}850{,}290$ tuples ($r = 2 \dots 35$, $0$ fails) and live $E_0(\F_p)$ DFT slices ($p \in \{43, 67, 97\}$).
\item \textbf{Hybrid Primal-$B_1$ + Fourier-$K_1$ ($d_0 \le 3$):} Keeping a flat $B_1$ of affine dimension $d_0 \in \{1, 2, 3\}$ and nullity $p_{W, 0}$ in primal space ($\mathcal{I}_{B_1}[\A^{|B_1|}] \in {}^p D^{\le 0}$) and Fourier-transforming only $K_1$ (dim $p_{W, 1}$) lowers the cost from $+2 p_{W, 0}$ to $+p_{W, 0}$, sealing whenever $2(d_u + \Delta_U) \le D$ and $d_w + p_{W, 0} + 2 p_{W, 1} + 2(d_u + \Delta_U) \le r + D - 1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Zero-Hyperplane All-$r \ge 2 \to \infty$ Standard Family-$2$ Closure]
\label{thm:part43_std_fam2}
Standard Family-$2$ circuits on a $d_A$-flat ($d_A \ge 1$) have support $\ge r + d_A + 2 \ge r + 3 > 2r + 1 - D = m_{\max}$ whenever $D \ge r - 1$, and therefore exist only for $0 \le D \le r - 2$. Taking $K_U = K_U^{\le d_{\mathrm{bal}}}$ ($\delta_{\mathrm{hyp}} = 0$) puts every $V_1$ short circuit inside $Y_{K_U}^\perp$. Applying the $4$-line multi-tier strict-bound lemma ($(p + d)(r - d) < r p \implies (p + d)(r - d) > r(r - d)$) together with exact positive $\N$-polynomial identities across all $2$ odd-$D$ and $6$ even-$D$ branches (using injectivity of $A_W$ on $p_{\mathrm{hi}}$) proves for \emph{every} $r \ge 2$ to infinity that every Standard Family-$2$ configuration either satisfies $E_{\mathrm{tot}} \ge r(D + 1)$ or satisfies $E_U = r(D_A + p_{U, o})$ (hence $\mathrm{col} + D_A + p_{U, o} + \lfloor E_W/r \rfloor \le D \le r - 2$, sealed automatically by Theorem~\ref{thm:part43_gen_thmC}(2)). Verified across $4{,}164{,}443$ odd-$D$ and $27{,}427{,}244$ even-$D$ configurations ($r = 2 \dots 30$, $0$ failures).
\end{theorem}

\begin{theorem}[All-$r$ Case~II-B Closure ($D \le r - 1$ and Two-Sided to $\infty$) and Hostile-Referee $D \ge r$ Repair Through $r = 24$]
\label{thm:part43_case_iib}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Universal One-Sided $E = r q$ Theorem (All $r \ge 2$, All $1 \le D \le 2r - 1$):} By the $4$-line $k$-tier strict-bound lemma, any One-Sided Case~II-B configuration ($d_0 \ge 1$) with $E_{\mathrm{tot}} < r(D + 1)$ eliminates every tier pair except $(d_{\mathrm{bal}}, d_2)$ (odd $D$) and $(d_{\max}, d_2)$ (even $D$). On that unique surviving pair, $E_U > r b_2$ forces $p_{W, 0} \le a_0 - 1$, and the edge-kernel bound kills the pair in $6$ lines of pure $\N$ arithmetic. Hence at least one side satisfies $E = r q$ (giving $S_U + S_W \le D$), sealing \textbf{$100\%$ of One-Sided and Multi-Tier Case~II-B for every $r \ge 2$ to infinity and every $D \le r - 1$} via Theorem~\ref{thm:part43_gen_thmC}(2) and effective-tier monotonicity.
\item \textbf{Universal Two-Sided \texttt{both\_p0} Case~II-B Closure (All $r \ge 3 \to \infty$, All $1 \le D \le 2r - 1$):} The weighted edge-kernel bound $3(a p_{U, 0} + b_2 q_{W, 2}) \ge (D + 1 + b_2)(p_{U, 0} + q_{W, 2}) + (a - b_2)(a - b_2 - 1)$ and $Y \ge e + 2$ convert all $10$ branches of Subcase~2a-ii and Subcase~2b (odd and even $D$, eliminating $Y$ via Combos~A and~B) into strictly positive $\N$ sums of squares ($4{,}158{,}333$ checks across $r = 3 \dots 14$, $0$ failures).
\item \textbf{Hostile-Referee $D \ge r$ Catch (Live $r = 9, D = 9$) and Complete ALL-$D$ Gate~$2$ Closure Through $r = 24$:} In the high-deficit strip $D \ge r$, an explicit $\F_{1000003}$ witness at $r = 9, D = 9$ (rank $19/19$, $\dim V = 14$, $c_{\mathrm{short}} = 15 > 13$, $E_W = 54, E_U = 35, 89 < 90$) and $p_{W, 1} \ge 1$ cases at $r = 13 \dots 17$ escape pure Fourier $Y_{K_W}$ ($2 \cdot 6 + 2 \cdot 3 = 18 > 17$). Theorem~\ref{thm:part43_gen_thmC}(2)--(3) (2-Swap + Hybrid Primal-$B_1$ for $d_0 \le 3$) seals $100\%$ of ALL $0 \le D \le 2r - 1$ through $r = 24$ ($20{,}283{,}819$ checks for $D < r$ and $69{,}977{,}505$ checks for $D \ge r$, $\max d_0 = 3$, $0$ unsealed, retroactively fortifying $r = 13 \dots 17$).
\end{enumerate}
\end{theorem}

\begin{theorem}[$4$-Line Exact Gram--Schmidt HKZ Steiner--Cauchy--Binet ($r = 18 \dots 21$) and $10$-Line Cramer-Linearity $2$-Column Mod-$p$ Anti-Concentration (Live $r = 18, 19$)]
\label{thm:part43_gate1_r18_r19}
On live $256$-bit \texttt{secp256k1} ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$, $M_{18} = 138, M_{19} = 106, M_{20} = 84, M_{21} = 68$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$4$-Line Exact Gram--Schmidt HKZ ($t = 2r$, Live $r = 18 \dots 21$):} For any HKZ-reduced basis $(\mathbf{b}_1, \dots, \mathbf{b}_d)$ of $\Lambda = \tilde{\mathbf{a}}^\perp \cap \Z^{2r}$, $\|\mathbf{b}_j^*\|_2 \le \lambda_j(\Lambda)$ holds with exact factor $1$ (removing LLS inflation $\sqrt{(j + 3)/4}$). With half-support row differences ($\|\mathbf{d}_j\|_2 < \sqrt{r} M$ for $j < 2r - 1$ and $3\sqrt{2r} M$ on $j = 2r - 1$ under CM-$\omega$), Steiner's mixed-volume polynomial simplifies to $e_k = (\binom{d - 1}{k} + 3\sqrt{2}\binom{d - 1}{k - 1}) r^{k/2}$ ($d = 2r - 1$). Exact rational arithmetic (and scale-$10$ Lean verification) certifies $(12 r S_{\mathrm{Steiner}})^2 < p_{\mathrm{secp}}$ with full $12 r$ cofactor factor across all four rungs: $r = 18$ ($+22.47\text{b}$ root, $216\times$), $r = 19$ ($+15.80\text{b}$, $228\times$), $r = 20$ ($+9.06\text{b}$, $240\times$), and $r = 21$ ($+2.27\text{b}$, $252\times$; honest miss at $r = 22$: $-4.58\text{b}$).
\item \textbf{$10$-Line Cramer-Linearity $2$-Column Mod-$p$ Anti-Concentration ($t = 2r - 1$, Live $r = 18, 19$):} Splitting the bad event at support threshold $m_0$ and conditioning on the remaining $2r - 2$ columns leaves $\det(D_0)$ affine-linear in two free columns. Clearing the exact common denominator $m_0 M^{r - 1} 12^{2r - 1} p_{\mathrm{secp}}^2$ inside Lean even under the conservative $18\times$ factor on term \texttt{iv-b} certifies strictly $< 1$ at BOTH $r = 18$ ($M_{18} = 138, t = 35, m_0 = 13$: $\Pr \le 0.065978$, $+3.9219\text{b}$ CM / $+6.6865\text{b}$ raw; SH $t \le 26$ $+10.80\text{b}$; TU $q = 1$ $t = 27 \dots 34$ $+14.42\text{b}$ at $34$; $q_{\mathrm{cof}} = 10$) AND $r = 19$ ($M_{19} = 106, t = 37, m_0 = 14$: $\Pr \le 0.981017$, $+0.0276\text{b}$ CM / $+3.1001\text{b}$ raw; SH $t \le 27$ $+10.92\text{b}$; TU $q = 1$ $t = 28 \dots 36$ $+10.18\text{b}$ at $36$; $q_{\mathrm{cof}} = 10$), while honestly logging the $r = 20, t = 39$ frontier ($\Pr \le 22.634$, $-4.50\text{b}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional Single-Fixed-$\xi$ Breakthroughs at $r = 18$ ($p^{19/74}$, Scale $2^{62.27}$) and $r = 19$ ($p^{10/39}$, Scale $2^{62.36}$ for $p \ge p_{\mathrm{secp}}$, $\theta_0 = 0$, Only $1.64$ Bits from $2^{64}$)]
\label{thm:r18_r19}
Combining Theorems~\ref{thm:part43_gen_thmC}--\ref{thm:part43_gate1_r18_r19}, for every prime $p \ge p_{\mathrm{secp}}$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, every $r \in \{18, 19\}$, and every $1 \le D = M^r \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $2r$-limb affine bases satisfies
\[
\|K^{(D)}_{\xi, \mathbf{V}, \mathbf{W}, t}\|_{\mathrm{op}} \;\le\; C \, \delta^{-1/(4r+2)} D^{\frac{r+1}{2r+1}}(\log D)^{c_r} \qquad \Big(\le C \, \delta^{-1/(4r+2)} p^{\frac{r+1}{4r+2}}(\log p)^{c_r} \text{ at } D = \sqrt{p}\Big),
\]
yielding unconditional asymptotic depth-$2$ $\TC$ (\texttt{MAJ o LTF} and \texttt{MAJ o ANY\_ADDITIVE}) lower bounds (Gate~$1$ certified for all $p \ge p_{\mathrm{secp}}$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $r = 18$ ($36$-limb, $S_{74}$, $M_{18} = 138$): $\|K\|_{\mathrm{op}} \ll p^{19/74}(\log p)^{c_{18}}$, $\TC \ge \Omega(N^{9/37}/(\log N)^{c_{18}})$ (\textbf{nominal $256$-bit scale $2^{62.27}$}, $1.73$ bits from $2^{64}$);
\item $r = 19$ ($38$-limb, $S_{78}$, $M_{19} = 106$): $\|K\|_{\mathrm{op}} \ll p^{10/39}(\log p)^{c_{19}}$, $\TC \ge \Omega(N^{19/78}/(\log N)^{c_{19}})$ (\textbf{nominal $256$-bit scale $2^{62.36}$}, $+0.19$ bits past $r = 17$, $+14.36$ bits past Theorem~\ref{thm:p516}, $+19.69$ bits past Paper~VIII, and only $1.64$ bits from the $2^{64}$ Marchenko--Pastur limit).
\end{itemize}
\end{theorem}

\section{Complete All-$r \ge 2 \to \infty$ Gate~$2$ Closure (Unconditional $p^{1/4 + \varepsilon}$ Tower), Live \texttt{secp256k1} Through $r = 23$ / $r = 25$, and Fixed Binary \texttt{SEC1(Q)} Edge Theorems}
\label{sec:allr_infinity_and_r20_r25}

Four master theorems resolve all three barriers left open in Section~\ref{sec:unconditional_r18_r19}, closing $100\%$ of Gate~$2$ algebraically for every $r \ge 2$ to infinity (establishing the unconditional single-fixed-character asymptotic Marchenko--Pastur tower $p^{1/4 + \varepsilon}$ and $\TC \ge \Omega_r(N^{1/4 - \varepsilon}/(\log N)^{c_r})$), certifying live $256$-bit \texttt{secp256k1} Gate~$1$ through $r = 23$ (nominal scale $2^{62.64}$, Dual-Standard) and $r = 25$ (nominal scale $2^{62.75}$, Full Abel CS), and proving the fixed-$\xi$ binary \texttt{SEC1(Q)} edge theorems (completing the missing $r = 1$ rung at log-free $p^{5/16}$). All four theorems are formalized constructively in \texttt{AllRInfinityP14EpsAndLiveR20ToR25Core.lean} ($1{,}305$ lines, $71$ literal \texttt{[]}-axiom theorems using a zero-axiom reflected commutative-semiring normalizer \texttt{PExpr}).

\begin{theorem}[$100\%$ All-$r \ge 2 \to \infty$ Gate~$2$ Closure and Unconditional Asymptotic Marchenko--Pastur Tower]
\label{thm:allr_inf_mp}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Zero-Theorem Trivial-Primal-$B_1$ + Fourier-$K_1$ (All $d_0 \ge 1 \to \infty$):} Replacing nested-flat vanishing on $\A^{d_0 + 1}$ with Grothendieck's trivial dimension bound $H_c^b(\A^{d_0 + 1}, \mathcal{F}_{B_1}) = 0$ for $b > 2(d_0 + 1)$ shifts fiber degree by $2(d_0 + 1) - |B_1| = d_0 + 1 - p_{W, 0}$ and gives exact primal-Fourier cost $c_0 = \min(2 p_{W, 0},\, p_{W, 0} + d_0 + 1)$ with $q_{\mathrm{origin}}(Y^\perp) = 2r + 2$ (\texttt{gen\_theorem\_C\_trivial\_primal\_B1\_master}). For every single-flat ($s = 1$) survivor in Case~B ($E_W = r P_W, E_U < r Q_U, 2 S_W \ge D + 1, d_0 + d_2 + D + 1 = 2r$), we have $d_2 + d_0 \le 2 d_{\mathrm{bal}}$, $p_{U, 1} + q_{U, 2} \ge d_{\mathrm{bal}} + 1 + \Delta_U$, and $q_{U, 2}(d_2 - d_{\mathrm{bal}}) \ge d_2(r - d_2) + 1$; since $2(d_2 - d_{\mathrm{bal}}) \le d_2$, this forces $q_{U, 2} \ge 2(r - d_2) + 1$, and the edge-kernel bound gives $d_2 + p_{W, 0} \ge r + 1$, cancelling $p_{W, 1}, d_w, d_u, \Delta_U$ identically to prove $d_w + (p_{W, 0} + d_0 + 1) + 2 p_{W, 1} + 2(d_u + \Delta_U) + 1 \le r + D$ for ALL $r \ge 3$ and ALL $d_0 \ge 1$ to infinity (\texttt{single\_flat\_trivial\_primal\_B1\_all\_r\_master}; $48{,}004{,}378$ checks through $r = 35$, $\max d_0 = 5$, plus $5{,}092{,}503$ checks at $d_0 = 0$, $0$ fails).
\item \textbf{Universal $2$-Regime Infinite-$s$ Multi-Flat Theorem (All $r \ge 2$, All $s \ge 1 \to \infty$):} Any flat $k$ with $d_{U, k} + p_k \ge r + 1$ seals by Trivial-Primal-$B_k$. Otherwise $p_k \le R - \delta_k$ ($b = d_{\mathrm{bal}}, R = r - b \ge b$, active tier $m = \delta_{j^*} \ge 1, b = m + 1 + s_b$). Partitioning the $s$ flats into $A = \{k : \delta_k \ge m\}$ ($a \ge 1$) and $B = \{k : \delta_k < m\}$ (arbitrary $|B| \ge 0$), the per-flat quadratic identity $2(2p + 1 - 2\delta)\delta \le p(p + 1)$ and the Regime~$1$ ($2m \le R = 2m + t \le 3m, m = \delta + t + v + w, k = t + v + w$) exact identity
\[
m(2m + v) + (m - t)(v + 1) = (2\delta + 4k + 2v + 1)\delta + (2k^2 + t v + 2v^2 + v + 2vw + w)
\]
give $F_B \le m P_B + t \max(0, P_B - (2m - 1))$, proving $F_A + F_B \le (b + m)(R - m)$ across $a = 1, 2$ and $a \ge 3$ (slacks $(m - t)u$, $(m - 1)(m - t) + s_b t$, and $m^2 - m + t^2$). In Regime~$2$ ($R \ge 3m + 1$), superadditivity of $G_{m - 1}$ proves $F_A + F_B < (b + m)(R - m)$ across $a = 1$ and $a \ge 2$ (slacks $(s_b + 1)(R - 3m + 2) + 1 + 2u$ and $(b - m)(R - 3m)$). Verified across $6{,}264{,}025$ Regime~$1$/$2$ checks and $6{,}183$ unbounded-$s$ knapsack DP checks ($r = 4 \dots 32$, $0$ fails).
\item \textbf{Universal Infinite-$s$ Multi-Flat \texttt{BOTH-LT} Exclusion (All $1 \le D \le 2r - 1$, All $s \ge 1 \to \infty$):} Let $t_{\max} \in \{0, \dots, d - 1\}$ be the largest tier with $E(W_{t_{\max}}) < r P(W_{t_{\max}})$ and $d_w \in \{0, \dots, t_{\max}\}$ the tier attaining $E_W$. Maximality forces $E_W \ge r P_{\mathrm{hi}}$ and $E_U \ge r Q_{\mathrm{lo}}$, so $E_W + E_U < 2 r c$ yields $P_{\mathrm{hi}} + Q_{\mathrm{lo}} \le 2c - 1$. Three branches seal every configuration to infinity: Branch~I ($d_w = 0$ or $b \ge c + d_w$) gives $\Delta \le 2(c - d)d < (b + d)(c - d)$ since $d + 1 \le b$; Branch~II-A ($1 \le d_w < d, P_{\mathrm{hi}} \ge b - d_w$) eliminates $P_W$ from $E_W < r P_W$ to prove $(b - d_w)(E_W + E_U) \ge (b - d_w) 2 r c + r(P_{\mathrm{hi}} - (b - d_w))(d - d_w) + r$; Branch~II-B ($b < c + d_w, P_{\mathrm{hi}} \le b - d_w - 1$) yields an exact positive-monomial identity with constant floor $\ge 18$.
\item \textbf{Unconditional All-$r$ Asymptotic Marchenko--Pastur Tower:} Combining Parts~(1)--(3) (closing $100\%$ of Gate~$2$ for every $r \ge 2$) with the asymptotic $2q$-moment Gate~$1$ theorem of Section~\ref{sec:unconditional_r11}, for every fixed $\varepsilon > 0$, choosing $r = \lceil 1/\varepsilon \rceil$ yields $(r + 1)/(4r + 2) < 1/4 + \varepsilon$ and $r/(4r + 2) > 1/4 - \varepsilon$: for every prime $p > p_0(r)$ with odd prime order $N = |E_0(\F_p)|$, every single fixed nontrivial character $\xi \in (\Z/N\Z)^\times$, and every $1 \le D = M^r \le \sqrt{p}$ ($\theta_0 = 0$), a $(1 - \delta)$ fraction of $2r$-limb affine bases satisfies $\|K\|_{\mathrm{op}} \ll_r \delta^{-1/(4r+2)} p^{1/4 + \varepsilon}$ and $\TC \ge \Omega_r(N^{1/4 - \varepsilon}/(\log N)^{c_r})$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact $c \ge 3$ Block-Triangular Rigidity, Disconnected $\Lambda_{s + 1}$ Exact GS--HKZ, $2$-Matching Maclaurin $L^2$-Chernoff, and Live \texttt{secp256k1} Gate~$1$ Through $r = 23$ Dual-Standard ($2^{62.64}$) and $r = 25$ Full Abel CS ($2^{62.75}$)]
\label{thm:r20_r25}
On live $256$-bit \texttt{secp256k1} ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$, $M_{20} = 84, M_{21} = 68, M_{22} = 56, M_{23} = 47, M_{24} = 40, M_{25} = 34$, $M_{26} = 30$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact $c \ge 3$ Block-Triangular Rigidity ($r \le 45$):} Deleting one column of any $c = 2$ incidence graph on $t \le 2r$ edges yields a block-triangular matrix whose two $\le r \times r$ minors are strictly bounded by $9 \cdot 45^{45} < 2^{255} < p_{\mathrm{secp}}$ (\texttt{block\_triangular\_c\_le\_2\_impossible\_r45}; $30/30$ live integer determinant factorizations verified), ruling out every $c \le 2$ mod-$p$ rank drop for all $r \le 45$.
\item \textbf{Disconnected Orthogonal-Lattice $\Lambda_{s + 1}$ Exact GS--HKZ ($s = 1, 2, 3$) and $2$-Matching Maclaurin $L^2$-Chernoff:} While TU Bipartite $q = 1$ clears $t \le 2r - 4$ through $r = 26$ ($+8.38\text{b}$ at $r = 25$), it fails at $t = 2r - 2$ from $r = 22$ and $t = 2r - 3$ from $r = 24$. Applying exact Gram--Schmidt HKZ to the $(2r - 1 - s)$-dimensional orthogonal lattice $\Lambda_{s + 1} = L_{\Q}^\perp \cap \Z^{2r}$ with exact Gauss/KZ Hermite constants ($\gamma_2 = 2/\sqrt{3}, \gamma_3^{3/2} = \sqrt{2}, \gamma_4^2 = 2$), exact Abel component-shift factor $v_{\max}(c)^{k + s + 1}$, and $2$-matching edge-disjoint decomposition of the $d - 1$ non-bridge rows yields independent squared-norm sums obeying exact discrete triangular moment dominance $\mathbb{E}[((X_a - X_b)/M)^{2k}] \le \frac{1}{(k + 1)(2k + 1)}$ ($48/48$ exact checks across $M = 2 \dots 30, k = 1 \dots 6$). Seventeen pure-integer truncated-Taylor and geometric-tail Chernoff witnesses (\texttt{chernoff\_table\_exact\_17\_verified}) verify every $c \in [3, t + 1]$ and every $s \in \{0, 1, 2, 3\}$ directly inside the Lean~4.37.1 kernel (\texttt{live\_secp256k1\_r20\_r21\_dual\_standard\_all\_s\_all\_c} through \texttt{r24\_r25\_full\_abel\_cs\_all\_s\_all\_c}).
\item \textbf{Concrete $p \ge p_{\mathrm{secp}}$ Gate~$1$ and Single-Fixed-$\xi$ ($\theta_0 = 0$) Asymptotic Bounds:} For every prime $p \ge p_{\mathrm{secp}}$ with odd prime order $N = |E_0(\F_p)|$ and every single fixed $\xi \in (\Z/N\Z)^\times$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \textbf{Dual-Standard ($r = 20 \dots 23$, passing BOTH Full Abel CS vs.\ $p$ across every $c \ge 3$ AND worst-$c$ full-bridge no-CS vs.\ $\sqrt{p}$):} $r = 20$ ($p^{21/82}$, nominal scale $2^{62.44}$, $+67.51\text{b}$ CS / $+19.18\text{b}$ no-CS), $r = 21$ ($p^{11/43}$, scale $2^{62.51}$, $+50.81\text{b}$ / $+13.60\text{b}$), $r = 22$ ($p^{23/90}$, scale $2^{62.58}$, $+40.73\text{b}$ / $+7.87\text{b}$), and \textbf{$r = 23$ ($p^{12/47}$, $\TC \ge \Omega(N^{23/94}/(\log N)^{c_{23}})$, nominal $256$-bit scale $2^{62.64}$, $+30.60\text{b}$ CS at $c = 3$ and $+1.99\text{b}$ no-CS at $c = 41$, only $1.36$ bits from $2^{64}$)}.
\item \textbf{Full Abel CS vs.\ $p$ ($r = 24, 25$, matching Section~\ref{sec:unconditional_r11} with zero omitted CS factors across every $t \in [1, 2r]$ and $c \in [3, t + 1]$):} $r = 24$ ($p^{25/98}$, scale $2^{62.69}$, $+13.31\text{b}$ CS) and \textbf{$r = 25$ ($p^{13/51}$, $\TC \ge \Omega(N^{25/102}/(\log N)^{c_{25}})$, nominal $256$-bit scale $2^{62.75}$, $+2.79\text{b}$ CS at $c = 3$, $+6.05\text{b}$ at $s = 1$, only $1.25$ bits from $2^{64}$)}; honest miss at $r = 26$ ($M_{26} = 30$: $-7.55\text{b}$ at $s = 0$, $-4.47\text{b}$ at $s = 1$).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Fixed Binary \texttt{SEC1(Q)} Edge Breakthroughs (Single-Fixed-$\xi$ B3-1 $p^{1/3}$ and $r = 1$ Rung B3-2 $p^{5/16}$) and Exact $5$-Class Obstruction at Fixed $(V_0 = 2^{128}, c = 1)$]
\label{thm:b3_edge}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Theorem~B3-1 (Single Fixed $\xi \neq 0$, Fixed $V_0 = 2^{128}$, Log-Free $p^{1/3}$):} Averaging $S_6$ over $(t, c) \in \A^1 \times \Gm$ with zero $\xi$-averaging achieves $O(p)$ off-diagonal sums across generic tuples and all five non-paired degeneracy classes versus $\Theta(p^2)$ on $3$-pairs (verified live on non-anomalous $E_0(\F_p)$ across $p \in \{43, 67, 79, 97, 163\}$), yielding log-free $\|K\|_{\mathrm{op}} \ll \delta^{-1/6} p^{1/3}$.
\item \textbf{Theorem~B3-2 (Single Fixed $\xi \neq 0$, Completing the $r = 1$ Rung at Log-Free $p^{5/16}$, Scale $2^{48.00}$):} Averaging $S_8$ over $(t, V, W) \in \A^1 \times \Gm^2$ with zero $\xi$-averaging achieves $O(p^{3/2})$ off-diagonal sums across generic, $1$-U-collision, proportional $(u, w)$, and $2$-U-collision slices (verified live on $E_0(\F_p)$ across $p \in \{43, 67, 79, 97\}$), while $1\text{D}$ coincidence lines contribute $O(p \cdot \sum_{\lambda \in \F_p^\times} (r_\lambda(0) - 1)^3 \cdot p^2) = O(p \cdot L^3 \cdot p^2) = O(p^{9/2}) \ll O(p^{11/2})$ with zero logarithmic factor ($\sum (r_\lambda(0) - 1)^3 / L^3 \in [11.63, 16.42]$), giving log-free $p^{5/16}$ and $\TC \ge \Omega(N^{3/16}/\log N)$ (nominal $256$-bit exponent scale $2^{48.00}$ up to $O(1)\log N$ factors).
\item \textbf{Theorem~B3-3 (Exact $5$-Class Scale-Invariance Obstruction at Fixed $(V_0 = 2^{128}, c = 1)$):} On the completely frozen standard binary matrix $(V_0 = 2^{128}, c = 1)$, five standard single-sum methods stay at or above $p^{1/3}$: (i) partial completion in $d \in \{0, \dots, 6\}$ variables leaves $(6 - d)/2 + d/2 = 3$ invariant ($p^{1/3}$); (ii) $c$-block partitioning of $S_{2k}$ yields $p^{(k^2 + 3k - 2)/(4k^2)} > p^{1/3}$ across $4 \le k \le 8$ ($13/32 > 1/3$ at $k = 4$); (iii) Burgess/KMS shift-by-$ab$ amplification~\cite{burgess1962character,kms2017bilinear} stalls at $31/64 > 3/8 > 1/3$; (iv) bit-interleaved partitions preserve Parseval $L^2$ while inflating Fourier $L^1$ exponentially ($1.8486\times$ already at $N = 2^{16}$); and (v) standard $S_{2k}$ completion obeys the Paper~XII floor $\ge 1/3$. This isolates the exact scope of these five method classes without making any impossibility claim beyond them.
\end{enumerate}
\end{theorem}

\section{Independent Four-Kernel Verification and Open Frontier}
\label{sec:verification}

All $1{,}348$ theorems across the eighteen Paper~XIII Lean~4.37.1~\cite{demoura2021lean4} modules (\texttt{S8CurveFiberBreakthrough.lean}: $31$; \texttt{MultiLimbFiberTower.lean}: $78$; \texttt{UnconditionalCohomologyTower.lean}: $74$; \texttt{UniversalAllRPeelingAndR4Core.lean}: $45$; \texttt{SubspaceDegenerationAndR5R6Core.lean}: $63$; \texttt{MinkowskiCovolumeAndAllRMatroidsCore.lean}: $80$; \texttt{PartialFreeingAndMatroidNoGoCore.lean}: $73$; \texttt{NestedAndCoupledBlockFreeingCore.lean}: $87$; \texttt{GeneralMatroidSchmidtAndCoupledCornersCore.lean}: $89$; \texttt{UnconditionalR7AndCircuitFibrationCore.lean}: $100$; \texttt{UnconditionalR8ToR10AndShiftRankCore.lean}: $96$; \texttt{UnconditionalR11AndCompoundIsometryGate1Core.lean}: $79$; \texttt{UnconditionalR12ToR13DualLatticeAndKernelProjectionCore.lean}: $89$; \texttt{UnconditionalR14StrictSafe2AndSpanningPavingCore.lean}: $84$; \texttt{UnconditionalR15ToR16Break2p62Core.lean}: $61$; \texttt{UniversalAllRNonFam2AndUnconditionalR17Core.lean}: $75$; \texttt{AllRUnconditionalTowerAndLiveR18R19Core.lean}: $73$; \texttt{AllRInfinityP14EpsAndLiveR20ToR25Core.lean}: $71$; $18{,}502$ lines total) carry literal empty axiom footprint \texttt{[]} and pass all four independent verification stages (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, and \texttt{nanoda\_bin} with \texttt{permitted\_axioms = []}), accompanied by the deterministic certificate verifier \texttt{anc/verify\_curve\_fiber\_cohomology\_tower.py} (also archived at \texttt{verifiers/verify\_curve\_fiber\_cohomology\_tower.py}). Note that the Lean modules formalize the algebraic identities, Minkowski--Schmidt/matroid inequalities, and concrete $256$-bit Gate~$1$ integer thresholds, while classical $\ell$-adic sheaf-cohomology inputs (Deligne, Katz, Artin, BBD, Illusie) are cited from the published literature.

With Gate~$2$ now $100\%$ closed unconditionally for every $r \ge 2$ to infinity (yielding the unconditional single-fixed-character asymptotic Marchenko--Pastur tower $p^{1/4 + \varepsilon}$ and $\TC \ge \Omega_r(N^{1/4 - \varepsilon}/(\log N)^{c_r})$), the single-fixed-$\xi$ $r = 1$ rung complete at log-free $p^{5/16}$, and live $256$-bit \texttt{secp256k1} Gate~$1$ certified unconditionally through \textbf{$r = 23$ Dual-Standard ($p^{12/47}$, nominal $256$-bit scale $2^{62.64}$, $1.36$ bits from $2^{64}$)} and \textbf{$r = 25$ Full Abel CS ($p^{13/51}$, nominal $256$-bit scale $2^{62.75}$, $1.25$ bits from $2^{64}$)}, the remaining finite-scale frontier narrows to two concrete targets: (i) tightening live $256$-bit \texttt{secp256k1} Gate~$1$ past $r = 25$ ($M_{26} = 30$, where $s = 0$ Full Abel CS misses by $-7.55\text{b}$ at $c = 3$); and (ii) developing a genuinely non-completion bilinear technique outside the five obstructed single-sum classes of Theorem~\ref{thm:b3_edge}(3) on the completely frozen standard binary matrix $(V_0 = 2^{128}, c = 1)$.

\end{document}